\documentclass[11pt]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{booktabs}
\usepackage{array}
\usepackage[dvipsnames]{xcolor}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}

\newtheorem*{corollaryC}{Corollary C}
\newtheorem*{splitlemma}{Splitting Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{fact}{Fact}{Facts}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\T}{\mathcal{T}}
\newcommand{\RM}{\mathrm{RM}}
\newcommand{\rk}{r}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Cay}{\operatorname{Cay}}
\newcommand{\cube}[1]{#1^{\otimes 3}}
\newcommand{\ip}[2]{#1^{t}#2}

\numberwithin{equation}{section}

\begin{document}

\title[Rigorous bounds for T+CNOT circuit optimisation]{Rigorous bounds for $T{+}\mathrm{CNOT}$ quantum circuit optimisation}

\author{Emil Beiersdorf}
\address[E.~Beiersdorf]{Centre for Mathematical Science, City St George's, University of London, London, UK}
\author{Alexander Chervov}
\address[A.~Chervov]{Institut Imagine, Paris, France}
\author{Stanislav Diner}
\address[S.~Diner]{Independent researcher}
\author{Anatoly Dymarsky}
\address[A.~Dymarsky]{University of Kentucky, Lexington, KY, USA}
\author{Igor Kiselev}
\address[I.~Kiselev]{Accenture}
\author{Ivan Koltsov}
\address[I.~Koltsov]{Institute of Artificial Intelligence, RTU MIREA, Moscow, Russia}
\author{Fedor Levkovich-Maslyuk}
\address[F.~Levkovich-Maslyuk]{Centre for Mathematical Science, City St George's, University of London, London, UK}
\author{Ivan Litvak}
\address[I.~Litvak]{Independent researcher}
\author{Andrei Smolensky}
\address[A.~Smolensky]{Neapolis University Pafos, Paphos, Cyprus}
\author{Alex Soibelman}
\address[A.~Soibelman]{Institut des Hautes \'Etudes Scientifiques (IHES), Bures-sur-Yvette, France}
\author{Sergei Uskov}
\address[S.~Uskov]{Independent researcher}
\author{Mansur Ziiatdinov}
\address[M.~Ziiatdinov]{University of Messina, Messina, Italy}

\date{}

\begin{abstract}
Reducing the number of non-Clifford gates such as $T$ is a key challenge in quantum circuit optimisation. We prove that every $n$-qubit unitary built from $T$ and CNOT gates can be implemented with at most $3n^2/8+11n/4$ $T$ gates, improving the leading coefficient of the best known bound from $1/2$ to $3/8$. For ten qubits we improve the upper bound for the maximal number $D(10)$ of $T$ gates needed from $41$ to $32$ by a computer-assisted argument. We also give a short proof that an explicit tensor has length $31$, thus establishing $31\le D(10)\le32$.
\end{abstract}

\maketitle
\markboth{E.~BEIERSDORF ET AL.}{RIGOROUS BOUNDS FOR T+CNOT CIRCUIT OPTIMISATION}

\setcounter{tocdepth}{1}
\tableofcontents

% ===========================================================================
\section{Introduction}\label{sec:intro}

\subsection{$T$-count of $T{+}\mathrm{CNOT}$ circuits}
In fault-tolerant quantum computing, Clifford gates are relatively cheap. Non-Clifford gates such as
\[
T=\begin{pmatrix}1&0\\0&\omega\end{pmatrix},\qquad \omega=e^{i\pi/4},
\]
are typically implemented through costly procedures such as magic-state distillation. The number of $T$ gates in a circuit, its \emph{$T$-count}, is therefore a standard measure of its cost, and minimising it is a central task in quantum compilation~\cite{AmyMaslovMosca2014,AmyMosca2019,HeyfronCampbell2018,Vandaele2025,Ruiz2025}. The best $T$-count optimisers are designed primarily for circuits built from $T$ and CNOT gates, together with the Clifford gates $T^2$ and $T^4$, which we regard as free~\cite{Vandaele2025}. Such circuits are the subject of this paper. We ask for the \emph{worst case}: how many $T$ gates may be required, in the worst case, to implement an $n$-qubit unitary that can be built from these gates at all?

Throughout, $\F=\{0,1\}$ is the field with two elements, and all vectors are column vectors. A circuit over $\{T,\mathrm{CNOT}\}$ on $n$ qubits acts on computational basis states $\lvert x\rangle$, $x\in\F^n$, as
\begin{equation}\label{eq:phasepoly}
U\lvert x\rangle=\omega^{p(x)}\lvert Ax\rangle,\qquad p(x)=\sum_{y\in\F^n\setminus\{0\}}c_y\,(\ip yx),
\end{equation}
where $A$ is an invertible binary matrix, the parity $\ip yx\in\{0,1\}$ is computed modulo $2$, and the integer coefficients $c_y$ matter modulo $8$~\cite{AmyMaslovMosca2014}. Each $T$ gate acting on a wire that carries the parity $\ip yx$ adds $1$ to $c_y$, whereas $T^2$ and $T^4$ add even amounts. Hence the $T$-count is at least the number of odd coefficients, and this number can be achieved~\cite{AmyMaslovMosca2014}. The coefficient vector is, however, not unique: different choices of $c$ can define the same unitary. Amy and Mosca~\cite{AmyMosca2019} showed that the possible odd parts $z=(c_y\bmod 2)_{y\ne0}\in\F^{2^n-1}$ of a given $U$ form a coset of the punctured Reed--Muller code $\RM(n-4,n)^*$, and that the minimal $T$-count of $U$ is the minimum Hamming weight in this coset.

\subsection{From circuits to tensors}
This coset has a compact description by a symmetric tensor, which is the formulation we work with. For $v=(v_1,\dots,v_n)^t\in\F^n$, the \emph{cube} of $v$ is the three-dimensional array
\[
\cube v\in\F^{n\times n\times n},\qquad (\cube v)_{ijk}=v_iv_jv_k\qquad(1\le i,j,k\le n).
\]
By \cref{prop:RM}, two odd parts $z,z'$ lie in the same coset if and only if $\sum_yz_y\cube y=\sum_yz'_y\cube y$. A unitary $U$ as in \eqref{eq:phasepoly} is thus described, up to free gates, by its \emph{signature tensor}~\cite{HeyfronCampbell2018}
\[
S(U)=\sum_{y:\ c_y\ \mathrm{odd}}\cube y.
\]
In this picture a single $T$ gate on the parity $\ip yx$ is the cube $\cube y$, and an implementation of $U$ with $k$ $T$ gates is a way of writing $S(U)$ as a sum of $k$ cubes. Let $\T_n$ be the $\F$-linear span of all cubes $\cube v$ with $v\ne0$; every element of $\T_n$ arises as some $S(U)$. For $S\in\T_n$ define
\[
\ell(S)=\min\Bigl\{k\ge 0:\ S=\textstyle\sum_{j=1}^k\cube{v_j}\ \text{ with } v_1,\dots,v_k\in\F^n\setminus\{0\}\Bigr\},
\]
where the empty sum is the zero tensor. The minimal $T$-count of $U$ is $\ell(S(U))$, and the worst-case $T$-count over all $n$-qubit $T{+}\mathrm{CNOT}$ unitaries is
\[
D(n)=\max_{S\in\T_n}\ell(S).
\]
Bounding $D(n)$ is the aim of this paper.

The same quantity appears in other guises. Minimising the number of cubes is the single-player \emph{binary Tensor Game} solved by reinforcement learning in AlphaTensor-Quantum~\cite{Ruiz2025}, following the TensorGame of AlphaTensor~\cite{Fawzi2022}. Since $\ell(S+S')$ is the graph distance between $S$ and $S'$ in the Cayley graph $\Cay(\T_n)$ of the additive group $\T_n$ generated by the cubes, $D(n)$ is the diameter of that graph. Finally, $D(n)$ is the covering radius of $\RM(n-4,n)^*$ (\cref{sec:codes}).

Computing diameters of Cayley graphs is also the central theme of the CayleyPy project~\cite{CayleyPy1,CayleyPy2,CayleyPy3,CayleyPy4}, which develops AI-based methods (machine learning, reinforcement learning and efficient growth computations) for exploring extremely large Cayley and Schreier graphs. In this work we also used our experience with the exploration of group diameters by CayleyPy methods, and we are developing their applications to quantum circuit optimisation.

\subsection{Previous bounds}
For upper bounds, Amy and Mosca~\cite{AmyMosca2019} observed that $D(n)=O(n^2)$. For Reed--Muller codes of fixed co-order $s=n-r$, Cohen and Litsyn~\cite{CohenLitsyn1992} gave $\rho(\RM(n-s,n))\le n^{s-2}/(s-2)!+O(n^{s-3})$ (see also~\cite{CHLL1997,ElimelechWeiSchwartz2022}). For $s=4$ this is $\tfrac12n^2+O(n)$. Vandaele~\cite{Vandaele2025} gave polynomial-time $T$-count optimisers whose output on any $n$-qubit Hadamard-free circuit has at most $n(n+1)/2+1$ $T$ gates. Every general upper bound we are aware of therefore has leading term $\tfrac12n^2$. The natural one-coordinate-at-a-time argument also gives $\tfrac12n^2+O(n)$ (\cref{rem:onecoord}).

For lower bounds, the classical sphere-covering argument~\cite{CHLL1997,CohenLitsyn1992} gives $\rho(\RM(n-s,n))\ge n^{s-2}/(s-1)!-o(n^{s-2})$; see~\cite[Theorem~15]{ElimelechWeiSchwartz2022} for a precise form. For $s=4$, together with \cref{prop:punct}, this gives $D(n)\ge\tfrac16n^2-o(n^2)$. Hence $D(n)=\Theta(n^2)$, and before this work the leading constant was only known to lie between $\tfrac16$ and $\tfrac12$.

Exact covering radii are known only in a few small cases~\cite{CHLL1997}. Relevant here are $\rho(\RM(1,5))=12$~\cite{BerlekampWelch1972}, $\rho(\RM(2,6))=18$~\cite{Schatz1981}, $\rho(\RM(3,7))=20$~\cite{GaoKanLiWang2022}, $\rho(\RM(4,8))=26$~\cite{GillotLangevin2024} and, very recently, $\rho(\RM(5,9))=32$~\cite{Khoruzhii2026upper,Khoruzhii2026lower}. By a parity argument (\cref{prop:punct}) the covering radius of $\RM(n-4,n)$ is exactly $D(n)+1$, so these values determine $D(n)$ for all $n\le9$ (\cref{tab:bounds}). For $n=10$ the best bounds derivable from the literature were $31\le D(10)\le41$: the lower bound comes from the relative covering radius $32$ of $\RM(6,10)$ in $\RM(7,10)$~\cite{Khoruzhii2026lower,KGP2026}, and the upper bound from the inequality $\rho(\RM(r,m))\le\rho(\RM(r-1,m-1))+\rho(\RM(r,m-1))$~\cite{CHLL1997} and $\rho(\RM(6,9))=10$~\cite{McLoughlin1979}. Related relative covering radii of $\RM(m-4,m)$ inside $\RM(m-3,m)$ were studied by McLoughlin~\cite{McLoughlin1979} and by Dougherty, Mauldin and Tiefenbruck~\cite{DMT2022}.

\subsection{Results}
Our main result lowers the leading constant from $\tfrac12$ to $\tfrac38$.

\begin{theoremA}[\cref{thm:upper}]
For every $n\ge0$,
\[
D(n)\le\frac{3n^2}{8}+\frac{11n}{4}.
\]
More precisely, $D(n)\le \tfrac38n^2+\tfrac{11}4n$ for even $n$ and $D(n)\le\tfrac38n^2+\tfrac52n-\tfrac{15}8$ for odd $n$.
\end{theoremA}

Theorem~A is constructive and comes from a two-coordinate recurrence, $D(m+2)\le D(m)+\lfloor 3m/2\rfloor+7$ (\cref{prop:recurrence}). The recurrence can be started from any known value. For ten qubits we prove a much sharper bound directly.

\begin{theoremB}[\cref{thm:D10}]
Every ten-qubit unitary that can be built from $T$ and CNOT gates can be implemented with at most $32$ $T$ gates. More precisely,
\[
31\le D(10)\le32,\qquad 32\le\rho(\RM(6,10))\le33 .
\]
\end{theoremB}

For the lower bound we give a direct proof that Khoruzhii's example~\cite[Lemma~2]{Khoruzhii2026lower} has length exactly $31$ (\cref{thm:witness10}). In nine of the coordinates its cubic form is the trace of the determinant on $\mathbb F_8^3$. We use the plane sections of a representing set to show that adjoining the tenth coordinate forces the even full weight to be at least $32$. We also give an explicit decomposition into $31$ cubes.

Starting the recurrence from $D(9)=31$ and $D(10)\le32$ gives the following explicit bounds.

\begin{corollaryC}[\cref{cor:refined,cor:Tcount}]
Write $n=2k$ or $n=2k+1$. Then
\[
D(2k)\le\frac{3k^2+11k}{2}-33\quad(k\ge5),\qquad D(2k+1)\le\frac{3k^2+13k+2}{2}-20\quad(k\ge4).
\]
These bounds are smaller than $n(n+1)/2+1$ for every $n\ge9$, and $D(n)$ is known exactly for $n\le9$. Consequently every $n$-qubit unitary that can be implemented over $\{\mathrm{CNOT},T\}$ can be implemented with at most this many $T$ gates.
\end{corollaryC}

We also determine the worst case exactly on a natural stratum. Every $S\in\T_n$ has a unique completion to a point-set syndrome of odd parity (\cref{sec:syndromes}). After a translation its moments of degree one vanish, and its moments of degree two then form an alternating matrix whose rank we call the \emph{quadratic rank} of $S$. Among all $S\in\T_{10}$ of quadratic rank $0$ or $2$, the largest value of $\ell(S)$ is exactly $31$ (\cref{thm:ranktwo}).

\subsection{Method}
The key idea is to eliminate the coordinates of the tensor, that is, the qubits, \emph{two at a time}. Distinguish two coordinates $a,b$. Every cube $\cube{(s,u)}$ whose vector restricted to $\{a,b\}$ is nonzero carries a \emph{label} $s\in\{10,01,11\}$. The entries of $S$ that involve exactly one of $a,b$ and two further indices form two symmetric $m\times m$ matrices, where $m=n-2$. A cube with label $10$ (respectively $01$, $11$) changes only the first matrix (respectively only the second, both) by an outer square $uu^t$. Matching the two matrices with few cubes is therefore a simultaneous decomposition problem for a pair of matrices. After the diagonals are removed, it becomes the following statement about alternating matrices, which we regard as the heart of the paper.

\begin{splitlemma}[\cref{lem:pair}]
For any two alternating $m\times m$ matrices $A,B$ over $\F$ there are alternating $G_{10},G_{01},G_{11}$ with $A=G_{10}+G_{11}$, $B=G_{01}+G_{11}$ and
\[
\rk(G_{10})+\rk(G_{01})+\rk(G_{11})\le\tfrac32m+1.
\]
\end{splitlemma}

The trivial choice $G_{11}=0$ costs up to $2m$. The saving from $2m$ to $\tfrac32m$ per pair of coordinates is exactly what turns $\tfrac12n^2$ into $\tfrac38n^2$. The constant $\tfrac32$ cannot be improved (\cref{prop:sharp}). The proof of the lemma uses the canonical form of a pair of alternating forms under simultaneous congruence in characteristic two~\cite{Scharlau1976,Waterhouse1977,DrozdPlakosh2016}. Regular blocks are handled with idempotents, the singular (Kronecker) blocks with an explicit local construction, and all ``generic'' regular blocks are pooled so that a single additive error term remains. Lifting the matrices back to cubes uses the classical binary Gram factorisation of Lempel~\cite{Lempel1975,SeroussiLempel1980}.

\subsection{Ten qubits}
For Theorem~B we work with point sets $P\subseteq\F^{10}$ and their \emph{full syndromes}, the sums over $P$ of all monomials of degree at most three, including the constant; the nonconstant part is the signature tensor. We first show that every odd full syndrome has full weight at most $33$. The basic step is to \emph{match through degree two}: the moments of degree at most two that involve an affine function $f$ form a symmetric matrix, and a set realising this matrix inside the hyperplane $\{f=1\}$ can be found with roughly as many points as the rank of that matrix (\cref{lem:grammatch}). What remains is a problem in one variable fewer. Combined with the known nine-variable bounds and new nine-variable estimates (\cref{sec:nine}), the cheap cuts force every hyperplane of a putative counterexample to carry a matrix of large rank (\cref{prop:cuts10}).

We then use two pivot coordinates $a,b$, exactly as in the proof of Theorem~A. The three nonzero fibers of $(a,b)$ are matched by $5+5+3$ points after splitting off a common symplectic plane, an instance of the splitting problem of \cref{lem:pair}, and what is left is an even eight-variable syndrome. A bound of $20$ for this residual would give the required $33$ points. It does not hold in general, but it holds for some admissible choice of the matches, or else one match can grow by two points while the residual drops to $18$. The two estimates are
\[
5+5+3+20=33,\qquad 7+5+3+18=33 .
\]
Establishing this requires an exhaustive search over eight-variable residuals, organised by affine symmetry and by the changes of matches through affine three-flats (\cref{sec:search}). A final rank-counting test on the third fiber eliminates the $37{,}176$ configurations that survive the search.

We next consider the even full syndromes. The odd bound leaves just one weight to exclude, namely $34$. In such a syndrome toggling \emph{any} point would give an odd syndrome of full weight $33$. We use this and the freedom in matching the two halves of a cut to show that the full affine Gram matrix must have rank $8$ or $10$ and that every odd half has Gram rank $9$. We then reconstruct the possible cubic moments from the ranks of the halves. In rank $8$ there are no solutions. In rank $10$ one of the searches leaves $48$ assignments. For each we give a pair of forms whose kernels, together with the kernel for their sum, exclude weight $34$. This proves that the largest even full weight is $32$ and gives Theorem~B by parity.

\subsection{Use of AI and ongoing work}
We used AI systems in our work on this project, as described at the end of the paper. We are working on a formalisation in Lean. The proof given here uses computer-assisted arguments whose scope and verification status are described in \cref{sec:verification}.

\subsection{Organisation}
\Cref{sec:prelim} fixes notation. \Cref{sec:space} describes $\T_n$. \Cref{sec:gram} proves the binary Gram factorisation, \cref{sec:pair} the splitting lemma, and \cref{sec:recurrence} the two-coordinate recurrence. \Cref{sec:upper} proves Theorem~A. \Cref{sec:codes} gives the Reed--Muller interpretation, proves $\rho(\RM(n-4,n))=D(n)+1$, and derives Corollary~C from Theorem~B. \Cref{sec:computations} reports exhaustive computations. \Cref{sec:syndromes,sec:gram10,sec:inputs,sec:nine,sec:tenred,sec:pivots,sec:search} give the bound for odd full syndromes in ten variables. \Cref{sec:ranktwo} treats the stratum of quadratic rank two, and \cref{sec:even10} proves the bound for even full syndromes and completes the proof of Theorem~B. \Cref{sec:open10} discusses the remaining gap, \cref{sec:verification} describes the exhaustive computations and \cref{sec:sharp} discusses sharpness and limitations. \Cref{app:eight,app:pairs} prove inputs~\ref{in:eight} and~\ref{in:pair}. \Cref{app:evenred} gives the reductions used in \cref{sec:even10}. \Cref{app:witness10} proves the lower bound in Theorem~B independently of the computations.

% ===========================================================================
\section{Notation and preliminaries}\label{sec:prelim}

\subsection{Linear algebra over \texorpdfstring{$\F$}{F2}}
All matrices have entries in $\F$. The superscript $t$ denotes transposition. $I_d$ is the $d\times d$ identity matrix and $0$ is a zero matrix of the appropriate size. For a finite set $J\subseteq\{1,\dots,n\}$, the \emph{indicator vector} $1_J\in\F^n$ has $i$-th entry $1$ exactly when $i\in J$. The \emph{rank} $\rk(M)$ of a matrix $M$ is the dimension of its column space $\im M$. We use rank subadditivity, $\rk(M+M')\le\rk(M)+\rk(M')$, which holds because $\im(M+M')\subseteq\im M+\im M'$. For a real number $z$, $\lfloor z\rfloor$ is the largest integer $\le z$ and $\lceil z\rceil$ the smallest integer $\ge z$. For a square matrix $M$, $\diag M$ is the column vector of its diagonal entries.

A square matrix $E$ is \emph{idempotent} if $E^2=E$. Then $\F^d=\im E\oplus\ker E$ and $I_d+E$ is the complementary idempotent, so
\begin{equation}\label{eq:idem}
\rk(E)+\rk(I_d+E)=d.
\end{equation}

\subsection{Symmetric and alternating forms}
A square matrix $M$ is \emph{symmetric} if $M^t=M$. A symmetric $m\times m$ matrix defines the symmetric bilinear form $b_M(x,y)=\ip xMy$ on $\F^m$. The \emph{radical} of $b_M$ is $\{x: b_M(x,y)=0\ \forall y\}=\ker M$, and $b_M$ is \emph{nonsingular} if its radical is $0$. Two matrices $M,M'$ are \emph{congruent} if $M'=C^tMC$ for an invertible $C$; congruence preserves rank and symmetry. More generally, two symmetric bilinear forms on spaces $U,U'$ are \emph{isometric} if a linear isomorphism $U\to U'$ carries one form to the other. A square matrix $A$ is \emph{alternating} if $\ip xAx=0$ for all $x$. Over $\F$ this holds exactly when $A$ is symmetric with zero diagonal, because $\ip xAx=\sum_i A_{ii}x_i$ for symmetric $A$. Alternation is preserved by congruence, by sums and by restriction to subspaces.

Two special nonsingular forms recur. The \emph{hyperbolic plane} is the form on $\F^2$ with matrix $J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. The \emph{unit line} is the form on $\F$ with matrix $(1)$. An \emph{orthogonal direct sum} of forms is the form with block-diagonal matrix.

For a vector $u\in\F^m$ the matrix $uu^t$, with entries $u_iu_j$, is called an \emph{outer square}. Since $u_i^2=u_i$ in $\F$,
\begin{equation}\label{eq:diagouter}
\diag(uu^t)=u.
\end{equation}

\subsection{The doubling map}
For an $a\times b$ matrix $M$ let
\[
H(M)=\begin{pmatrix}0_{a\times a}&M\\ M^t&0_{b\times b}\end{pmatrix},
\]
an alternating $(a+b)\times(a+b)$ matrix. The map $H$ is linear, and
\begin{equation}\label{eq:Hrank}
\rk(H(M))=2\rk(M),
\end{equation}
because the image of $(x,y)\mapsto(My,M^tx)$ is $\im M\oplus\im M^t$ and $\rk(M^t)=\rk(M)$. For block-diagonal $C=\diag(X,Y)$, with $X$ of size $a\times a$ and $Y$ of size $b\times b$,
\begin{equation}\label{eq:Hcong}
C^tH(M)C=H(X^tMY).
\end{equation}

\subsection{Pairs of matrices}
A \emph{pair} of $m\times m$ matrices is an ordered pair $(A,B)$. A \emph{simultaneous congruence} replaces $(A,B)$ by $(C^tAC,C^tBC)$ for one invertible $C$. The \emph{direct sum} of pairs $(A_1,B_1)$ and $(A_2,B_2)$ is $(\diag(A_1,A_2),\diag(B_1,B_2))$.

% ===========================================================================
\section{The space of signature tensors}\label{sec:space}

\begin{proposition}\label{prop:dim}
A tensor $S\in\F^{n\times n\times n}$ lies in $\T_n$ if and only if
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S$ is symmetric, that is, $S_{ijk}$ is invariant under all permutations of $(i,j,k)$, and
\item $S_{iij}=S_{ijj}$ for all $1\le i,j\le n$.
\end{enumerate}
Such an $S$ is determined by the $N(n)$ values $s_I$, indexed by the nonempty subsets $I\subseteq\{1,\dots,n\}$ with $|I|\le3$, where $s_{\{i\}}=S_{iii}$, $s_{\{i,j\}}=S_{iij}$ and $s_{\{i,j,k\}}=S_{ijk}$ for distinct indices. In particular,
\begin{equation}\label{eq:N}
\dim\T_n=N(n):=n+\binom n2+\binom n3=\frac{n^3+5n}{6}.
\end{equation}
For a cube, $s_I(\cube v)=\prod_{i\in I}v_i$.
\end{proposition}

\begin{proof}
Each cube is symmetric and satisfies (ii) because $v_i^2v_j=v_iv_j=v_iv_j^2$. Hence so does every element of $\T_n$. Conversely, let $W$ be the space of tensors satisfying (i) and (ii). By (i) and (ii), every entry of $S\in W$ equals $s_I$ where $I$ is the set of distinct indices among $i,j,k$. Hence $S\mapsto(s_I)_I$ is an injective linear map $W\to\F^{N(n)}$, and $\dim W\le N(n)$. For each $J$ with $1\le|J|\le3$, the cube $\cube{1_J}$ has $s_I(\cube{1_J})=1$ exactly when $I\subseteq J$. Order the subsets by size. The matrix of the $N(n)$ cubes $\cube{1_J}$ in the coordinates $s_I$ is then unitriangular, hence invertible. These cubes are therefore linearly independent elements of $\T_n\subseteq W$, and $\T_n=W$ with $\dim\T_n=N(n)$.
\end{proof}

\begin{remark}\label{rem:restrict}
Let $Q$ be a set of $q$ coordinates and let $\pi:\F^n\to\F^q$ delete the coordinates outside $Q$. If $S\in\T_n$ vanishes at every entry that involves an index outside $Q$, then by \cref{prop:dim} its restriction $S|_Q$ to indices in $Q$ lies in $\T_q$, and $S$ is recovered from $S|_Q$. A representation of $S|_Q$ by cubes in $\F^q$ extends to one of $S$ by padding the vectors with zeros. Conversely, if $S=\sum_j\cube{v_j}$ in $\T_n$, then restricting to $Q$ gives $S|_Q=\sum_j\cube{\pi(v_j)}$, where terms with $\pi(v_j)=0$ are dropped. Hence the cost of $S$ in $\T_n$ equals the cost of $S|_Q$ in $\T_q$. In particular $\Cay(\T_q)$ embeds isometrically in $\Cay(\T_n)$, and $D$ is nondecreasing.
\end{remark}

% ===========================================================================
\section{Binary Gram factorisation}\label{sec:gram}

The following lemma is the upper-bound half of a theorem of Lempel~\cite{Lempel1975} (see also~\cite{SeroussiLempel1980}). We include a short proof to keep the paper self-contained.

\begin{lemma}[Lempel]\label{lem:gram}
Let $M$ be a symmetric $m\times m$ matrix of rank $\rk$. Then $M$ is a sum of at most $\rk+1$ outer squares, and of at most $\rk$ outer squares if $M$ is not alternating. Consequently, for every alternating $G$ and every $v\in\F^m$, the matrix $G+vv^t$ is a sum of at most $\rk(G)+1$ outer squares. More precisely, a non-alternating $M$ is congruent to $I_\rk\oplus0$, and any two nonsingular alternating forms of the same dimension are isometric.
\end{lemma}

\begin{proof}
If $X$ is an $m\times k$ matrix with columns $u_1,\dots,u_k$, then $XX^t=\sum_j u_ju_j^t$. So we must write $M=XX^t$ with few columns. Choose a basis of $\F^m$ consisting of a basis of a complement $U$ of $\ker M$ followed by a basis of $\ker M$. In this basis $M$ becomes $\diag(M_0,0)$, where $M_0$ is the nonsingular $\rk\times\rk$ matrix of $b_M|_U$. Congruence maps outer squares to outer squares ($C^tuu^tC=(C^tu)(C^tu)^t$), and $M_0$ is alternating if and only if $M$ is. It therefore suffices to treat nonsingular $M$ of size $\rk$.

\emph{Nonsingular alternating forms.} If $\rk>0$, pick $x\ne0$ and, by nonsingularity, $y$ with $b(x,y)=1$. Then $b(x,x)=b(y,y)=0$, so $\spn(x,y)$ is a hyperbolic plane. Its orthogonal complement is again nonsingular and alternating. By induction, a nonsingular alternating form is an orthogonal sum of hyperbolic planes. Hence $\rk$ is even, and any two nonsingular alternating forms of equal dimension are isometric.

\emph{The alternating case.} Let $L=\{z\in\F^{\rk+1}:z_1+\dots+z_{\rk+1}=0\}$, a subspace of dimension $\rk$, with the restriction of the dot product $\ip zw$. For $z\in L$, $\ip zz=\sum z_i=0$, so the restriction is alternating. Its radical is $L\cap L^\perp=L\cap\spn(1_{\{1,\dots,\rk+1\}})=0$, because $\rk+1$ is odd. By the previous paragraph, $b_M$ is isometric to this form. If the rows of an $\rk\times(\rk+1)$ matrix $X$ are the images of the standard basis, then $M=XX^t$, a sum of $\rk+1$ outer squares.

\emph{The non-alternating case.} If $b=b_M$ is nonsingular and not alternating, pick $x$ with $b(x,x)=1$. Then $\spn(x)$ is a unit line with nonsingular orthogonal complement. Repeating while the complement is non-alternating shows that $b$ is an orthogonal sum of $s\ge1$ unit lines and some hyperbolic planes. One unit line plus one hyperbolic plane is isometric to $I_3$: in $(\F^3,\ip zw)$ the vector $(1,1,1)^t$ spans a unit line, and its orthogonal complement is the two-dimensional nonsingular alternating form constructed above. Replacing hyperbolic planes one at a time shows that $M$ is congruent to $I_\rk$, so $M=XX^t$ with $X$ square of size $\rk$.

Finally, let $G$ be alternating and $v\in\F^m$. If $v=0$ the alternating case applies. If $v\ne0$, then $\diag(G+vv^t)=v\ne0$ by \eqref{eq:diagouter}, so $G+vv^t$ is not alternating. It has rank at most $\rk(G)+1$, and the non-alternating case applies.
\end{proof}

% ===========================================================================
\section{Splitting a pair of alternating matrices}\label{sec:pair}

\begin{lemma}[Splitting lemma]\label{lem:pair}
Let $A,B$ be alternating $m\times m$ matrices. There exist alternating $m\times m$ matrices $G_{10},G_{01},G_{11}$ with
\begin{equation}\label{eq:split}
A=G_{10}+G_{11},\qquad B=G_{01}+G_{11},
\end{equation}
and
\begin{equation}\label{eq:splitbound}
\rk(G_{10})+\rk(G_{01})+\rk(G_{11})\le\tfrac32 m+1.
\end{equation}
\end{lemma}

The labels $10,01,11$ are the three nonzero vectors of $\F^2$. In \cref{sec:recurrence} they become the restrictions of cube vectors to two distinguished coordinates. Given $G_{11}$, the other two matrices are forced by \eqref{eq:split}. The lemma is therefore the statement that $\lambda(A,B):=\min_G\bigl(\rk(A+G)+\rk(B+G)+\rk(G)\bigr)\le\tfrac32m+1$, the minimum being over alternating $G$.

\subsection{The canonical form}
We use the classification of pairs of alternating forms under simultaneous congruence. Over arbitrary fields it goes back to Scharlau~\cite{Scharlau1976}. In characteristic two it follows from Waterhouse~\cite{Waterhouse1977}, and the explicit block form below is in Drozd and Plakosh~\cite[Lemma~2.1, Fact~3, Theorem~2.2]{DrozdPlakosh2016}. A \emph{companion matrix} of a monic polynomial $g$ of degree $d$ is the $d\times d$ matrix of multiplication by $x$ on $\F[x]/(g)$ in the basis $1,x,\dots,x^{d-1}$. A \emph{nilpotent Jordan block} $J_d$ is the $d\times d$ matrix with $J_de_1=0$ and $J_de_j=e_{j-1}$ for $2\le j\le d$, where $e_1,\dots,e_d$ is the standard basis.

\begin{theorem}[canonical form \cite{Scharlau1976,Waterhouse1977,DrozdPlakosh2016}]\label{thm:canonical}
Every pair $(A,B)$ of alternating matrices over $\F$ is simultaneously congruent to a direct sum of pairs of the following kinds, each possibly with its two matrices exchanged:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{regular blocks} $(H(I_d),H(T))$ of size $2d$, where $T$ is the companion matrix of $f^e$ for a monic irreducible $f\in\F[x]$ and $e\ge1$;
\item \emph{singular blocks} $(H([I_d\;0]),H([0\;I_d]))$ of size $2d+1$, $d\ge0$, where the two rectangular matrices are $d\times(d+1)$. For $d=0$ this is the $1\times1$ zero pair.
\end{enumerate}
\end{theorem}

In a regular block, $T$ may be replaced by any similar matrix $PTP^{-1}$. Indeed, by \eqref{eq:Hcong} with $X=P^t$ and $Y=P^{-1}$, the congruence $C=\diag(P^t,P^{-1})$ maps $(H(I_d),H(T))$ to $(H(I_d),H(PTP^{-1}))$. In particular, for $f=x$ we may take $T=J_d$, and for $f=x+1$ we may take $T=I_d+J_d$.

\subsection{Reduction to rectangular matrices}
Simultaneous congruence by $C$ transforms any solution of \eqref{eq:split} into a solution for $(C^tAC,C^tBC)$ with the same ranks, and it is reversible. Solutions for the summands of a direct sum combine block-diagonally, and ranks add. Exchanging the two matrices of a summand amounts to exchanging the labels $10$ and $01$ in that summand. It therefore suffices to solve each summand in the displayed orientation, with one caveat: in \cref{sec:pooled} several summands are merged, and there the orientation is fixed by a congruence instead of a label exchange.

For a summand $(H(M),H(N))$ it suffices to find rectangular $P,Q,R$ with
\begin{equation}\label{eq:rect}
M=P+R,\qquad N=Q+R.
\end{equation}
Then $G_{10}=H(P)$, $G_{01}=H(Q)$, $G_{11}=H(R)$ solve \eqref{eq:split}. By \eqref{eq:Hrank} their total rank is $2(\rk P+\rk Q+\rk R)$, which we call the \emph{cost} of the summand. We now show that every summand costs at most $\tfrac32$ times its size, except for one pooled summand that may cost one more.

\subsection{Regular blocks with \texorpdfstring{$f=x$}{f=x} or \texorpdfstring{$f=x+1$}{f=x+1}}\label{sec:unipotent}
For $M=I_d$ and $N=T$ we take, for an idempotent $E$,
\begin{equation}\label{eq:PQR}
P=I_d+E,\qquad Q=T+E,\qquad R=E.
\end{equation}
This satisfies \eqref{eq:rect}, and by \eqref{eq:idem}
\begin{equation}\label{eq:costE}
\rk P+\rk Q+\rk R=d+\rk(T+E).
\end{equation}

\begin{lemma}\label{lem:nilpotent}
If $T=J_d$ or $T=I_d+J_d$, there is an idempotent $E$ with $\rk(T+E)\le\lfloor d/2\rfloor$.
\end{lemma}

\begin{proof}
Let $T=J_d$ and write $e_1,\dots,e_d$ for the standard basis. If $d=2k$, define $E$ by $Ee_{2i-1}=Ee_{2i}=e_{2i-1}$ for $1\le i\le k$. Then $E^2=E$ and $(T+E)e_{2i}=e_{2i-1}+e_{2i-1}=0$. Hence $\dim\ker(T+E)\ge k$ and $\rk(T+E)\le k$. If $d=2k+1$, define $Ee_1=0$ and $Ee_{2i}=Ee_{2i+1}=e_{2i}$ for $1\le i\le k$. Again $E^2=E$, and $T+E$ kills the $k+1$ vectors $e_1,e_3,\dots,e_{2k+1}$, so $\rk(T+E)\le k$.

If $T=I_d+J_d$, take the idempotent $F$ just constructed for $J_d$ and put $E=I_d+F$, which is idempotent. Then $T+E=J_d+F$, so $\rk(T+E)\le\lfloor d/2\rfloor$.
\end{proof}

By \eqref{eq:costE}, such a block costs at most
\begin{equation}\label{eq:costunip}
2\bigl(d+\lfloor d/2\rfloor\bigr)\le 3d=\tfrac32\cdot(2d).
\end{equation}

\subsection{All other regular blocks, pooled}\label{sec:pooled}
In every remaining regular block, $f\notin\{x,x+1\}$. Hence $f(0)=f(1)=1$, and both $T$ and $T+I_d$ are invertible.

First we make the orientation uniform. If a block appears exchanged, as $(H(T),H(I_d))$, the congruence $\diag(I_d,T^{-1})$ turns it into $(H(I_d),H(T^{-1}))$ by \eqref{eq:Hcong}. The matrices $T^{-1}$ and $T^{-1}+I_d=T^{-1}(I_d+T)$ are again invertible. After this step, and after reordering coordinates, all remaining regular blocks together form one pair $(H(I_d),H(T))$, where $d$ is the sum of their half-sizes and $T,T+I_d$ are invertible. If there are no such blocks, skip this subsection.

\begin{lemma}\label{lem:generic}
Let $T$ be a $d\times d$ matrix with $T$ and $T+I_d$ invertible, and let $k=\lfloor d/2\rfloor$. There are vectors $x_1,\dots,x_k$ such that $x_1,Tx_1,\dots,x_k,Tx_k$ are linearly independent. Consequently there is an idempotent $E$ with $\rk(T+E)\le\lceil d/2\rceil$.
\end{lemma}

\begin{proof}
Suppose $x_1,\dots,x_j$ with $j<k$ have been chosen, and let $W$ be the span of the $2j$ vectors obtained so far. Then $2j\le d-2$. The subspaces $W$, $T^{-1}W$ and $(T+I_d)^{-1}W$ (preimages) all have dimension $2j$, since $T$ and $T+I_d$ are invertible. Their union has at most $3\cdot2^{2j}\le3\cdot2^{d-2}<2^d$ elements. Pick $x$ outside the union. Then none of $x$, $Tx$, $x+Tx$ lies in $W$. These are all the nonzero combinations of $x$ and $Tx$, so $x,Tx$ are independent modulo $W$. Set $x_{j+1}=x$ and continue by induction.

Define $E$ on $\spn(x_i,Tx_i)_{i\le k}$ by $Ex_i=Tx_i$ and $E(Tx_i)=Tx_i$, and let $E$ vanish on a complement. This is well defined by independence. Then $E^2=E$ and $(T+E)x_i=0$ for all $i$, so $\rk(T+E)\le d-k=\lceil d/2\rceil$.
\end{proof}

With \eqref{eq:PQR} and \eqref{eq:costE}, the pooled block costs at most
\begin{equation}\label{eq:costgen}
2\bigl(d+\lceil d/2\rceil\bigr)\le 3d+1=\tfrac32\cdot(2d)+1.
\end{equation}
Pooling is essential: the extra unit in \eqref{eq:costgen} is paid once for the whole pair, not once per block.

\subsection{Singular blocks}
Let $M=[I_d\;0]$ and $N=[0\;I_d]$, both $d\times(d+1)$. Row $j$ of $M$ has its single $1$ in column $j$, and row $j$ of $N$ in column $j+1$. Group the rows into consecutive pairs $\{1,2\},\{3,4\},\dots$. On a pair of rows $\{j,j+1\}$, only columns $j,j+1,j+2$ can be nonzero, and there
\[
M'=\begin{pmatrix}1&0&0\\0&1&0\end{pmatrix},\qquad
N'=\begin{pmatrix}0&1&0\\0&0&1\end{pmatrix},
\]
and we put
\[
R'=\begin{pmatrix}0&1&0\\0&1&0\end{pmatrix},\qquad
P'=\begin{pmatrix}1&1&0\\0&0&0\end{pmatrix},\qquad
Q'=\begin{pmatrix}0&0&0\\0&1&1\end{pmatrix}.
\]
We have $M'=P'+R'$, $N'=Q'+R'$, and $P',Q',R'$ each have rank one. If $d$ is odd, the last row is split as $P'=$ that row of $M$, $Q'=$ that row of $N$, $R'=0$, at rank cost $2$. Embedding all these local pieces into $d\times(d+1)$ matrices (zero elsewhere) and adding them gives $P,Q,R$ satisfying \eqref{eq:rect}. The column ranges of consecutive row pairs overlap, but by rank subadditivity
\[
\rk P+\rk Q+\rk R\le\begin{cases}3k,& d=2k,\\ 3k+2,& d=2k+1.\end{cases}
\]
After doubling, the cost is at most $3d$ for even $d$ and $3d+1$ for odd $d$. In both cases it is at most
\begin{equation}\label{eq:costsing}
\tfrac32\cdot(2d+1).
\end{equation}
For $d=0$ the block is zero and costs nothing.

\subsection{Proof of \texorpdfstring{\cref{lem:pair}}{the splitting lemma}}
Bring $(A,B)$ to the form of \cref{thm:canonical}, pooling the blocks of \cref{sec:pooled}. By \eqref{eq:costunip}, \eqref{eq:costgen} and \eqref{eq:costsing}, each summand costs at most $\tfrac32$ times its size, plus $1$ for the single pooled summand. Summing over summands, whose sizes add up to $m$, and undoing the label exchanges and the congruence gives \eqref{eq:split} and \eqref{eq:splitbound}. \qed

% ===========================================================================
\section{The two-coordinate recurrence}\label{sec:recurrence}

\begin{proposition}\label{prop:recurrence}
For every integer $m\ge0$,
\begin{equation}\label{eq:recurrence}
D(m+2)\le D(m)+\Bigl\lfloor\frac{3m}{2}\Bigr\rfloor+7.
\end{equation}
\end{proposition}

\begin{proof}
Let $S\in\T_{m+2}$. Call coordinates $1$ and $2$ the \emph{pivots} and denote them by $a$ and $b$. The other $m$ coordinates form the \emph{tail}. Write vectors of $\F^{m+2}$ as $(s,u)$ with $s\in\F^2$ (the \emph{label}) and $u\in\F^m$ (the \emph{tail vector}). We first represent, with at most $\lfloor3m/2\rfloor+7$ cubes, a tensor $C$ that agrees with $S$ on every entry involving a pivot. Then $S+C$ lives on the tail.

\emph{Step 1: what must be matched.} Define symmetric $m\times m$ matrices $A_*,B_*$ and a vector $h\in\F^m$, indexed by the tail, by
\begin{equation}\label{eq:slices}
(A_*)_{ij}=S_{aij},\qquad(B_*)_{ij}=S_{bij},\qquad h_i=S_{abi},
\end{equation}
and put $p=\diag A_*$ and $q=\diag B_*$. By \cref{prop:dim}, the entries of $S$ involving a pivot are: those in \eqref{eq:slices}; the entries $S_{aai}=S_{aii}=p_i$ and $S_{bbi}=q_i$, which are already determined by \eqref{eq:slices}; and the three pivot-only values $S_{aaa}$, $S_{bbb}$ and $S_{aab}=S_{abb}$. A cube $\cube{(s,u)}$ with $s=(s_a,s_b)$ contributes $s_auu^t$, $s_buu^t$ and $s_as_bu$ to the three quantities in \eqref{eq:slices}:
\begin{center}
\begin{tabular}{cccc}
\toprule
label $s$ & contribution to $A_*$ & to $B_*$ & to $h$\\
\midrule
$10$ & $uu^t$ & $0$ & $0$\\
$01$ & $0$ & $uu^t$ & $0$\\
$11$ & $uu^t$ & $uu^t$ & $u$\\
\bottomrule
\end{tabular}
\end{center}
For a family of cubes, let $M_s$ be the sum of $uu^t$ over its cubes with label $s$. By \eqref{eq:diagouter}, the sum of the tail vectors of the label-$11$ cubes is $\diag M_{11}$. The family therefore matches \eqref{eq:slices} if and only if
\begin{equation}\label{eq:match}
M_{10}+M_{11}=A_*,\qquad M_{01}+M_{11}=B_*,\qquad\diag M_{11}=h.
\end{equation}

\emph{Step 2: removing diagonals.} Put $v_{11}=h$, $v_{10}=p+h$, $v_{01}=q+h$ and
\[
A=A_*+v_{10}v_{10}^t+hh^t,\qquad B=B_*+v_{01}v_{01}^t+hh^t.
\]
These are symmetric, and by \eqref{eq:diagouter} $\diag A=p+(p+h)+h=0$ and $\diag B=0$. So $A$ and $B$ are alternating. Let $G_{10},G_{01},G_{11}$ be given by \cref{lem:pair}, and set $M_s=G_s+v_sv_s^t$. Then
\[
M_{10}+M_{11}=A+v_{10}v_{10}^t+hh^t=A_*,\quad M_{01}+M_{11}=B_*,\quad\diag M_{11}=0+h=h,
\]
so \eqref{eq:match} holds.

\emph{Step 3: lifting to cubes.} By \cref{lem:gram}, $M_s=\sum_{j=1}^{k_s}u_{s,j}u_{s,j}^t$ with $k_s\le\rk(G_s)+1$. Take the cubes $\cube{(s,u_{s,j})}$. Their vectors are nonzero because $s\ne0$. By \eqref{eq:match} and \eqref{eq:splitbound} they match all entries involving a pivot except possibly the three pivot-only values, and their number is
\[
\sum_s k_s\le\sum_s\rk(G_s)+3\le\tfrac32m+4,
\]
hence at most $\lfloor 3m/2\rfloor+4$.

\emph{Step 4: pivot-only entries.} The cubes $\cube{(10,0)}$, $\cube{(01,0)}$, $\cube{(11,0)}$ change $(S_{aaa},S_{bbb},S_{aab})$ by $(1,0,0)$, $(0,1,0)$, $(1,1,1)$ respectively and change nothing else. These three vectors form a basis of $\F^3$, so at most three of these cubes correct the pivot-only entries.

\emph{Step 5: the tail.} Let $C$ be the sum of all cubes chosen so far, at most $\lfloor3m/2\rfloor+7$ of them. Then $S+C\in\T_{m+2}$ vanishes on every entry involving a pivot. By \cref{rem:restrict} it is a sum of at most $D(m)$ cubes. Hence $S=(S+C)+C$ is a sum of at most $D(m)+\lfloor3m/2\rfloor+7$ cubes. (Cubes that occur twice cancel, which only lowers the count.)
\end{proof}

\begin{remark}[one coordinate at a time]\label{rem:onecoord}
With a single pivot $a$, the same argument needs cubes $\cube{(1,u)}$ whose outer squares sum to $A_*$, which has rank at most $m$. By \cref{lem:gram} this takes at most $m+1$ cubes, plus one cube $\cube{(1,0)}$ for $S_{aaa}$. This gives $D(m+1)\le D(m)+m+2$, hence $D(n)\le(n^2+3n)/2$, of the same order as the previously known bounds. Pairing the pivots replaces the cost $2m$ of two single steps by $\tfrac32m$, because the label-$11$ cubes serve both slices at once.
\end{remark}

% ===========================================================================
\section{Proof of Theorem A}\label{sec:upper}

\begin{theorem}\label{thm:upper}
For even $n$, $D(n)\le\frac{3n^2}{8}+\frac{11n}{4}$. For odd $n$, $D(n)\le\frac{3n^2}{8}+\frac{5n}{2}-\frac{15}{8}$. In particular $D(n)\le\frac{3n^2}{8}+\frac{11n}{4}$ for all $n\ge0$.
\end{theorem}

\begin{proof}
Clearly $D(0)=0$. Also $D(1)=1$, since $\T_1=\{0,\cube{(1)}\}$. For $n=2k$, apply \eqref{eq:recurrence} with $m=0,2,\dots,2k-2$, where $\lfloor3m/2\rfloor=3j$ for $m=2j$:
\[
D(2k)\le\sum_{j=0}^{k-1}(3j+7)=\frac{3k(k-1)}2+7k=\frac{3k^2+11k}{2}=\frac{3n^2}8+\frac{11n}4.
\]
For $n=2k+1$, use $m=1,3,\dots,2k-1$ and $\lfloor3(2j+1)/2\rfloor=3j+1$:
\[
D(2k+1)\le1+\sum_{j=0}^{k-1}(3j+8)=\frac{3k^2+13k+2}{2}=\frac{3n^2}8+\frac{5n}2-\frac{15}8.
\]
For $n\ge1$ the odd bound is smaller than $\tfrac38n^2+\tfrac{11}4n$.
\end{proof}

% ===========================================================================
\section{The Reed--Muller interpretation}\label{sec:codes}

\subsection{Codes}
A \emph{binary linear code} of length $L$ is a subspace $\mathcal C\subseteq\F^L$. The \emph{Hamming weight} $\wt(z)$ of a word $z$ is its number of nonzero coordinates, and the \emph{Hamming distance} of $z,z'$ is $\wt(z+z')$. The \emph{covering radius} of $\mathcal C$ is
\[
\rho(\mathcal C)=\max_{z\in\F^L}\min_{c\in\mathcal C}\wt(z+c),
\]
the largest minimum weight of a coset $z+\mathcal C$. A \emph{multilinear polynomial} in $x_1,\dots,x_n$ is an $\F$-linear combination of squarefree monomials $x_I=\prod_{i\in I}x_i$. The \emph{Reed--Muller code} $\RM(r,n)$ is the set of evaluation vectors $(f(v))_{v\in\F^n}$ of multilinear polynomials $f$ of degree at most $r$~\cite{MacWilliamsSloane1977}. \emph{Puncturing} deletes the coordinate $v=0$, giving the code $\RM(r,n)^*$ of length $2^n-1$. We write $\rho(r,n)=\rho(\RM(r,n))$ and $\rho_n=\rho(n-4,n)$.

\begin{proposition}[cf.~\cite{AmyMosca2019}]\label{prop:RM}
For $n\ge4$, the syndrome map $\Phi:\F^{2^n-1}\to\T_n$, $\Phi(z)=\sum_{v\ne0}z_v\cube v$, is surjective with kernel $\RM(n-4,n)^*$. Consequently $\ell(S)$ is the minimum weight of the coset $\Phi^{-1}(S)$, and $D(n)=\rho(\RM(n-4,n)^*)$.
\end{proposition}

\begin{proof}
$\Phi$ is surjective by the definition of $\T_n$. Let $z$ be the punctured evaluation vector of $f$ with $\deg f\le n-4$. By \cref{prop:dim}, the coordinate $s_I$ of $\Phi(z)$ is $\sum_{v\ne0}f(v)\prod_{i\in I}v_i=\sum_{v\in\F^n}g(v)$, where $g$ is the multilinear reduction of $f\cdot x_I$. It has degree at most $n-1$ because $|I|\le3$, and the term $v=0$ contributes $0$ since $I\ne\emptyset$. A squarefree monomial of degree $e<n$ takes the value $1$ at $2^{n-e}$ points, an even number, so $\sum_v g(v)=0$. Thus $\RM(n-4,n)^*\subseteq\ker\Phi$.

For dimensions: squarefree monomials are linearly independent as functions (evaluate at indicator vectors; the resulting matrix is unitriangular), so $\dim\RM(n-4,n)=\sum_{i\le n-4}\binom ni$. Puncturing is injective on $\RM(n-4,n)$: the only nonzero function supported at $v=0$ alone is $\prod_i(1+x_i)$, of degree $n$. Hence
\[
\dim\RM(n-4,n)^*=2^n-\sum_{i=0}^{3}\binom ni=2^n-1-N(n)=\dim\ker\Phi.
\]
The remaining claims follow: the representations of $S$ by cubes correspond to the words of $\Phi^{-1}(S)$, and the number of cubes is the weight.
\end{proof}

\begin{proposition}\label{prop:punct}
Let $n\ge4$ and $S\in\T_n$. The words $z\in\F^{2^n}$ whose puncturing $z^*$ satisfies $\Phi(z^*)=S$ form two cosets of $\RM(n-4,n)$, consisting of the words of even and of odd weight respectively. Their minimum weights differ by exactly one, and the smaller is $\ell(S)$. Consequently
\[
\rho_n=\rho(\RM(n-4,n))=D(n)+1 .
\]
\end{proposition}

\begin{proof}
Let $\Psi(z)=\bigl(\sum_vz_v,\Phi(z^*)\bigr)$, which records the sums of all monomials of degree at most three over the support of $z$, the constant included. Its kernel is the dual of $\RM(3,n)$, which is $\RM(n-4,n)$~\cite[Chapter~13]{MacWilliamsSloane1977}, so the words above form the two cosets $\Psi^{-1}(0,S)$ and $\Psi^{-1}(1,S)$, distinguished by the parity of the weight. Toggling the coordinate $v=0$ is a bijection between them that changes the weight by one, so their minimum weights differ by at most one, and by parity by exactly one. A word of the lighter coset has minimum weight only if its coordinate at $0$ is zero (otherwise toggling it gives a lighter word of the other coset), so its puncturing is a word of $\Phi^{-1}(S)$ of the same weight. Conversely a word of $\Phi^{-1}(S)$ extends by a zero at $v=0$. Hence the smaller minimum is $\ell(S)$ by \cref{prop:RM}, and the larger is $\ell(S)+1$. The covering radius of $\RM(n-4,n)$ is the largest minimum weight of a coset, which is $\max_S(\ell(S)+1)=D(n)+1$.
\end{proof}

By \cref{prop:punct} and the covering radii recalled in \cref{sec:intro}, $D(4)=7$, $D(5)=11$, $D(6)=17$, $D(7)=19$, $D(8)=25$ and $D(9)=31$.

\begin{corollary}\label{cor:refined}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $k\ge5$ and $k\ge4$ respectively,
\[
D(2k)\le\frac{3k^2+11k}{2}-33,\qquad D(2k+1)\le\frac{3k^2+13k+2}{2}-20.
\]
\item These bounds are strictly smaller than $n(n+1)/2+1$ for all $n\ge9$. The bounds of \cref{thm:upper} alone are smaller than $n(n+1)/2+1$ for $n=15$ and all $n\ge17$.
\item $\rho_n=D(n)+1$ obeys the same bounds plus one. In particular $\rho_n\le\frac38n^2+\frac{11}4n+1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) We have $D(9)=31$ by \cref{prop:punct} and $\rho(\RM(5,9))=32$~\cite{Khoruzhii2026upper,Khoruzhii2026lower}, and $D(10)\le32$ by Theorem~B (\cref{thm:D10}). Iterating \eqref{eq:recurrence} from these values gives
\begin{align*}
D(2k)&\le32+\sum_{j=5}^{k-1}(3j+7)=\frac{3k^2+11k}2-33,\\
D(2k+1)&\le 31+\sum_{j=4}^{k-1}(3j+8)=\frac{3k^2+13k+2}2-20.
\end{align*}
(ii) For $n=2k$, $(2k^2+k+1)-\bigl(\frac{3k^2+11k}2-33\bigr)=\frac12(k^2-9k+68)>0$, since the discriminant $81-272$ is negative. For $n=2k+1$, $(2k^2+3k+2)-\bigl(\frac{3k^2+13k+2}2-20\bigr)=\frac12(k^2-7k+42)>0$. For \cref{thm:upper} alone the differences are $\frac12(k^2-9k+2)$ for $n=2k$, positive exactly when $k\ge9$, and $\frac12(k^2-7k+2)$ for $n=2k+1$, positive exactly when $k\ge7$; see also \cref{tab:bounds}. (iii) is \cref{prop:punct}.
\end{proof}

\begin{remark}
The even case of \cref{cor:refined}(i) depends on the computer-assisted Theorem~B. Starting instead from $D(8)=25$, which follows from $\rho(\RM(4,8))=26$~\cite{GillotLangevin2024}, gives $D(2k)\le\tfrac12(3k^2+11k)-21$ for $k\ge4$. The odd case uses only $\rho(\RM(5,9))=32$.
\end{remark}

\begin{corollary}[worst-case $T$-count]\label{cor:Tcount}
Every $n$-qubit unitary that can be implemented by a circuit over $\{\mathrm{CNOT},T\}$ can be implemented over $\{\mathrm{CNOT},T\}$ (with $T^2$ and $T^4$ free) using at most $\min\{\tfrac38n^2+\tfrac{11}4n,\ \text{the bound of \cref{cor:refined}}\}$ $T$ gates. For $n=10$ at most $32$ $T$ gates suffice.
\end{corollary}

\begin{proof}
By~\cite[Proposition~3.2 and Theorem~4.2]{AmyMosca2019}, the covering radius of $\RM(n-4,n)^*$ is a tight upper bound for this $T$-count. Combine \cref{prop:RM}, \cref{thm:upper}, \cref{cor:refined} and \cref{thm:D10}.
\end{proof}

\begin{remark}
\Cref{prop:recurrence} is constructive. It uses only linear algebra over $\F$ and the canonical form of \cref{thm:canonical}, which is effectively computable by standard module-theoretic methods. We have not analysed the running time of the resulting $T$-count optimiser and leave this, and a comparison with the algorithms of~\cite{HeyfronCampbell2018,Vandaele2025,Ruiz2025}, for future work.
\end{remark}

% ===========================================================================
\section{Computational checks}\label{sec:computations}

We checked the main ingredients by exhaustive computation over $\F$.

\emph{The splitting lemma.} For $m\le5$ we computed, for every pair $(A,B)$ of alternating $m\times m$ matrices, the exact value $\lambda(A,B)$ by minimising over all $2^{\binom m2}$ alternating $G=G_{11}$. The worst case $\max_{A,B}\lambda(A,B)$ is
\begin{center}
\begin{tabular}{lccccc}
\toprule
$m$ & 1 & 2 & 3 & 4 & 5\\
\midrule
$\max\lambda(A,B)$ & 0 & 2 & 4 & 6 & 6\\
$\tfrac32m+1$ (\cref{lem:pair}) & 2.5 & 4 & 5.5 & 7 & 8.5\\
\bottomrule
\end{tabular}
\end{center}
consistent with \cref{lem:pair}. The value $6=\tfrac32\cdot4$ at $m=4$ is attained, as \cref{prop:sharp} predicts.

\emph{Exact values of $D(n)$.} For $n\le5$ we computed $D(n)$ by breadth-first search on the Cayley graph $\Cay(\T_n)$, which has $2^{N(n)}$ vertices ($2^{25}$ for $n=5$):
\[
D(1),\dots,D(5)=1,\,3,\,7,\,7,\,11.
\]
These agree with the coding picture. For $n=4$, $\RM(0,4)^*$ is the repetition code of length $15$, of covering radius $7$. For $n=5$, $D(5)=11=\rho(1,5)-1$, as \cref{prop:punct} predicts.

\begin{table}[ht]
\centering
\caption{Bounds on $D(n)$. ``exact/known'': exact values computed here for $n\le5$, the values $\rho_n-1$ from \cref{prop:punct} for $6\le n\le9$, and Theorem~B for $n=10$; ``Thm~A'': \cref{thm:upper}; ``Cor.'': \cref{cor:refined}; ``V'': $n(n+1)/2+1$ from~\cite{Vandaele2025}.}\label{tab:bounds}
\begin{tabular}{rrcrrr}
\toprule
$n$ & $N(n)$ & exact/known & Thm~A & Cor. & V\\
\midrule
1 & 1 & 1 & 1 & -- & 2\\
2 & 3 & 3 & 7 & -- & 4\\
3 & 7 & 7 & 9 & -- & 7\\
4 & 14 & 7 & 17 & -- & 11\\
5 & 25 & 11 & 20 & -- & 16\\
6 & 41 & 17 & 30 & -- & 22\\
7 & 63 & 19 & 34 & -- & 29\\
8 & 92 & 25 & 46 & -- & 37\\
9 & 129 & 31 & 51 & 31 & 46\\
10 & 175 & 31--32 & 65 & 32 & 56\\
12 & 298 & & 87 & 54 & 79\\
16 & 696 & & 140 & 107 & 137\\
20 & 1350 & & 205 & 172 & 211\\
30 & 4525 & & 420 & 387 & 466\\
40 & 10700 & & 710 & 677 & 821\\
\bottomrule
\end{tabular}
\end{table}

% ===========================================================================
\section{Full syndromes and moments}\label{sec:syndromes}

The following sections prove Theorem~B and \cref{thm:ranktwo}. From now on we work with point sets rather than with tensors. This is the natural language for the finite arguments below, and it makes the parity of a decomposition visible.

\subsection{Points and full syndromes}
A \emph{monomial} is a product $x_I=\prod_{i\in I}x_i$ over a subset $I\subseteq\{1,\dots,n\}$, regarded as a function on $\F^n$; the empty product is the constant function $e=1$. For a finite list $P$ of points of $\F^n$, its \emph{full syndrome} $\sigma(P)$ records the sums
\[
\sigma(P)_I=\sum_{p\in P}x_I(p)\in\F\qquad(|I|\le3).
\]
Two equal points of a list cancel in every sum, so a list and the set of points occurring in it an odd number of times have the same full syndrome. Since the $1+N(n)$ monomials of degree at most three are linearly independent functions, every vector of $\F^{1+N(n)}$ is the full syndrome of some set. We call such a vector a \emph{full syndrome}, and for a full syndrome $m$ we write
\[
m(f)=\sum_{p\in P}f(p)
\]
for any $P$ with $\sigma(P)=m$ and any polynomial $f$ whose multilinear reduction has degree at most three; this does not depend on the choice of $P$. The \emph{full weight} $\mathrm w(m)$ is the least size of a set $P$ with $\sigma(P)=m$. The constant moment $m(e)=|P|\bmod2$ is the \emph{parity} of $m$, and $m$ is \emph{even} or \emph{odd} accordingly.

By \cref{prop:dim}, $s_I(\cube p)=x_I(p)$ for $I\ne\emptyset$. Hence the nonconstant part of $\sigma(P)$ is exactly the signature tensor $\sum_{p\in P,\,p\ne0}\cube p\in\T_n$, and a full syndrome is the same as a pair $(S,c)$ with $S\in\T_n$ and $c\in\F$. The origin contributes only to the constant moment.

\begin{remark}\label{rem:parity}
By \cref{prop:punct}, the two full syndromes $(S,0)$ and $(S,1)$ have full weights $\ell(S)$ and $\ell(S)+1$ in some order. In particular, to prove $D(n)\le d$ it suffices to show that every full syndrome of one fixed parity has full weight at most $d$, or that every full syndrome has full weight at most $d+1$.
\end{remark}

\subsection{Affine changes, translations and pure syndromes}
An invertible affine map $\alpha$ of $\F^n$ maps polynomials of degree at most three to polynomials of degree at most three. It therefore acts on full syndromes by $\sigma(P)\mapsto\sigma(\alpha(P))$ and preserves full weight. Two full syndromes in the same orbit are called \emph{affinely equivalent}.

A full syndrome is \emph{pure} if all its moments of degree at most two vanish, the constant included.

\begin{lemma}\label{lem:translate}
If $\sigma(P)$ is pure, then $\sigma(P+t)=\sigma(P)$ for every $t\in\F^n$.
\end{lemma}

\begin{proof}
For $|I|\le3$ the function $x\mapsto x_I(x+t)$ equals $x_I$ plus a polynomial of degree less than $|I|$. Summed over $P$, the latter contributes zero.
\end{proof}

\begin{lemma}[overlap]\label{lem:overlap}
Let $Q$ be a nonempty set and $\pi$ a nonzero pure full syndrome. Then $\mathrm w(\sigma(Q)+\pi)\le|Q|+\mathrm w(\pi)-2$.
\end{lemma}

\begin{proof}
Let $\sigma(P)=\pi$ with $|P|=\mathrm w(\pi)\ge1$, and pick $p\in P$, $q\in Q$. By \cref{lem:translate}, $P'=P+(p+q)$ also represents $\pi$, and $q\in Q\cap P'$. The symmetric difference $Q\triangle P'$ represents $\sigma(Q)+\pi$ and has at most $|Q|+|P|-2$ points.
\end{proof}

\subsection{Moments of affine functions}\label{sec:moments}
Let $V$ be the $n$-dimensional space of linear functions on $\F^n$ and $\mathcal A=\F e\oplus V$ the space of affine functions. For affine $f,g,h$ the product $fgh$ has degree at most three, so $m(fgh)$ is defined. For a full syndrome $m$ we use:
\begin{itemize}[leftmargin=2em]
\item the \emph{first moment} $x\mapsto m(x)$ on $V$, identified with the vector $\sum_{p\in P}p$;
\item the \emph{Gram matrix} of an affine function $f$, the symmetric form $M_f(g,h)=m(fgh)$ on $\mathcal A$;
\item the \emph{covariance} $B(x,y)=m(xy)$ and the \emph{cubic form} $\Theta(x,y,z)=m(xyz)$ on $V$, with contractions $\Theta_x=\Theta(x,-,-)$.
\end{itemize}
Since $x^2=x$ as functions, $B(x,x)=m(x)$ and $\Theta(x,x,y)=B(x,y)$. Translating $P$ by $t$ adds $|P|\,t$ to the first moment. An odd full syndrome can therefore be translated to have first moment zero; we then call it \emph{centered}. For a centered odd syndrome, $B$ is alternating, and the \emph{centered rank} is $\rk(B)$. Write $R=\ker B$. Since $\Theta_x(x,y)=B(x,y)$, we have $\Theta_xx=Bx$ and $\diag\Theta_x=Bx$ in any basis.

For an even full syndrome with first moment $u$, the Gram matrix $M_e$ on $\mathcal A$ is called its \emph{full affine Gram matrix}. It is nonalternating exactly when $u\ne0$.

% ===========================================================================
\section{Matching through degree two}\label{sec:gram10}

\subsection{Realising a Gram matrix}
A finite set $Q$ \emph{realises} a symmetric form $M$ on $\mathcal A$ if
\[
\sum_{q\in Q}g(q)h(q)=M(g,h)\qquad\text{for all }g,h\in\mathcal A.
\] Since $g^2=g=eg$ as functions, a realisable $M$ satisfies $M(g,g)=M(e,g)$ for all $g$. For $f\in\mathcal A$ the Gram matrix $M_f$ satisfies this condition and has $e+f$ in its kernel.

\begin{lemma}[Gram matching]\label{lem:grammatch}
Let $M$ be a symmetric form on $\mathcal A$ of rank $s$ with $M(g,g)=M(e,g)$ for all $g$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $M$ is not alternating, it is realised by a set of $s$ affinely independent points, and $s\equiv M(e,e)\pmod 2$.
\item If $M$ is alternating, it is realised by a list of at most $s+2$ points, and by the empty set if $s=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
A point $p$ corresponds to the evaluation functional $g\mapsto g(p)$ on $\mathcal A$; the functionals of this form are exactly those taking the value $1$ at $e$. A list of functionals $\varphi_1,\dots,\varphi_k$ realises $M$ when $\sum_i\varphi_i(g)\varphi_i(h)=M(g,h)$.

(i) By \cref{lem:gram}, $M$ is congruent to $I_s\oplus0$, so $M=\sum_{i=1}^s\varphi_i\otimes\varphi_i$ for linearly independent functionals $\varphi_i$. The hypothesis gives $\sum_i\varphi_i(g)\bigl(\varphi_i(e)+1\bigr)=M(e,g)+M(g,g)=0$ for all $g$, so $\varphi_i(e)=1$ for every $i$ by independence. Thus each $\varphi_i$ is a point evaluation, and the points are affinely independent. Finally $M(e,e)=\sum_i\varphi_i(e)=s$.

(ii) Now $M(e,g)=M(g,g)=0$, so $e$ lies in the radical of $M$. Write $\mathcal A=\operatorname{rad}M\oplus W$ with $W$ nonsingular of dimension $s$. The even-weight subspace $L\subseteq\F^{s+2}$ with the dot product has radical spanned by the all-ones vector $\mathbf 1$, and a complement $L'$ of $\mathbf 1$ in $L$ is nonsingular alternating of dimension $s$, hence isometric to $W$ by \cref{lem:gram}. Define a linear map $\Psi:\mathcal A\to L$ by an isometry $W\to L'$, by $\Psi(e)=\mathbf 1$, and by $\Psi=0$ on a complement of $e$ in $\operatorname{rad}M$. Then $\Psi(g)\cdot\Psi(h)=M(g,h)$, and the coordinate functionals of $\Psi$ take the value $1$ at $e$. They are $s+2$ point evaluations realising $M$.
\end{proof}

We write $\mu(M)$ for the least size of a set realising $M$. Thus $\mu(M)=\rk(M)$ if $M$ is nonalternating, $\mu(M)\le\rk(M)+2$ if $M$ is alternating and nonzero, and $\mu(0)=0$. For a centered odd syndrome the full affine Gram matrix is $M_e=(1)\oplus B$ in the decomposition $\mathcal A=\F e\oplus V$. It is nonalternating of rank $\rk(B)+1$, so it is realised by $\rk(B)+1$ points.

\subsection{Halves}
For a nonconstant affine function $f$, the \emph{half} $\{f=1\}$ is an affine hyperplane. The following principle drives all reductions.

\begin{lemma}[halving]\label{lem:halving}
Let $m$ be a full syndrome on $\F^n$, let $f$ be a nonconstant affine function, and let $Q\subseteq\{f=1\}$ realise $M_f$. Then $m+\sigma(Q)$ is the full syndrome of a set contained in the complementary half $\{f=0\}$. Identifying that hyperplane with $\F^{n-1}$, we obtain a full syndrome $m'$ in $n-1$ variables, the \emph{residual}, with
\[
\mathrm w(m)\le|Q|+\mathrm w(m').
\]
The parity of $m'$ is $m(e)+|Q|$, and the Gram matrix of $m'$ on its own affine functions is the restriction of $M_{e+f}$, independently of the choice of $Q$.
\end{lemma}

\begin{proof}
After an affine change we may assume $f=x_n$. Every monomial of degree at most three containing $x_n$ has the form $fgh$ with $g,h$ affine, so $m+\sigma(Q)$ vanishes on all such monomials. A full syndrome with this property is represented by a set in $\{x_n=0\}$: represent its restriction to the monomials in $x_1,\dots,x_{n-1}$ by points of $\F^{n-1}$ and append the coordinate $x_n=0$. The statement about the Gram matrix holds because $(e+f)(q)=0$ for $q\in Q$.
\end{proof}

We say that the half $\{f=1\}$ has \emph{Gram rank} $\rk(M_f)$. Since $M_f$ is realised by $\rk(M_f)$ points when it is nonalternating, the Gram rank of a half is congruent to its parity $m(f)$ whenever the half is nonalternating, and it is even when the half is alternating. In particular every even half has even Gram rank and every odd half has odd Gram rank.

\begin{lemma}[halves of a centered syndrome]\label{lem:halves}
Let $m$ be a centered odd full syndrome and $0\ne x\in V$. Put
\[
F_x=B+\Theta_x+(Bx)(Bx)^t.
\]
Then $F_x$ is alternating and $F_xx=0$. The half $\{x=1\}$ is even, of Gram rank $\rk(\Theta_x)$, and is nonalternating exactly when $Bx\ne0$. The half $\{x=0\}$ is odd, of Gram rank $1+\rk(F_x)$. Consequently, in \cref{lem:halving}, the residual left after matching $\{x=1\}$ is odd of centered rank $\rk(F_x)$, and the residual left after matching $\{x=0\}$ is even, with full affine Gram rank $\rk(\Theta_x)$ and with nonzero first moment exactly when $Bx\ne0$.
\end{lemma}

\begin{proof}
On $\{x=1\}$ the functions $e$ and $x$ agree, so $M_x(e,-)=M_x(x,-)$ and $e+x\in\ker M_x$. As $V$ is a complement of $e+x$ in $\mathcal A$, $\rk(M_x)=\rk(M_x|_V)=\rk(\Theta_x)$. Its parity is $m(x)=0$ and its diagonal is $\diag\Theta_x=Bx$. For the other half, $M_{e+x}(e,e)=m(e)+m(x)=1$, $M_{e+x}(e,y)=m(y)+m(xy)=B(x,y)$ and $M_{e+x}|_V=B+\Theta_x$. Eliminating the row and column of $e$ gives $1+\rk(F_x)$. The diagonal of $F_x$ is $0+Bx+Bx=0$, and $F_xx=Bx+Bx+(Bx)\,B(x,x)=0$. By \cref{lem:halving} the full affine Gram matrix of a residual is the restriction of the complementary Gram matrix, which has the same rank because the complementary half function lies in its kernel. Full affine Gram rank is invariant under translation, and for an odd syndrome it equals one plus the centered rank, since after centering it is $(1)\oplus B$.
\end{proof}

\begin{lemma}[adding one point]\label{lem:addpoint}
An even full syndrome in $n$ variables whose full affine Gram matrix has rank $k\ge4$ becomes, after adding a suitable point, an odd syndrome of centered rank at least $4$.
\end{lemma}

\begin{proof}
If the first moment $u$ is zero, add the origin: the result is centered with covariance $M_e|_V$, of rank $k$. Otherwise let $Q=M_e|_V$, a symmetric matrix with $\diag Q=u$. Adding a point $v$ and translating by the new first moment $u+v$ gives the centered covariance
\[
Q+uu^t+uv^t+vu^t .
\]
On $\ker u$ this restricts to $Q|_{\ker u}$, whose rank is $k-2$: indeed $M_e$ has the nonsingular block $\left(\begin{smallmatrix}0&1\\1&*\end{smallmatrix}\right)$ on $e$ and a linear function $y$ with $u(y)=1$, and its Schur complement is congruent to $Q|_{\ker u}$. The cross row between $\ker u$ and $y$ equals $Q(y,-)+v$ on $\ker u$, and can be made arbitrary by the choice of $v$. If $k\ge6$ we are done. If $k=4$, choose it nonzero on the radical of $Q|_{\ker u}$; this raises the rank to $4$.
\end{proof}
% ===========================================================================
\section{Inputs}\label{sec:inputs}

We list the inputs to \cref{thm:odd33}, the first part of the proof of \cref{thm:D10}. The further reductions for even full syndromes are given in \cref{app:evenred}. Results marked \emph{external} are taken from the literature. We prove~\ref{in:eight} and~\ref{in:pair} in \cref{app:eight,app:pairs} by computer-assisted arguments of the same kind as in the main text. The last input is computed in \cref{sec:catalogue}.

\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=3em]
\item\label{in:radii} \emph{Covering radii} (external). The covering radii of $\RM(3,7)$, $\RM(4,8)$ and $\RM(5,9)$ are $20$~\cite{GaoKanLiWang2022}, $26$~\cite{GillotLangevin2024} and $32$~\cite{Khoruzhii2026upper,Khoruzhii2026lower}. Since every full syndrome has full weight at most the covering radius and odd ones have odd weight, every odd full syndrome in $7,8,9$ variables has full weight at most $19,25,31$, and every even one at most $20,26,32$.
\item\label{in:pure10} \emph{Pure syndromes in ten variables} (external upper bound). Every pure full syndrome in ten variables has full weight at most $32$~\cite{KGP2026}. Equality holds for the example of~\cite[Lemma~2]{Khoruzhii2026lower}, as we prove in \cref{app:witness10}. Equivalently, the covering radius of $\RM(6,10)$ in $\RM(7,10)$ is $32$.
\item\label{in:eight} \emph{Eight variables} (\cref{app:eight}, using~\cite{GaoKanLiWang2022,ZhaoWu2026,GillotLangevin2024}). Let $m$ be a full syndrome in eight variables.
\begin{enumerate}[label=(\alph*)]
\item If $m$ is even with nonzero first moment, then $\mathrm w(m)\le24$ (\cref{prop:even8}); if moreover its full affine Gram rank is at least $6$, then $\mathrm w(m)\le22$ (\cref{prop:even8six}).
\item If $m$ is odd of centered rank at least $4$, then $\mathrm w(m)\le23$ (\cref{prop:odd8}).
\item If $m$ is even with zero first moment and covariance of rank at least $4$, then $\mathrm w(m)\le24$. This follows from the classification in~\cite[\S6.2]{GillotLangevin2024}; see \cref{prop:even8zero}.
\end{enumerate}
\item\label{in:pair} \emph{Deficient pairs} (\cref{prop:pairs}). Let $m$ be a centered odd full syndrome in ten variables with $\rk(B)\ge6$, such that $\rk(\Theta_x)\ge8$ for every $x\notin R$. Then there are $a,b\in V$ with
\[
B(a,b)=1,\qquad\rk(\Theta_a)=\rk(\Theta_b)=8,\qquad \Theta_ab+B(a+b)\ne0 .
\]
\item\label{in:cat} \emph{The nine-variable catalogue} (computed here, seeded by~\cite{Khoruzhii2026upper}). The $348$ orbits of nonzero pure full syndromes in nine variables under $\mathrm{GL}(9,2)$, with representatives, stabiliser generators and certified completeness; see \cref{sec:catalogue}.
\end{enumerate}

The upper bound $\rho(\RM(5,9))\le32$ of~\cite{Khoruzhii2026upper} relies on a computation, and the relative upper bound in~\ref{in:pure10} was obtained in~\cite{KGP2026} by exhibiting representatives for all relevant orbits. We have not recomputed the external results.

% ===========================================================================
\section{Nine variables}\label{sec:nine}

\subsection{The catalogue of pure nine-variable syndromes}\label{sec:catalogue}
A pure full syndrome in nine variables is determined by its cubic form $\Theta$, which is then alternating: $\Theta(x,x,y)=B(x,y)=0$. These forms make up a space of dimension $\binom93=84$. We computed one representative support for each of $348$ nonzero orbits under $\mathrm{GL}(9,2)$, together with generators of its stabiliser. The supports were taken from the data of~\cite{Khoruzhii2026upper} and improved by symmetric differences with affine four-flats; their sizes are as follows.
\begin{center}
\begin{tabular}{lcccccccccccc}
\toprule
size & 8 & 12 & 14 & 16 & 18 & 20 & 22 & 24 & 26 & 28 & 30 & 32\\
\midrule
orbits & 1 & 1 & 1 & 1 & 4 & 5 & 13 & 114 & 167 & 38 & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}
We checked that each support is pure with the stated cubic form and that the listed maps preserve it. Distinctness of the $348$ orbits is certified by an invariant computed on the nonsingular quotient of each form: an iterated colour refinement of vectors and covectors, which is canonical because a change of basis only permutes the colours. Completeness is certified by orbit counting. A chain of pointwise stabilisers gives the order $o_j$ of the stabiliser of the $j$-th quotient form, and the full stabiliser in $\mathrm{GL}(9,2)$ has order $O_j=o_j\prod_{i=n_j}^{8}(2^9-2^i)$, where $n_j$ is the quotient dimension. We then checked the integer identity
\[
1+\sum_{j=1}^{348}\frac{|\mathrm{GL}(9,2)|}{O_j}=2^{84}.
\]

\begin{proposition}[nine-variable endpoints]\label{prop:endpoints}
Up to affine equivalence there is exactly one odd full syndrome in nine variables of full weight $31$ and exactly one even full syndrome of full weight $32$. Both have pure part in the \emph{exceptional orbit} $\mathcal E$, the unique orbit of the catalogue with a representative of size $32$, whose cubic form is $\sum x_ix_jx_k$ over the thirteen triples
\[
ijk\in\{036,246,156,237,147,247,057,157,138,048,148,258,678\},
\]
with coordinates numbered from zero.
\end{proposition}

\begin{proof}[Sketch]
By~\ref{in:radii} odd and even weights are at most $31$ and $32$. Centered odd syndromes of centered rank at least $4$ have weight at most $27$ (\cref{prop:nine27} below). An odd syndrome of centered rank zero is a pure syndrome plus the origin; translating a pure support to contain the origin and removing it shows that its weight is at most the weight of the pure part minus one, so weight $31$ forces the pure part to lie in $\mathcal E$, all other orbits having representatives of size at most $30$. That $\mathcal E$ has weight exactly $32$ follows from the lower bound of~\cite[Lemma~1]{Khoruzhii2026lower}, since it is the only orbit not represented by $30$ points. Centered rank two is treated in \cref{prop:nine29}, and gives at most $29$. Finally an even syndrome of weight $32$ must give odd weight $31$ after adding any point, hence centered rank zero after adding any point; by the formula in the proof of \cref{lem:addpoint} this forces the first moment and the covariance to vanish, so the syndrome is pure, in $\mathcal E$.
\end{proof}

\subsection{Centered rank two}
\begin{proposition}\label{prop:nine29}
Let $Y$ be a centered odd full syndrome in nine variables of centered rank $2$, let $L$ be the image of $B$ and $P=L\setminus\{0\}$. Then $\mathrm w(Y)\le29$, with equality exactly when the pure syndrome $Y+\sigma(P)$ lies in $\mathcal E$; otherwise $\mathrm w(Y)\le27$.
\end{proposition}

\begin{proof}
The three points of $P=\{u,v,u+v\}$ are centered and have covariance $uv^t+vu^t=B$, so $\pi=Y+\sigma(P)$ is pure, and $\mathrm w(Y)\ge\mathrm w(\pi)-3$. If $\pi=0$ there is nothing to prove. Otherwise transport $\pi$ to its catalogue entry and use the supports of that entry. A support of size $s$ that can be translated to share $j$ points with $P$ gives $\mathrm w(Y)\le s+3-2j$. A translate of a support contains two points of $P$ exactly when the support has a pair with difference in $L\setminus\{0\}$, and contains all of $P$ exactly when it has a triple whose two-dimensional space of differences is $L$ (a triple of distinct points is an affine plane minus one point).

We closed the sets of pair differences and of planes of differences of the catalogue supports, and of $19$ further checked supports of the same forms, under the stabiliser generators. For each of the $38$ entries of size $28$ and every two-dimensional subspace $L$, some support in the closure has a pair with difference in $L\setminus\{0\}$; for both entries of size $30$, every two-dimensional subspace occurs as a plane of differences; with \cref{lem:overlap} for supports of size at most $26$, this gives $\mathrm w(Y)\le27$ whenever $\pi\notin\mathcal E$. For $\mathcal E$, the closure of the planes of differences of the catalogue support and one further support covers all $43{,}435$ two-dimensional subspaces of $\F^9$, so three overlaps are always possible and $\mathrm w(Y)\le32+3-6=29$. Conversely $\mathrm w(Y)\ge32-3=29$ in this case.
\end{proof}

The stabiliser of a form in $\mathcal E$ has exactly five orbits on two-dimensional subspaces. Since a centered syndrome determines its plane $L$ and its pure remainder, there are exactly five affine equivalence classes of odd nine-variable syndromes of centered rank two and full weight $29$.

\begin{remark}
The upper bound $29$ in \cref{prop:nine29} needs only the catalogue and the overlap tests. It is independent of the ten-variable results of \cref{sec:ranktwo}. The same arguments show that an even nine-variable syndrome with zero first moment and covariance of rank two has full weight at most $28$, and one with nonzero first moment and full affine Gram rank two has full weight at most $30$.
\end{remark}

\subsection{Centered rank at least four}

\begin{proposition}\label{prop:nine27}
Every odd full syndrome in nine variables of centered rank at least $4$ has full weight at most $27$. Consequently every even full syndrome in nine variables whose full affine Gram rank is at least $4$ has full weight at most $28$.
\end{proposition}

The second statement follows from the first by \cref{lem:addpoint}. The proof of the first combines the algebraic argument below with a finite computation, \cref{lem:seven}, whose proof is in \cref{sec:seven}.

\begin{lemma}[seven-point test]\label{lem:seven}
No centered odd full syndrome in nine variables of centered rank at least $4$ and full weight greater than $27$ has a direction $a\notin R$ with $\rk(F_a)=6$.
\end{lemma}

\begin{proof}[Proof of \cref{prop:nine27}]
Let $Y$ be centered, with $\rk(B)\ge4$, and suppose $\mathrm w(Y)>27$. We use \cref{lem:halves,lem:halving} and the eight-variable bounds~\ref{in:eight}.

\emph{Nonradical directions.} Let $a\notin R$. The even half $\{a=1\}$ is nonalternating of even rank $\rk(\Theta_a)$. If $\rk(\Theta_a)\le4$, either the odd half has rank at least $5$, and matching the even half leaves an odd residual of centered rank at least $4$, giving $4+23$; or the odd half has rank at most $3$, and matching it leaves an even residual with nonzero first moment, giving $3+24$. Hence $\rk(\Theta_a)\ge6$. If the odd half had rank at most $5$, matching it would leave an even residual with nonzero first moment and full affine Gram rank $\rk(\Theta_a)\ge6$, giving $5+22$. Rank $7$ is excluded by \cref{lem:seven}. Hence $\rk(F_a)=8$, the maximum possible since $F_aa=0$.

\emph{Labels.} The symmetric form $\Theta_a$ has even rank on a nine-dimensional space, so it has a nonzero kernel vector $k$. Then $k\ne a$ because $\Theta_aa=Ba\ne0$, and $B(a,k)=\Theta_a(a,k)=0$. Put $c=a+k$. Then
\[
F_ca=Ba+\Theta_ca+(Bc)\,B(c,a)=Ba+(\Theta_aa+\Theta_ak)+0=0,\qquad F_cc=0 .
\]
Since $a,c$ are independent, $\rk(F_c)\le6$, so $c\in R$. This holds for every nonzero $k\in\ker\Theta_a$. If $k\ne k'$ were two of them, then $k+k'=c+c'\in R$ would be a third, and $a=c''+k+k'$ would lie in $R$. Therefore $\ker\Theta_a=\langle k\rangle$, $\rk(\Theta_a)=8$, and the \emph{label} $c(a)=a+k$ lies in $R\setminus\{0\}$, while $k\notin R$.

\emph{Radical directions.} Let $0\ne c\in R$. If some $a\notin R$ had $\Theta_ca=0$, then $\Theta_ac=0$ and $c$ would be the kernel vector of $\Theta_a$, which is not in $R$. Hence $\ker\Theta_c\subseteq R$ and $\rk(\Theta_c)\ge4$. Put $G_c=\Theta_c+B=F_c$. If $\rk(G_c)\le2$, the odd half $\{c=0\}$ has rank at most $3$, and matching it leaves an even residual with zero first moment and covariance $\Theta_c$ of rank at least $4$, giving $3+24$. So $\rk(G_c)\ge4$.

\emph{Counting.} For $a\notin R$ we have $G_ca=\Theta_ac+\Theta_aa=\Theta_a(a+c)$, so $a\in\ker G_c$ exactly when $c=c(a)$. Also $\ker G_c\cap R=\ker\Theta_c$. Hence
\begin{equation}\label{eq:labelcount}
2^9-|R|=\sum_{0\ne c\in R}\Bigl(2^{9-\rk(G_c)}-2^{9-\rk(\Theta_c)}\Bigr).
\end{equation}
If $\rk(B)\ge6$, the left side is at least $504$, while there are at most seven labels, each contributing less than $32$. It remains to exclude $\rk(B)=4$, where the left side is $480$ and there are $31$ labels.

\emph{Rank four.} Write $V=W\oplus R$ with $W$ symplectic of dimension four and $\dim R=5$, and let $P=\Theta|_{R^3}$, an alternating trilinear form on $R$, with contractions $P_c$. Two observations hold throughout. First, $\Theta_a|_R\ne0$ for $a\notin R$: otherwise $\Theta_a$ would map $R$ injectively (as $\ker\Theta_a\cap R=0$) into the four-dimensional annihilator of $R$. Second, a label $c$ with $\rk(G_c)=4$ and $\rk(\Theta_c)=8$ has $\rk(P_c)=4$, because $R$ then surjects onto $V/\ker G_c$. Up to linear equivalence $P$ is zero, a volume form on a three-dimensional quotient of $R$, or $d^*\wedge H$ for a decomposition $R=\langle d\rangle\oplus U$ with $H$ symplectic on the four-space $U$; this is the classification of bivectors in dimension five by rank.

\emph{Case $P=0$.} Put $X_w=\Theta_w|_R$ for $w\in W$; it is unchanged by replacing $w$ with $w+t$, $t\in R$, and nonzero for $w\ne0$. If some $X_w$ had rank four, all $32$ directions $w+t$ would have the same label, namely the kernel vector of $X_w$, and $\ker G_c$ would contain $R$ and $w$, contradicting $\rk(G_c)\ge4$. So $w\mapsto X_w$ embeds $W$ as a four-dimensional space of alternating forms on $R$ of rank two. Such a space consists of the forms $\alpha\wedge\beta$ with a common factor $\alpha$: the two-dimensional images of any two members meet in a line, and a short argument with three images shows that all contain a common line. For $0\ne c\in\ker\alpha$ the map $w\mapsto X_wc$ has rank exactly one, so $\Theta_c$ has zero $R\times R$ block and a cross block of rank one. Its kernel, which lies in $R$, then has dimension four, so $\Theta_c$ has odd rank $5$, impossible for an alternating form.

\emph{Case $P$ a volume form on a three-dimensional quotient.} Let $D=\ker P$, of dimension two. If all three nonzero $\Theta_d$, $d\in D$, had rank four, they would vanish on $R$ and induce nonsingular forms on $W$, as would the $\Theta_d+B$; this gives a three-dimensional space of $4\times4$ alternating matrices whose nonzero members are all nonsingular, impossible since the Pfaffian is quadratic and cannot equal the indicator of the nonzero vectors of a three-space. Fix $d\in D$ with $\rk(\Theta_d)\ge6$. By the second observation no label has $\rk(G_c)=4$ and $\rk(\Theta_c)=8$, and rank-four $\Theta_c$ contribute nothing to~\eqref{eq:labelcount}. If $c\notin D$ and $\rk(\Theta_c)=6$, then $\ker\Theta_c=\ker P_c\ni d$, so $c\in\ker\Theta_d$. Thus at most $10$ labels have $\rk(G_c)=4$; they contribute at most $24$ each, the others at most $6$ each, and the total is less than $480$.

\emph{Case $P=d^*\wedge H$.} Every $c\in R\setminus U$ has $\rk(P_c)=4$, hence $\rk(\Theta_c)=8$ because $\ker\Theta_c\subseteq\ker P_c$. For $0\ne c\in U$, $\ker P_c$ is the $H$-orthogonal $c^{\perp_H}\subseteq U$, so $\rk(\Theta_c)$ is six or eight, and if it is six then $\ker\Theta_c=c^{\perp_H}$. In that case every nonzero $b\in c^{\perp_H}$ also has $\rk(\Theta_b)=6$, since $\ker\Theta_b$ contains $b$ and $c$. Any two directions of $U$ have a common nonzero $H$-orthogonal direction, so rank six would then hold for all nonzero $c\in U$. Choose lifts of $W$ with $\Theta(w,d,U)=0$, which is possible because $P(d,-,-)=H$ is nonsingular on $U$, and put $X_w=\Theta_w|_U$. If all $\Theta_c$, $0\ne c\in U$, had rank six, every $X_w$ would vanish on all $H$-orthogonal pairs, so $H^{-1}X_w$ would preserve every line and $X_w$ would be a multiple of $H$; then $\Theta_{w+\epsilon d}|_R=0$ for some $\epsilon\in\F$, contradicting the first observation. Hence $\rk(\Theta_c)=8$ for every $0\ne c\in R$. Let $p,q$ be the numbers of labels with $\rk(G_c)=4$ and $6$. By~\eqref{eq:labelcount}, $30p+6q=480$ and $p+q\le31$, so $p\ge13$. All such labels have the form $c=d+u$, $u\in U$. Eliminating the nonsingular block $H$ from $G_{d+u}$ leaves the block
\[
\Theta_d|_W+B|_W+\Theta_u|_W+X^uH^{-1}(X^u)^t,\qquad X^u(w,v)=X_w(u,v),
\]
on $W$, which must vanish for at least $13$ of the $16$ values of $u$. Its entries are polynomials of degree at most two in $u$, and a nonzero quadratic Boolean polynomial in four variables has at least four nonzeros, so the block vanishes identically. Polarising the quadratic part gives $X_wH^{-1}X_z+X_zH^{-1}X_w=0$ for $w,z\in W$. Let $\beta$ be the polar form of the Pfaffian on $4\times4$ alternating matrices, which is nonsingular. A direct computation gives
\[
[H^{-1}A,H^{-1}C]=\beta(A,C)I+\beta(H,A)H^{-1}C+\beta(H,C)H^{-1}A .
\]
Applied to $A=X_w$, $C=X_z$ for independent $w,z$, it shows that the five-dimensional span of $H$ and the $X_w$ (five-dimensional by the first observation) is totally isotropic for $\beta$ on a six-dimensional space, a contradiction.

This proves \cref{prop:nine27}, given \cref{lem:seven}.
\end{proof}

\subsection{The seven-point test}\label{sec:seven}
We describe the computation proving \cref{lem:seven}. Suppose $Y$ is a counterexample and $a\notin R$ has $\rk(F_a)=6$, so that the odd half $\{a=0\}$ has Gram rank $7$. By the first part of the proof above, every nonradical direction has $\rk(\Theta_x)\ge6$. Match the odd half by seven points; they are affinely independent by \cref{lem:grammatch}. The even residual on $\{a=1\}$, an eight-variable syndrome, has nonzero first moment and full affine Gram rank at least $6$, and must cost more than $20$. Moreover the seven points can be replaced by other matches with the same Gram matrix: for any four of them, toggling the affine three-flat they span exchanges them for the complementary four points of that flat. An affine three-flat has zero moments through degree two, and its cubic moments depend only on its direction, so each of the $35$ replacements changes the residual by a known pure syndrome. Every one of these $35$ residuals must also cost more than $20$.

The cost-$20$ test is the same finite search used in \cref{sec:search}. An exhaustive computation keeps the three-dimensional direction spaces that keep a residual uncovered, and prunes them by two incidence conditions forced by affine independence: each of the four triangular faces of a tetrahedron lies in at least four eligible three-spaces, and each tetrahedron has three five-point extensions, each giving at least five eligible hyperplanes in the four-space it spans. For every surviving residual it records an affine invariant, the histogram of unordered pairs of Gram ranks over the $255$ cuts; there are $530$ residual records with $336$ distinct profiles. It then reconstructs all possible seven-point configurations from eligible three-spaces (for a three-space and a prescribed nonzero sum of four points there is a unique tetrahedron up to translation), $19{,}485$ in all, recentres the resulting nine-variable target, and applies the elementary rank exclusions of the proof above together with the profile test to every residual of a new seven-point match on every nonradical cut with odd rank $7$. No configuration survives.
% ===========================================================================
\section{Ten variables: first reductions}\label{sec:tenred}

\begin{theorem}\label{thm:D10}
$31\le D(10)\le32$ and $32\le\rho(\RM(6,10))\le33$.
\end{theorem}

\begin{theorem}\label{thm:odd33}
Every odd full syndrome in ten variables has full weight at most $33$.
\end{theorem}

We prove \cref{thm:odd33} in \cref{sec:tenred,sec:pivots,sec:search}. It gives $\mathrm w(m)\le34$ for every even full syndrome $m$, by toggling the origin. In \cref{sec:even10} we exclude full weight $34$ and deduce \cref{thm:D10}.

Until the end of \cref{sec:search}, $m$ is a centered odd full syndrome in ten variables with $\mathrm w(m)>33$, and we derive a contradiction. Recall that by \cref{lem:halving} matching a half by $\mu$ points and representing the residual by $w$ points shows $\mathrm w(m)\le\mu+w$. We write such an estimate briefly as $\mu+w$.

\begin{proposition}\label{prop:cuts10}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rk(B)\ge4$.
\item For every $x\notin R$, $\rk(\Theta_x)\ge8$ and $1+\rk(F_x)\ge7$.
\item For every $0\ne x\in R$, $\rk(\Theta_x)\ge6$ and $\rk(F_x)\ge6$.
\end{enumerate}
In particular every half $\{f=1\}$, $f$ nonconstant, has Gram rank at least $6$, and at least $7$ if $M_f$ is nonalternating.
\end{proposition}

\begin{proof}
(i) Suppose $\rk(B)\le2$. Match $M_e=(1)\oplus B$ by a set $Q$ of $\rk(B)+1$ points. The difference $m+\sigma(Q)$ is pure, so by~\ref{in:pure10} it has full weight at most $32$. If it is zero, $\mathrm w(m)\le3$; otherwise \cref{lem:overlap} gives $\mathrm w(m)\le\rk(B)+1+32-2\le33$.

(ii) Let $x\notin R$, and put $p=\rk(\Theta_x)$, the even Gram rank of the nonalternating half $\{x=1\}$, and $q=1+\rk(F_x)$, the odd Gram rank of $\{x=0\}$. We use \cref{lem:halves}, the nine-variable bounds~\ref{in:radii}, and \cref{prop:nine27}. If $p\le2$, match $\{x=1\}$ and use $31$ for the odd residual: $2+31$. If $p\in\{4,6\}$ and $q\ge5$, matching $\{x=1\}$ leaves an odd residual of centered rank $q-1\ge4$: $6+27$. If $p\in\{4,6\}$ and $q\le3$, matching $\{x=0\}$ leaves an even residual of full affine Gram rank $p\ge4$: $3+28$. Hence $p\ge8$. Now if $q\le5$, matching $\{x=0\}$ gives $5+28$. Hence $q\ge7$.

(iii) Let $0\ne x\in R$. The half $\{x=1\}$ is alternating of rank $p=\rk(\Theta_x)$, and the residual on $\{x=0\}$ after matching it is odd of centered rank $p'=\rk(F_x)$; matching $\{x=0\}$ costs $p'+1$ and leaves an even residual with zero first moment and covariance of rank $p$. If $p=0$, use $0+31$. If $p'=0$, use $1+32$. If $p=p'=2$, use $4+29$ by \cref{prop:nine29}. If $\min(p,p')\le4\le\max(p,p')$, match the side of smaller rank first: $6+27$ if $p\le4$, and $5+28$ if $p'\le4$, by \cref{prop:nine27}. The remaining possibility is $p,p'\ge6$.
\end{proof}

% ===========================================================================
\section{Two pivots}\label{sec:pivots}

\subsection{A good pair of directions}

\begin{proposition}\label{prop:goodpair}
There are $a,b\in V$ with
\begin{equation}\label{eq:goodpair}
B(a,b)=1,\qquad\rk(\Theta_a)=\rk(\Theta_b)=8,\qquad\Theta_ab+B(a+b)\ne0 .
\end{equation}
\end{proposition}

Here $\Theta_ab+B(a+b)$ denotes the linear functional $y\mapsto\Theta(a,b,y)+B(a+b,y)$. When $\rk(B)\ge6$ this is~\ref{in:pair}, whose hypothesis holds by \cref{prop:cuts10}(ii). It remains to treat $\rk(B)=4$, which we do in \cref{sec:rank4pairs}.

\subsection{Splitting off a common plane}
Fix $a,b$ as in \cref{prop:goodpair}. The \emph{fibers} of the pair are the four affine eight-dimensional subspaces on which $(a,b)$ takes the values $00,10,01,11$. Their parities are $m((1+a)(1+b))=0$, $m(a(1+b))=1$, $m((1+a)b)=1$ and $m(ab)=1$, so $00$ is even and the other three are odd. Choose eight linear functions spanning a complement of $\langle a,b\rangle$ as \emph{tail} coordinates. Adding to each tail coordinate an affine function of $a$ and $b$ is an affine change that preserves the fibers, and since $e,a,b$ take affinely independent values on the three odd fibers, it can translate the three odd fibers independently. We use it to center the three odd fibers.

Put $U=\langle a,b\rangle^{\perp_B}$, an eight-dimensional complement of $\langle a,b\rangle$ in $V$, and use it for the tail. Let $B_0=B|_U$, $A=\Theta_a|_U$, $C=\Theta_b|_U$ and $u=\Theta(a,b,-)|_U$. On $\langle a,b\rangle$, $\Theta_a$ has the nonsingular block $\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$, with cross rows $0$ and $u$ to $U$, and its Schur complement is $A$; so $A$ is alternating of rank $6$, and so is $C$. The first moment of each fiber on $U$ is $u$, and after centering the odd fibers the even fiber $00$ has first moment equal to the restriction of $\Theta_ab+B(a+b)$, which is nonzero by~\eqref{eq:goodpair}.

\begin{lemma}[common plane]\label{lem:plane}
There is a rank-two alternating form $P$ on $U$ such that, if the centered odd fibers $10,01,11$ are matched with second moments
\[
G_{10}=A+P,\qquad G_{01}=C+P,\qquad G_{11}=P,
\]
of ranks $4,4,2$, then the residual on the even fiber $00$ is an eight-variable syndrome with nonzero first moment and full affine Gram rank at least $6$.
\end{lemma}

Centered matches of second moment $G$ are realised by $\rk(G)+1$ points by \cref{lem:grammatch}, so this costs $5+5+3=13$ points. Together they match every moment involving $a$ or $b$, because the required sums over $10+11$ and $01+11$ are $A$ and $C$, and all parities and first moments have already been fixed; this is the two-pivot version of \cref{lem:halving}. We postpone the proof of \cref{lem:plane} to \cref{sec:planeproof}.

\subsection{The budget}
With~\ref{in:eight}(a), \cref{lem:plane} already gives $13+22=35$. To reach $33$ we use the freedom in the matches. Changing a match without changing its moments of degree at most two changes the residual on $00$ only by the corresponding cubic difference. There are two budgets,
\begin{equation}\label{eq:budget}
5+5+3+20=33,\qquad 7+5+3+18=33,
\end{equation}
and the second allows either five-point match to grow by two points. We show in \cref{sec:search} that some admissible choice always meets one of them.

\subsection{Proof of \texorpdfstring{\cref{lem:plane}}{the common plane lemma}}\label{sec:planeproof}
We use the following rank identity. For alternating matrices $S,D$, equip $\im S$ with the form $(Sx,Sy)\mapsto x^tSy$, which is well defined, nonsingular and alternating; call it the \emph{inverse form} of $S$. Give $\im S\oplus\im D$ the direct sum of the inverse forms. The summation map $\im S\oplus\im D\to\im S+\im D$ has kernel $K=\{(h,h):h\in\im S\cap\im D\}$, and the vectors $(Sx,Dx)$ fill $K^\perp$ by orthogonality and dimension. Therefore
\begin{equation}\label{eq:rankidentity}
\rk(S+D)=\rk(S)+\rk(D)-\dim K-\dim(K\cap K^\perp).
\end{equation}
In particular a rank-two $P=pq^t+qp^t$ lowers the rank of $S$ by two exactly when $p,q\in\im S$ and they pair to one under the inverse form of $S$. Also, a $d$-dimensional subspace of $\im S\cap\im D$ on which the two inverse forms agree gives a totally isotropic $d$-dimensional subspace of $K$, so $\dim K+\dim(K\cap K^\perp)\ge2d$.

\begin{proof}[Proof of \cref{lem:plane}]
For $p,q\in H=\im A\cap\im C$ that pair to one under both inverse forms, put $P=pq^t+qp^t$; then $A+P$, $C+P$, $P$ have ranks $4,4,2$. After the three odd fibers have been centered as above, the full affine Gram matrix of the residual on $00$ is then
\[
\begin{pmatrix}0&u^t\\u&B_0+A+C+uu^t+P\end{pmatrix},
\]
whose rank equals that of $N+P$, where
\[
N=\begin{pmatrix}0&u^t\\u&B_0+A+C\end{pmatrix}
\]
and tail matrices are extended by a zero first row and column (add the first row to the rows selected by $u$). The matrices $N$, $N+A$, $N+C$ represent $F_{a+b}$, $F_b$, $F_a$ on complements of their kernel directions, so by \cref{prop:cuts10} all three have rank at least $6$.

Now $\dim H\ge4$, as $\dim\im A=\dim\im C=6$ inside the eight-space $U$. The inverse forms of $A$ and $C$ restrict to nonzero alternating forms $\alpha,\gamma$ on $H$, since a six-dimensional symplectic space has no totally isotropic four-space. For every $p\in H$ outside the radicals of $\alpha$ and $\gamma$ there is $q$ with $\alpha(p,q)=\gamma(p,q)=1$, since two nonzero binary functionals are equal or independent.

Suppose every such choice gave $\rk(N+P)<6$. Then $\rk(N)=6$ and every such $p$ lies in $\im N$. These $p$ span $H$, since there are more than $2^{h-1}$ of them, $h=\dim H$. Let $\beta$ be the inverse form of $N$ restricted to $H$. For each such $p$, the functional $\beta(p,-)$ equals one wherever $\alpha(p,-)$ and $\gamma(p,-)$ both equal one, so it vanishes on the intersection of their kernels and coincides with one of them. Hence the radicals of $\alpha$, $\gamma$, $\alpha+\beta$, $\gamma+\beta$ cover $H$. Four proper radicals of alternating forms, each of size at most $2^{h-2}$ and all containing zero, cannot do so unless one of the forms vanishes, so $\beta=\alpha$ or $\beta=\gamma$. In the first case~\eqref{eq:rankidentity} gives $\rk(N+A)\le6+6-2h\le4$, and in the second $\rk(N+C)\le4$, a contradiction.
\end{proof}

\subsection{Good pairs when \texorpdfstring{$\rk(B)=4$}{rk B = 4}}\label{sec:rank4pairs}
Suppose $\rk(B)=4$. Call $x\in V$ \emph{singular} if $\Theta_x$ is singular; every $x\in R$ is singular, and by \cref{prop:cuts10} a singular $x\notin R$ has $\rk(\Theta_x)=8$. We first show that two singular directions pair to one under $B$.

Suppose not. Then all singular directions, together with $R$, lie in a maximal totally isotropic subspace $J\supseteq R$ of dimension eight. Toggle the origin; this gives an even full syndrome with zero first moment and the same $B$ and $\Theta$, whose Gram matrices on $\mathcal A$ we denote $M'_f$. For $x\notin J$, $M'_x$ has rank $\rk(\Theta_x)=10$. If $M'_{e+x}$ had smaller rank, its kernel would have dimension at least three (its rank is even and it kills $x$), so it would contain a linear $k$ independent of $x$, and then $0=M'_{e+x}(k,-)|_V=B(k,-)+\Theta(k,x,-)=\Theta(k,k+x,-)$, making $k$ and $k+x$ singular and forcing $x\in J$. So $\rk(M'_x)=\rk(M'_{e+x})=10$ for $x\notin J$, with kernels $\langle e+x\rangle$ and $\langle x\rangle$. Consequently, for $0\ne h\in R$, both $\Theta_h$ and $\Theta_h+B$ have kernels inside $J$: they are the blocks on $V$ of $M'_h$ and $M'_{e+h}$, whose rows at $e$ vanish on $V$, so a kernel vector $x\notin J$ would give $h$ or $e+h$ in $\ker M'_x=\langle e+x\rangle$. Moreover,
\begin{equation}\label{eq:r4ranks}
\rk(\Theta_h)\ge6,\qquad\rk(\Theta_h+B)\ge6\qquad(0\ne h\in R):
\end{equation}
neither rank is zero; both equal to two would force both kernels to equal $J$, contradicting $\ker B=R$; and if the smaller rank $k$ were at most four, matching that side first would give $\mathrm w(m)\le k+2+27\le33$ by \cref{prop:nine27} and \cref{lem:addpoint}.

Write $V=W\oplus R$ with $W$ symplectic, with a basis $a,b,c,d$ satisfying $B(a,c)=B(b,d)=1$ and other pairings zero, and $J=R\oplus L$ for $L=\langle c,d\rangle$. Put $P=\Theta|_{R^3}$, $X_w=\Theta_w|_R$ and $C_h=\Theta_h|_W$ for $w\in W$, $h\in R$. For $w\in W\setminus L$ and $t\in R$, put $x=w+t$ and let $U'$ be a complement of $\langle w\rangle$ in $w^{\perp_B}\cap W$. Both $\Theta_x$ and $\Theta_x+B$ restrict to nonsingular forms on $U'\oplus R$ (split off $x$ and a partner $v$ with $B(w,v)=1$, respectively $e$ and $v$ in $M'_{e+x}$), and the two restrictions differ by the nonzero alternating $2\times2$ matrix on $U'$. Expanding the Pfaffians gives $\mathrm{Pf}(X_w+P_t)=0$, and so
\begin{equation}\label{eq:r4rank4}
\rk(X_w+P_t)=4\qquad(w\notin L,\ t\in R).
\end{equation}
The cross block pairs $U'$ perfectly with $\ker(X_w+P_t)$; in particular, for $u\in w^{\perp_B}\cap W$ independent of $w$,
\begin{equation}\label{eq:r4cross}
C_{-}(w,u)+X_ut\notin\im(X_w+P_t)\qquad(t\in R),
\end{equation}
where $C_-(w,u)$ is the functional $h\mapsto C_h(w,u)$ on $R$. Finally, for $0\ne h\in D=\{h\in R:P_h=0\}$ let $S_h=\{w\in W:X_wh=0\}$ and $s=\dim S_h$. Splitting off the cross block of $\Theta_h$ gives $\rk(\Theta_h)=2(4-s)+\rk(C_h|_{S_h})$, and likewise with $B$ added. By~\eqref{eq:r4ranks}, $s\le2$, and if $s=2$ then for a basis $u,v$ of $S_h$
\begin{equation}\label{eq:r4linear}
B(u,v)=0,\qquad C_h(u,v)=1,
\end{equation}
linear equations in the $36$ coefficients of $C:R\to\bigwedge^2W^*$.

An exhaustive computation shows that~\eqref{eq:r4rank4}--\eqref{eq:r4linear} have no solution. It enumerates the alternating trilinear forms $P$ on $R\cong\F^5$ up to equivalence, normalises each $X_w$ modulo the contractions $P_t$ (changing the lifts of $a,b,c,d$ adds such contractions), keeps the matrices satisfying~\eqref{eq:r4rank4}, applies~\eqref{eq:r4cross} to the three ordered bases of each $B$-orthogonal plane outside $L$, builds the quadruples $(X_a,X_b,X_c,X_d)$, and finally solves~\eqref{eq:r4linear} by row reduction.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
$P$ & orbit size & good matrices & leading pairs & quadruples & pass\\
\midrule
zero & 1 & 18{,}228 & 2 & 1{,}135{,}124 & 0\\
$012$ & 1{,}395 & 294 & 2{,}450 & 127{,}106 & 0\\
$023+014$ & 54{,}684 & 16 & 0 & 0 & 0\\
$123+024+015$ & 468{,}720 & 0 & 0 & 0 & 0\\
$234+015$ & 357{,}120 & 0 & 0 & 0 & 0\\
$024+124+134+125+035$ & 166{,}656 & 0 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
The orbit sizes add up to $2^{20}$, the number of alternating trilinear forms on $\F^5$. Hence two singular directions $a,b$ pair to one, and both have $\rk(\Theta)=8$ by \cref{prop:cuts10}. The argument of \cref{app:strengthen} that upgrades such a pair to one satisfying $\Theta_ab\ne B(a+b)$ applies verbatim: on the eight-dimensional complement $U$ the restriction of $B$ now has rank two, so the relevant determinant has only two variable diagonal entries and its degree-eight coefficient still vanishes, and the rest of that argument uses only the rank-eight pair, the lower bound $8$ on nonradical contractions, and the nonsingularity of the induced alternating pencil on a six-dimensional complement. This proves \cref{prop:goodpair}.

% ===========================================================================
\section{Eight-variable residuals and the finite search}\label{sec:search}

All tests in this section establish \emph{upper} bounds: a support search that fails leaves a candidate, and never proves a lower bound.

\subsection{Normal form of the residual}
The residual $E$ on the fiber $00$ is an even eight-variable syndrome with nonzero first moment and full affine Gram rank at least $6$. Choose coordinates $(y,z)$ on the fiber with $y$ seven-dimensional, $E(y_i)=0$ and $E(z)=1$. The covariance of $E$ on $y$ is alternating of rank $s\in\{4,6\}$, two less than the full affine Gram rank; put it in standard form with symplectic pairs followed by zeros, and write $y=(w,k)$ with $w$ six-dimensional and $k$ a radical coordinate. The \emph{projection} of $E$ (its moments in $y$ alone) is described by $15$ cubic bits involving $k$ and $20$ further bits. We fixed representatives, $65$ for $s=6$ and $252$ for $s=4$, together with changes of coordinates, and checked that they cover all $2^{15}$ choices of the first block and, for each leader, all $2^{20}$ choices of the second block. This triangular reduction is valid because the transformations used on $w$ may add multiples of $k$ and constants, while $k$ changes only by a constant, so products with $k$ introduce no new cubic in $w$ alone.

The moments involving $z$ form the \emph{tag} $\sum z\,\nu(y)$, where $\nu(y)=(1,y,(y_iy_j)_{i<j})$, with constant entry one. A shear $z\mapsto z+\lambda(y)$ by an affine $\lambda$ changes the tag by $\sum\lambda(y)\nu(y)$ over the projected support; these sums depend only on the projection, and we pass to the quotient by their span.

\subsection{The cost-20 and cost-18 tables}
Given a projected support $Y_0$ representing the projection, a representative of $E$ is obtained by choosing a value of $z$ at each point of $Y_0$, with an odd number of ones, and adding pairs $(y,0),(y,1)$ over arbitrary points $y$; a pair does not change the projection and adds $\nu(y)$ to the tag. The achievable tags thus form an explicit union of cosets. An exhaustive computation enumerates, for every projection row, all projected supports available within the budget (a fixed one and its changes by toggling affine four-flats, whose moments through degree three vanish), with up to three added pairs, and marks the quotient tags realised with at most $20$ or $18$ points. The unmarked tags at budget $20$ are the \emph{candidates}. Affine equivalences reduce them to $45{,}951$ starting cases for $s=6$ and $10{,}356$ for $s=4$; these need not be distinct orbits. A candidate is discarded whenever a verified equivalence maps it to a covered case.

\subsection{Changes by three-flats}
The sum over an affine three-flat vanishes through degree two, and its cubic moments depend only on its direction. Replacing four points of a match that span a three-flat by the complementary four points of that flat does not change the size of the match, and replacing three points of a match by the other five points of the three-flat through them increases its size by two. Both change the residual by the cubic of the direction. The computation runs over all $97{,}155$ three-dimensional linear subspaces of $\F^8$: the $2{,}667$ containing the $z$-axis act only on the tag, and the other $94{,}488$ are the graphs of the eight linear functions on each of the $11{,}811$ three-dimensional subspaces of the $y$-space. For each, the new projection is sent back to a checked row and the tag is recomputed by linearity.

\subsection{The two five-point matches}
A centered five-point set $Q$ in eight-space spans a four-dimensional space of differences. The five three-flats spanned by four of its points have direction hyperplanes of that four-space with distinct normals $\lambda_1,\dots,\lambda_5$, where $\lambda_i(q_j)=1$ for $i\ne j$ and $0$ for $i=j$. These normals sum to zero and span the dual space, and conversely five distinct nonzero functionals with these properties recover $Q$ uniquely. The six matches with the same rank-four second moment are $Q$ and its five single replacements; indeed their number is $|\mathrm{Sp}(4,2)|/5!=6$.

The search groups the eligible three-spaces (those whose change keeps the residual uncovered at budget $20$) inside the $200{,}787$ four-dimensional subspaces of $\F^8$, and enumerates the admissible normal sets. For a pair $(Q_1,Q_2)$ of five-point matches it requires:
\begin{enumerate}[label=(\alph*)]
\item for every triple of either set, every three-space containing its plane of differences fails the cost-$18$ test (otherwise one match grows to seven points and $7+5+3+18=33$);
\item $\rk(G_{10}+G_{01})\ge6$, and the affine Gram rank of $E$ with either centered second moment added to its tail block is at least $6$, as forced by \cref{prop:cuts10};
\item all $25$ simultaneous four-point replacements fail the cost-$20$ test.
\end{enumerate}
To avoid redundant work, each starting case carries a numerical label, and a hypothetical obstruction is represented by the least label among the normalisations of its $36$ simultaneous choices of matches; this is an ordering argument and needs no orbit classification. A translation used to normalise $E$ is multiplied by $1+a+b$, so that it acts on the fibers $00$ and $11$ only, keeping the five-point sets centered.

The search then adds two further variations: it reruns the cost-$18$ test with each of the six matches on the opposite fiber and every triple of each of the six choices on the active fiber, and it uses the following seven-point change. If $Q$ is centered of size five, then $Z=Q\cup\{0\}$ is even with first moment zero, and replacing $Q$ by the list consisting of $0$ and $Z+x$ costs at most seven points; the change $Z+(Z+x)$ vanishes through degree two, and its cubic depends only on $x$ and the second moment. At the end $37{,}176$ pairs remain, $22{,}080$ and $15{,}096$ for two of the projection rows. These are counts of records, not of orbits.

\subsection{Completing the third fiber}\label{sec:third}
Each of the $37{,}176$ records specifies a residual $E$ and two centered five-point sets $Q_1,Q_2$ in the fibers $10,01$. We now let the fiber $11$ carry an \emph{arbitrary} set $D$ of three points, including all translations, and show that no choice of $D$ is compatible with \cref{prop:cuts10}.

Write $y=1+a$ and $z=1+b$, so that every point of $D$ has $y=z=0$. Fix a nonzero linear form $r$ on the tail and, for $c\in\F$, let $n_c$ be the number of points of $D$ with $r+c=1$; thus $n_0+n_1=3$. For each of the four cuts $f=r+\lambda y+\mu z+c$, $\lambda,\mu\in\F$, the contribution of $D$ to $M_f$ is a sum of exactly $n_c$ rank-one matrices, and the rest, $K_f$, is determined by $E,Q_1,Q_2$. If $K_f(e,y)$ or $K_f(e,z)$ is nonzero, this entry is unaffected by $D$, so $M_f$ is nonalternating and \cref{prop:cuts10} requires $\rk(M_f)\ge7$; put $t_f=7$ in that case and $t_f=6$ otherwise. Rank subadditivity forces
\[
n_c\ \ge\ L_c(r)=\max_{\lambda,\mu}\max\{0,\ t_f-\rk(K_f)\},\qquad\text{hence}\qquad L_0(r)+L_1(r)\le3 .
\]
We computed these bounds by row reduction for the seven nonzero forms $r$ on tail coordinates $4,5,6$. In every one of the $37{,}176$ cases one of them gives $L_0(r)+L_1(r)>3$.

\begin{proof}[Proof of \cref{thm:odd33}]
By \cref{prop:cuts10} and \cref{prop:goodpair} a counterexample has a good pair, and by \cref{lem:plane} it gives a residual $E$ and matches as above. If some admissible choice of matches left $E$ of cost at most $20$, or allowed a seven-point match with residual cost at most $18$, the budgets~\eqref{eq:budget} would give $\mathrm w(m)\le33$. The search of this section shows that otherwise $(E,Q_1,Q_2)$ belongs, after normalisation, to the final list, and the completion test excludes every possible third fiber. Hence no counterexample exists.
\end{proof}

% ===========================================================================
\section{The rank-two stratum}\label{sec:ranktwo}

\begin{theorem}\label{thm:ranktwo}
Every odd full syndrome in ten variables of centered rank $2$ has full weight at most $31$, and this bound is attained. The same holds for centered rank $0$. Consequently, among all $S\in\T_{10}$ whose odd completion has centered rank $0$ or $2$, the largest value of $\ell(S)$ is $31$.
\end{theorem}

\emph{Rank zero.} An odd centered syndrome of rank zero is $\pi+\sigma(\{0\})$ with $\pi$ pure. By~\ref{in:pure10}, $\pi$ has a support of size at most $32$; translating it to contain the origin (\cref{lem:translate}) and removing the origin gives at most $31$ points. Equality is attained by the tensor of \cref{thm:witness10}.

\emph{Lower bound in rank two.} Let $F_9$ be a nine-variable pure syndrome of full weight $32$ (in the exceptional orbit $\mathcal E$). Take the odd ten-variable syndrome whose projection to the first nine coordinates is $F_9$ plus the origin, with zero first moment and with $m(ty)=1$ for the last two coordinates $t,y$ as its only nonzero second moment, and arbitrary mixed cubic moments. Projecting any representative to nine coordinates and appending the origin represents $F_9$, so every representative has at least $31$ points. In fact every lift of $F_9$ to ten variables (any values of the $46$ moments involving the last coordinate) has a minimum $32$-point support through any prescribed point, so all these lifts have game length exactly $31$. The proof uses the ten-variable relative radius~\ref{in:pure10}, translations, and shears of the last coordinate by linear functions; the remaining finite step, that the attainable second moments fill a $27$-dimensional quotient for both orbits of the first-moment direction, is checked by exhaustive computation.

\emph{Upper bound in rank two.} Translate to first moment zero and choose coordinates $(w,t,y)$, with $w$ eight-dimensional, so that the only nonzero moment of degree two is $m(ty)=1$. The remaining data are the cubic form $C$ on the $w$-block, two alternating matrices $D_{ij}=m(tw_iw_j)$ and $A_{ij}=m(yw_iw_j)$, and a vector $h_i=m(tyw_i)$; we prove the bound for every $h$.

If $C=0$, write $D=G_1+G_3$ and $A=G_2+G_3$ with $\sum_i\rk(G_i)\le12$; this follows by splitting off a common symplectic plane once or twice, as in the proof of \cref{lem:plane}. Realise each $G_i$ by $\rk(G_i)+1$ points of $\F^8$ with sum zero, and double each point with $(t,y)$-tags differing by $(1,0)$, $(0,1)$ or $(1,1)$ for $i=1,2,3$; one of the pairs is adjusted to produce $m(ty)=1$. A common translation of the $w$-values prescribes $h$, and appending the origin gives at most $2(12+3)+1=31$ points.

If $C\ne0$, the projection to $(w,t)$ plus the origin is a pure nine-variable syndrome with cubic $(C,D)$ and a marked direction $t$. Using the catalogue with marked directions ($20{,}800$ rows, verified by exhaustive computation), every case is mapped to one of $31$ nonzero classes $C_1,\dots,C_{31}$ of eight-dimensional cubics, a row representative of $D$ in the quotient $L_C$ of alternating matrices modulo contractions of $C$, and an arbitrary second label $A$. Two lifting tests then produce representatives:
\begin{enumerate}[label=(\alph*)]
\item \emph{Thirty-point test.} For a projected support of size $s\le30$, choose $y$-tags on it and add $(30-s)/2$ pairs with equal $(w,t)$ and opposite $y$. Representability of the required mixed moments is a linear problem modulo the span of the support columns, which for many added pairs is decided by Walsh--Hadamard transforms (a nonzero count modulo $2^{64}$ certifies existence; a zero count certifies nothing). Translating all $w$-values then prescribes $h$, and appending the origin gives $31$ points.
\item \emph{Pointed $32$-point test.} Solve the same equations with up to four added pairs and total size at most $32$, keeping track of the mixed vector, translate by a point of the list and remove it. Each available point yields one value of $h$, and the test requires all $256$ values.
\end{enumerate}
Equivalent pairs of labels (under the stabilisers of $C$, the six changes of basis of $(t,y)$, and stored paths in $L_C$) are merged by union-find, and only one representative per component is tested. Exhaustive computations for classes $1$--$6$ ($140$ marked rows, $88$ components sent to the pointed test) and for classes $7$--$31$ ($20{,}656$ marked rows, $540$ components) cover every case; the four remaining marked rows project to $C=0$. The exceptional catalogue row of size $32$ is handled by the pointed-lift theorem above.

% ===========================================================================
\section{Even full syndromes in ten variables}\label{sec:even10}

\begin{theorem}\label{thm:even32}
The largest full weight of an even syndrome in ten variables is $32$.
\end{theorem}

Write $\delta_p=\sigma(\{p\})$. Toggling $p$ changes the full weight by at most one, and hence by exactly one, by parity. By \cref{thm:odd33} it suffices to exclude an even full syndrome $m$ of full weight $34$. For such an $m$ we would have
\begin{equation}\label{eq:allneighbours}
\mathrm w(m+\delta_p)=33\qquad\text{for every }p\in\F^{10}.
\end{equation}
Throughout this section, until the proof of \cref{thm:even32}, we assume that $m$ is such a syndrome. Thus $p$ can be chosen \emph{after} a change of coordinates. We shall also use the analogous freedom to choose a match of a half after examining the complementary half.

\subsection{The ranks of the halves}\label{sec:evenhalves}
In this section and in \cref{app:evenred} we work on the eleven-dimensional space $X=\mathcal A$ of affine functions. Put
\[
 T(f,g,h)=m(fgh),\quad M_f=T(f,-,-),\quad G=M_e,\quad
 \lambda=Ge,\quad Y=\ker\lambda,\quad R=\ker G .
\]
Thus $G$ is the full affine Gram matrix, whereas $B$ in \cref{sec:moments} is its restriction to the linear functions. We have $\lambda(f)=m(f)$, $\lambda(e)=0$ and $T(f,f,-)=Gf$. Call $f$ even or odd according to $\lambda(f)$. For $f\ne0,e$ the half $\{f=1\}$ is alternating precisely when $Gf=0$. Write $K_f=\ker M_f$. We always have $e+f\in K_f$, and $e\in K_f$ as well if $f\in R$.

\begin{lemma}\label{lem:evenfloors}
Suppose $\mathrm w(m)=34$. Then $\rk(G|_Y)\ge4$. Every odd half has Gram rank at least $7$. Every even half has Gram rank at least $6$ if nonalternating and at least $4$ if alternating.
\end{lemma}

\begin{proof}
By \eqref{eq:allneighbours} and \cref{thm:ranktwo}, the centered rank after toggling any point is at least $4$. If $\lambda=0$, toggle the origin. Otherwise choose an odd $x$ and split off the nonsingular plane $\langle e,x\rangle$ for $G$. Take the point $p$ whose evaluation functional vanishes on $x$ and on the orthogonal complement of this plane. Adding $pp^t$ replaces the block $\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$ by a block of rank one. Thus the centered rank is $\rk(G)-2=\rk(G|_Y)$.

The two halves of any split have the same parity. For odd halves a rank-one half gives $1+31$, two of rank three give $3+29$ by \cref{prop:nine29}, and a half of rank at most five opposite one of rank at least five gives $5+27$ by \cref{prop:nine27}. For even halves, a zero matrix gives $0+32$. If both ranks are two, match a nonalternating half first if possible. The bounds following \cref{prop:nine29} give $2+30$ or, if both are alternating, $4+28$. In every other case a half violating the assertion can be matched by at most four points opposite a half of rank at least four, giving $4+28$ by \cref{prop:nine27}.
\end{proof}

We give the further reductions in \cref{app:evenred}. They use the nine-variable residuals of \cref{sec:nine}, changes of matches as in \cref{sec:search}, and several finite enumerations. We specify the role of the computations in \cref{sec:verification}.

\begin{proposition}[reduction to two ranks]\label{prop:evenred}
If $\mathrm w(m)=34$, then $\lambda\ne0$, $\rk(G)\in\{8,10\}$ and, for $f\ne0,e$,
\begin{equation}\label{eq:evenranks}
 \rk(M_f)\ \in\
 \begin{cases}
 \{9\} & \lambda(f)=1,\\
 \{8,10\} & \lambda(f)=0,\ Gf\ne0,\\
 \{6,8\} & Gf=0 .
 \end{cases}
\end{equation}
If $\rk(G)=10$ and $R=\langle z\rangle$, then $\rk(M_z)=8$. If $\rk(G)=8$ and $T|_{R^3}=0$, the map $v\mapsto T(v,-,-)|_{R\times R}$ on $Y$ has rank at least two.
\end{proposition}

In particular all $1{,}024$ odd forms give the same rank. If $f$ is odd, $e+f$ is an odd kernel vector, so restricting $M_f$ to $Y$ preserves its rank. Splitting off $e$, of norm one, leaves an alternating form on a nine-space, which must have rank eight. We exploit the fact that the entries of all these forms come from a single symmetric trilinear form.

\subsection{Full affine Gram rank eight}\label{sec:evenrank8}
Here $\dim R=3$. The radical of $G|_Y$ is $\langle e\rangle+R$, so that
\[
 W=Y/(\langle e\rangle+R)
\]
is a symplectic six-space, with pairing $\Omega$, say. Since $T(r,r,-)=0$ for $r\in R$, the restriction of $T$ to $R$ is either zero or the unique nonzero volume form $\nu$ of $R$.

\emph{Choosing a plane.} If the restriction is $\nu$, we can choose lifts of $W$ with $T(W,R,R)=0$. Indeed adding $r$ to a lift changes its contraction on $R$ by $\nu(r,-,-)$, and these give all alternating forms on $R$. We choose a plane $U$ in $W$ isotropic for $\Omega$ and for the three forms $T(r,-,-)|_W$ corresponding to a basis of $R$. Indeed, for any nonzero first vector these are at most four linear conditions on the second vector in a six-space, and the first vector itself satisfies them. We give the further conditions used to choose the plane in \cref{app:evenplanes}.

If the restriction is zero, define
\[
 \delta:W\longrightarrow R,\qquad
 T(v,r,s)=\nu(\delta v,r,s)\quad(r,s\in R).
\]
Changing the lift of $v$ by $e$ or by an element of $R$ does not change the left hand side. By \cref{prop:evenred} the rank of $\delta$ is two or three. Put $K=\ker\delta$. If $\dim K=4$, the rank of $\Omega|_K$ is two or four, since an isotropic subspace of $W$ has dimension at most three. If $\dim K=3$, the rank is zero or two. In each case we can choose an isotropic plane $U\subset K$. On $K$ we also have the well-defined alternating product
\[
 c:\bigwedge\nolimits^2 K\longrightarrow R^*,\qquad
 c(u\wedge v)=T(u,v,-)|_R .
\]
When $K$ is symplectic we distinguish whether $c$ vanishes on the bivector of some isotropic plane.

\emph{Three lists.} We explain the common calculation for these cases. Put $S=U^\perp$ in $W$. Choose an odd $x$, lift $S$ orthogonally to $x$ and put $J=R+S$ using these lifts. The seven-space $J$ carries a form $D=G|_J$ of rank two. Complete it by $t_1,t_2$ so that
\[
 Y=\langle e\rangle\oplus J\oplus\langle t_1,t_2\rangle,\qquad
 G(x,t_i)=0 .
\]
The two rows $f_i=G(t_i,-)|_J$ can be taken dual to a basis of $U$, vanishing on $R$ and on a fixed symplectic complement of $U$ in $S$. Write $t_s=s_1t_1+s_2t_2$, $f_s=s_1f_1+s_2f_2$ for $s\in\F^2$, and set
\[
 Q_s=M_{x+t_s}|_J+f_sf_s^t,\qquad g_s=T(x,t_s,-)|_J .
\]
The $Q_s$ are alternating. Fix $T|_{J^3}$ and $Q_0$. There are three lists, one of possible pairs $(Q_s,g_s)$ for each nonzero $s$. Two choices determine the third, since
\begin{equation}\label{eq:threecharts}
 Q_{11}=Q_0+Q_{10}+Q_{01}+f_1f_2^t+f_2f_1^t,\qquad
 g_{11}=g_{10}+g_{01}.
\end{equation}
This is just linearity of the contraction, with a correction for the diagonal. If different lifts have been used for a list, the right hand side is reduced by the same changes of lifts before looking it up. For example, adding $z\in R+U$ to $t_s$ adds $M_z|_J$ to $Q_s$ and $Q_0z$ to $g_s$.

For $f=x+t_s+y+\alpha e$, $y\in J$, split off $e$ in $M_f|_Y$ as above. The leading block on $J$ is
\[
 N_s=Q_s+M_y|_J+\alpha D+(Dy)(Dy)^t+f_s(Dy)^t+(Dy)f_s^t .
\]
Its rank must be four or six, since there are only two rows and columns still to add. At rank four the two columns must be independent modulo $\im N_s$. In particular we can test the column of $t_i$, $0\ne i\in\F^2$, at both $s=0$ and $s=i$ using just the list indexed by $i$. At $s=0$ this column is
\[
 u_i=g_i+(Q_0+Q_i)y+\bigl(f_i(y)+\alpha\bigr)f_i+f_i(y)Dy .
\]
At $s=i$ it is $u_i+(1+f_i(y))f_i$. At rank four we must exclude the values of $g_i$ putting the respective column in the image. This removes a coset of size $16$ from the $128$ possible values. For each $s$, including zero, one can first run through the $2^{21}$ alternating matrices $Q_s$, testing the ranks of $N_s$ at all $256$ values of $y,\alpha$. This part is independent of the other lists. For each retained $Q_0,Q_i$ keep a set of possible values of $g_i$, deleting the indicated cosets as $y,\alpha$ vary.

For the even half $f=t_s+y+\alpha e$ the block on $\langle e\rangle+J$ and the adjoining column through $x$ are
\[
 B_f=\begin{pmatrix}
 0&(f_s+Dy)^t\\
 f_s+Dy&Q_0+Q_s+f_sf_s^t+M_y|_J+\alpha D
 \end{pmatrix},\qquad
 b_x=\binom{\alpha}{g_s+Q_0y}.
\]
If $s\ne0$, one of the two remaining basis vectors can be replaced by the kernel vector $e+f$. Thus $\rk(B_f)\ge4$, and at equality $b_x\notin\im B_f$, since $\rk(M_f)\ge8$. If $s=0$, the column through $t_i$ and its pairing with $x$ are
\[
 b_i=\binom{f_i(y)}{(Q_0+Q_i+f_if_i^t)y+\alpha f_i},\qquad g_i(y).
\]
Adjoin $b_x,b_i$ and their transposes, using the first entries of the columns for the diagonal. The rank must be at least the required rank in \eqref{eq:evenranks} less two, since only one row and column remain. These tests again use just one list at a time.

There is a distinction worth making in the latter tests. An \emph{even} contraction restricted to $\langle e\rangle+J$ still has \emph{three} rows and columns to be added. If this restriction has rank four and two new columns are in its image, eliminating them may leave a nonsingular alternating pair. It is then still possible to reach rank eight. In fact if the old block is $N$, the columns are $Nv,w$ with $w\in\im N$ and their mutual entry is $h$, the new pairing is $h+v^tw$. The diagonal entries after elimination vanish since $e$ represents the diagonal. Thus in this case we require $h+v^tw=1$ whenever rank eight is required.

After \eqref{eq:threecharts} the only undetermined data are nine bits,
\[
 w=T(t_1,t_2,-)|_J,\qquad h=T(x,t_1,t_2),\qquad \beta=G(t_1,t_2).
\]
Indeed all repeated entries are prescribed by $G$. For $s=0$ the two remaining columns $u_1,u_2$ after splitting off $e$ are already known, where the subscripts denote $10,01$ respectively. If $\rk(N_0)=6$ and both columns are in its image, eliminating them gives the equation
\begin{equation}\label{eq:ninebits}
 h+w(y)+\alpha\beta=1+f_1(y)f_2(y)+u_2^tv,\qquad N_0v=u_1 .
\end{equation}
Here the term $f_1(y)f_2(y)$ comes from the pivot at $e$. The right hand side is independent of the choice of $v$. We solve the simultaneous affine equations for all such $y,\alpha$, then test every solution against the ranks of all the odd halves. For a direct check one can omit any preliminary list test, try all $2^9$ completions of each compatible triple of entries and test \eqref{eq:evenranks} by elimination.

\begin{lemma}\label{lem:eveneight}
The full affine Gram rank of $m$ cannot be eight.
\end{lemma}

\begin{proof}
The following are the results of the exhaustive calculation. The first column of figures counts restrictions to $J$ after the changes of basis and choices of plane of \cref{app:evenplanes}. The second counts consistent systems \eqref{eq:ninebits} and the last counts completions passing all the odd rank tests.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Case & Restrictions & Systems & Completions\\
\midrule
$T|_{R^3}=\nu$ & 13 & $4{,}414$ & 0\\
$\rk(\delta)=2$, $\rk(\Omega|_K)=2$ or $c(\bigwedge^2 U)=0$ & 42 & $6{,}742$ & 0\\
$\rk(\delta)=2$, remaining symplectic case & 2 & 17 & 0\\
$\rk(\delta)=3$, $\rk(\Omega|_K)=0$ & 13 & 111 & 0\\
$\rk(\delta)=3$, $\rk(\Omega|_K)=2$ & 12 & 564 & 0\\
\bottomrule
\end{tabular}
\end{center}
The same restriction may occur with different conditions on the extensions. We only need that every possible $m$ occurs in at least one of the searches. The alternatives above exhaust the possibilities, and none gives such an $m$.
\end{proof}

\subsection{Full affine Gram rank ten}\label{sec:evenrank10}
Write $R=\langle z\rangle$. By \cref{prop:evenred} the alternating matrix $M_z$ has rank eight, so $L=K_z$ has dimension three and contains $e,z$. Write $L=\langle a,b,z\rangle$ with $a+b=e$, and take a complement $C$ of $L$ in $X$. Put
\[
 A=M_a|_C,\qquad H=M_b|_C,\qquad P=M_z|_C,\qquad J=G|_C=A+H .
\]
Then $P$ is nonsingular alternating. Since $M_ab=M_a(e+a)=0$ and $M_az=M_bz=0$, the data $G,A,H,P$ determine every entry of $T$ except the $\binom{8}{3}=56$ entries on three distinct basis vectors of $C$. Changing the lifts of $C$ by $v\mapsto v+\eta(v)z$ adds $\eta\wedge P$ to these entries. This change is injective in $\eta$, since otherwise $P$ would vanish on a hyperplane.

\begin{lemma}\label{lem:eveninactive}
$L$ contains an odd form.
\end{lemma}

\begin{proof}
Suppose $L\subset Y$. Then $G|_L=0$ and $Ga,Gb$ are independent. Write $C=W\oplus\langle u,v\rangle$ with $Ga,Gb$ the coordinate forms of $u,v$. The restriction of $P$ to the six-space $W$ has rank four or six. Changing lifts by multiples of $a$ adds $Ga\wedge\alpha$ to $A$ for an arbitrary row $\alpha$, without changing $H,P$. We may therefore clear the off-diagonal entries through $u$ in $A$, and similarly those through $v$ in $H$. Their diagonals are $Ga,Gb$ restricted to $C$. What remains is a pair of alternating matrices on seven-spaces,
\[
 A_0=A|_{W+\langle v\rangle},\qquad H_0=H|_{W+\langle u\rangle}.
\]
Each has rank six, as does its sum with the corresponding restriction of $P$. Indeed for $d=a$ or $a+z$, $K_d$ contains $b,z$, so $\rk(M_d)=8$ by \eqref{eq:evenranks}. Splitting off the pair through $a,u$ leaves $A_0$ or its translate by $P$. The argument for $b,b+z$ is the same. Splitting off two pairs in $G$ and $G+M_z$ gives $\rk(J|_W)=6$ and $\rk((J+P)|_W)\ge4$.

Number the coordinates of $W$ from $0$ to $5$, followed by $u,v$. For $r=\rk(P|_W)=6$ take the pairs of $P$ to be $01,23,45,67$. For $r=4$ take $01,23,46,57$, choosing the last two basis vectors of $W$ dual to $u,v$ and adding one of them to $v$ if necessary to make $P(u,v)=0$.

Enumerate the $2^{21}$ alternating matrices on each seven-space, retaining those passing the two rank-six tests. On the first list take orbits under the transvections $y\mapsto y+P(c,y)c$, $c\in W$, and the change of both $a,b$ by $z$. On the second take orbits under the stabiliser of the first choice, including the same translation by $P$ if needed. To interchange $a,b$ swap $u,v$ and, for $r=4$, coordinates $4,5$. Discard a pair if this gives an earlier first orbit. The counts after the tests on $J,J+P$ and after the two lemmas of \cref{app:evenpf} are
\[
\begin{array}{crrrr}
 r & \text{First orbits} & \text{Pairs} & \text{After \cref{lem:evenproduct}} & \text{After \cref{lem:evenpf}}\\
 6 & 6 &195{,}626&167{,}828&32{,}328\\
 4 &17 &188{,}424&165{,}236&29{,}072 .
\end{array}
\]

Group the unknown entries according as they use neither of $u,v$, just $u$, just $v$, or both. The $20$ entries on $W$ reduce to $14$ by the changes of lifts by $z$, since $P|_W$ has rank at least four. Changing $u$ by $a$ or $z$ translates the first column of $15$ entries by $A|_W$ or $P|_W$. These are independent by the rank-six tests on the seven-space. Similarly for $v$. Thus the four groups have $14,13,13,6$ free entries.

Here is how to test the first two columns without trying the last six entries. For $w\in W$ with $Aw,Hw,Pw$ independent on $W$, consider the eight forms
\[
 d=w+ia+jb+kz,\qquad i,j,k\in\F.
\]
The three rows of $M_d$ through $a,b,z$ on $C$ are $Aw+iGa,Hw+jGb,Pw$. On their common kernel modulo $\langle w\rangle$, of dimension four, let $D_d$ be the restriction induced by $M_d|_C$. This is well defined since $e+d\in K_d$. Eliminating the three pairs through $L$ gives
\[
 \rk(M_d)=6+\rk(D_d).
\]
Thus $D_d$ is alternating and nonzero. When two of these forms differ by $a$ or $b$, possibly plus $z$, and both have rank eight, we also have the test on the three kernels of \cref{lem:eventriple}.

For each $w$ we tabulate the allowed restrictions for the eight forms together. The common kernel in $W$ has basis $w,h_1,h_2$. Complete $h_1,h_2$ in the quotient by lifts $u_i,v_j$ of $u,v$ satisfying the three row equations. These can be chosen to depend only on $i$ and $j$, respectively, by using vectors dual to $Aw,Hw,Pw$ in $W$. Thus the varying entries are the values of $T(w,-,-)$ on the pair $h_1,h_2$, on the eight pairs of an $h_l$ with a $u_i$ or $v_j$, and on the four pairs $u_i,v_j$. Only $13$ bits are needed. We describe the kernel test, to make clear why no other entries are needed.

For $d'=d+q$, $q=a+\epsilon z$, suppose $D_d,D_{d'}$ have rank two. In $C/\langle w\rangle$ their two four-spaces meet in $E=\langle h_1,h_2,v_j\rangle$. Write $I$ for the intersection of their radical planes and $r$ for the class of the nonzero projection of $K_q$ to $C$. This projection generates the kernel of $(A+\epsilon P)|_{W+\langle v\rangle}$, so $r$ is known and nonzero. Discard either of the following possibilities,
\[
 r\notin E,\quad I=0,\qquad\text{or}\qquad
 r\in E,\quad I=\langle r\rangle .
\]
Indeed $K_d,K_{d'}$ project injectively to $C$, with images given by the respective radical planes together with $w$. The sum $K_d+K_{d'}+K_q$ contains $L$, since $b,z\in K_q$ and the two complements sum to $q$. If $r$ belongs to the sum of the two radical planes, it belongs to $E$. To see this, the rows $Ga$ and $(A+\epsilon P)w$ vanish on $r$ and the latter row agrees with $iGa$ and $(i+1)Ga$ on the respective planes. Both summands are therefore killed by $Ga$. In the first case the kernel sum thus has dimension $3+1+2+2+1=9$. In the second it has dimension $3+1+2+2-1=7$. In this case lift the projection to $p\in K_q$. Then $M_dp=M_{d'}p$ belongs to
\[
 M_dL\cap M_{d'}L=\langle M_db,M_dz\rangle ,
\]
by independence on $W$. Adding a combination of $b,z$ gives a common kernel vector. The common kernel has dimension one, since $K_d$ projects injectively and $K_q$ projects to a line. Both cases therefore contradict \cref{lem:eventriple} applied to $d,q$, the conditions on the product following from independence of $Aw,Hw,Pw$ on $W$. Interchange $a,b$ for the other test.

To combine the tables put $c=u_0+u_1$, $d'=v_0+v_1$ in $W$ and write $[p,q]=T(w,p,q)$. By bilinearity the same $13$ bits can be read in the following order,
\[
\begin{array}{rl}
6 & \text{all pairs from } h_1,h_2,c,d',\\
3 & [h_1,u_0],\ [h_2,u_0],\ [u_0,d'],\\
3 & [h_1,v_0],\ [h_2,v_0],\ [c,v_0],\\
1 & [u_0,v_0].
\end{array}
\]
The first six are fixed by the choice on $W$. The next three depend only on the additional column through $u$, the next three only on that through $v$. Thus for each $w$ we have a subset of the eight possible values of the first triple admitting some extension in the table. Take its inverse image among the $2^{13}$ columns through $u$ and intersect these sets over all $w$. For each surviving column repeat with the second triple and the columns through $v$, still allowing the last bit to be chosen separately at each $w$. This relaxation can only enlarge the set of solutions. The counts are
\[
\begin{array}{lr}
 \text{choices on }W\text{ including the matrix record} & 61{,}400\cdot 2^{14}=1{,}005{,}977{,}600\\
 \text{extensions by a first column passing every local test} & 4{,}074{,}198\\
 \text{extensions admitting a common second column} & 0 .
\end{array}
\]
This excludes $L\subset Y$.
\end{proof}

\begin{lemma}\label{lem:evenactive}
The full affine Gram rank of $m$ cannot be ten.
\end{lemma}

\begin{proof}
By \cref{lem:eveninactive} we can take $a$ odd. Then $b$ is odd as well, $G$ is the identity on the pair $a,b$, and we take $C$ orthogonal to this pair for $G$. Now $A,H,P,J$ are alternating, with $J$ nonsingular. The four odd forms $a,b,a+z,b+z$ give respectively a unit entry together with $A,H,A+P,H+P$, so all four matrices are nonsingular. The even form $e+z$ gives $\rk(J+P)\ge6$.

\emph{The two matrices.} Fix $P$ in symplectic coordinates. The possible $A$ up to congruence preserving $P$ and replacement of $A$ by $A+P$ have four types. Indeed, apply the canonical form of \cref{sec:pair} to $P,A$. The regular blocks have half-sizes summing to four, and neither $0$ nor $1$ is a root. Writing $q=t^2+t+1$, we can have two blocks for $q$, one for $q^2$, or one for an irreducible quartic. Of the three irreducible quartics two are interchanged by $t\mapsto t+1$. The replacement is made by changing both $a,b$ by $z$.

For each type enumerate $\{H,H+P\}$ up to basis changes preserving $P$ and the unordered pair $\{A,A+P\}$. It suffices to use a subgroup, testing both choices of $H$ in each representative. To generate the second pairs use consecutive symplectic pairs for $P$, and set $H_{67}=0$ to choose one of the two matrices. Each of the two leading blocks of order seven must have rank six, and the respective last column must pair to one with its radical vector. These are two affine equations on six bits. Of the $2^{21}$ initial blocks, $1{,}451{,}520$ admit $16$ columns and $12{,}096$ admit $32$, the rest none. This gives $23{,}611{,}392$ pairs.

Here are explicit changes of basis for the orbit calculation. Let $p$ be the minimal polynomial of $P^{-1}A$ and put $E=\F[t]/(p)$, $l=\deg p$. On $E^{8/l}$ take the standard symplectic pairing $B_0$ with consecutive pairs. Take for $P,A$ the coefficients of $t^{l-1}$ in $B_0,tB_0$ respectively. The multiplication pairing taking this coefficient is nonsingular, as is seen by multiplying a polynomial of degree $j$ by $t^{l-1-j}$. Thus these are the required models, using dual binary bases on the two members of each pair. For $l=4$ use the interchange of the two coordinates and the shears $(u,v)\mapsto(u+t^iv,v)$, $0\le i<4$. For $l=2$ use $v\mapsto v+B_0(c,v)c$ for $c=e_i,te_i$ on the four coordinate axes, and
\[
 c=e_1+e_3,\quad te_1+e_3,\quad (1+t)e_1+e_3,\quad
 e_1+te_3,\quad e_1+(1+t)e_3 ,
\]
numbering the axes from one. Also use $t\mapsto t+1$ when it preserves $p$. This preserves the top coefficient and interchanges $A,A+P$.

Order the types as below, discarding a pair when interchange of $a,b$ gives an earlier first type. Impose the conditions on $J,J+P$. If $\ker(J+P)$ is a plane isotropic for $J$, then $A,H$ must vanish on this plane by \cref{lem:evenproduct}, applied to a basis of the plane in $K_{e+z}$. The counts are
\[
\begin{array}{lrrr}
 p & \text{Second pair orbits} & \text{After ordering and ranks} & \text{After \cref{lem:evenproduct}}\\
 q &99&90&84\\
 t^4+t+1 &3{,}674&3{,}069&2{,}671\\
 q^2 &4{,}180&2{,}606&2{,}277\\
 t^4+t^3+1 &6{,}936&2{,}852&2{,}484\\
 \hline
 &14{,}889&8{,}617&7{,}516 .
\end{array}
\]

\emph{The odd halves.} For $0\ne d\in C$, $\epsilon\in\F$, the matrix of $M_{b+d+\epsilon z}$ in the order $b,a,z,C$ is
\[
 \begin{pmatrix}
  1&0&0&(Hd)^t\\
  0&0&0&(Ad)^t\\
  0&0&0&(Pd)^t\\
  Hd&Ad&Pd&H+\epsilon P+M_d|_C
 \end{pmatrix}.
\]
Eliminate the first row and column, then the two pairs given by the independent rows $Ad,Pd$. On $U_d=\ker(Ad)\cap\ker(Pd)\subset C$, $Hd$ and $Jd$ agree. The remaining matrix is therefore the restriction of
\[
 H+\epsilon P+M_d|_C+(Jd)(Jd)^t .
\]
This restriction is alternating and kills $d$. Denoting the induced form on $U_d/\langle d\rangle$ by $F$, we have
\begin{equation}\label{eq:oddpf}
 \rk(M_{b+d+\epsilon z})=5+\rk(F).
\end{equation}
For $a+d+\epsilon z$ interchange $A,H$. Thus the remaining $4(2^8-1)=1{,}020$ odd rank tests each ask that an alternating form on a five-space have rank four. Equivalently, at least one of its five principal Pfaffians of order four must be nonzero.

\emph{The cubic entries.} For each of the $7{,}516$ pairs a search through the planes of $C$ gives a plane $U$ on which
\[
 P D^{-1}P\quad\text{vanishes for }D=P,A,H,A+P,H+P,\qquad
 AU\cap PU=HU\cap PU=0 .
\]
Only the vanishing conditions are needed for the argument. They alone always admit a plane, since for any nonzero first vector they give at most five linear conditions on the second, all satisfied by the first. In particular $W=U^{\perp_P}$ has dimension six and each $D|_W$ has radical $D^{-1}PU$ of dimension two. Choose coordinates numbered from zero in which $W$ has indices $0,\ldots,5$, $U$ has indices $4,5$, and the pairs of $P$ are $01,23,46,57$. The change $\eta\wedge P$ allows us to set the entries
\[
 012,\ 013,\ 014,\ 015,\ 016,\ 017,\ 023,\ 123
\]
to zero, since their changes are the eight coordinates of $\eta$ in some order. The remaining entries split into four groups $s,x,y,t$ of sizes $14,14,14,6$, according as they use neither of $6,7$, just $6$, just $7$, or both.

For each $s$ form lists of possible $x,y,x+y$. To see why these suffice for the preliminary tests, take as many basis representatives of $U_d/\langle d\rangle$ in $W$ as possible. For $d\in W$ the block on these representatives depends only on $s$. If all five lie in $W$, test the rank immediately. If four lie in $W$, the last column depends, for fixed $s$, only on $\alpha x+\beta y$, where $(\alpha,\beta)$ is the image of the last representative modulo $W$. If three lie in $W$, take the remaining representatives to have images $(1,0),(0,1)$. Their columns against the first three are $c_1+Lx,c_2+Ly$ for the same linear map $L$, by expansion of the cubic. When the leading block is zero these columns must be independent. This is the nonvanishing of each column and of their sum, three separate list tests. When the leading block is nonzero we defer the test.

For $d\notin W$, $Ad,Pd$ are independent on $W$ since $D^{-1}PU\subset W$ for $D=A,P,A+P$. Thus there are four representatives in $W$. Their block depends only on $s$ and the combination specified by $d\bmod W$, and cannot be zero since one more column can increase the rank by at most two. The same applies with $H$ in place of $A$.

We now take all pairs $x,y$ whose sum is on the third list. For the deferred tests with $d\in W$ only the entry between the last two representatives can depend on $t$, through the scalar product $t^td$. Test all $64$ choices of $t$ simultaneously and check the remaining ranks by \eqref{eq:oddpf}. The exhaustive computation gives
\[
\begin{array}{lr}
 \text{pairs from the first two lists} & 380{,}563{,}225{,}924\\
 \text{pairs with sum on the third list} & 2{,}450{,}742{,}090\\
 \text{pairs admitting some }t\text{ after the tests inside }W & 4{,}213\\
 \text{complete assignments passing every odd rank test} & 48 .
\end{array}
\]
Here the odd rank tests alone leave solutions. We give the last check explicitly. The following table records the $48$ assignments, in two groups of $24$. In hexadecimal notation, bit $j(j-1)/2+i$ of a matrix gives its entry $ij$, $0\le i<j<8$. For the cubic, order the triples $i<j<k$ lexicographically by $(k,j,i)$, omitting the eight entries set to zero above. Put the first of the $48$ bits in the least significant place. Each word is followed by two vectors $u,v$ in $C$, in decimal notation with bit $i$ giving coordinate $i$.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
\multicolumn{4}{c}{$A=\mathtt{12c0fd9},\ H=\mathtt{2a0a0a9}$}\\
$\mathtt{3229d7d0c42a}\ (5,18)$ & $\mathtt{25720cdbc7d0}\ (6,10)$ & $\mathtt{6f6087844f52}\ (8,48)$ & $\mathtt{8916f8e48faa}\ (1,54)$\\
$\mathtt{e8379f0814ad}\ (2,20)$ & $\mathtt{0f3bb85c9535}\ (6,8)$ & $\mathtt{c7887a8c9d4f}\ (2,21)$ & $\mathtt{d1a9f9b3dfd5}\ (1,48)$\\
$\mathtt{6cac6fb36355}\ (1,88)$ & $\mathtt{79ade53ba3a6}\ (6,66)$ & $\mathtt{7cd836246870}\ (1,12)$ & $\mathtt{9eb84a1f2888}\ (1,2)$\\
$\mathtt{d2ff1be8e9b5}\ (5,40)$ & $\mathtt{36d3350bea44}\ (5,41)$ & $\mathtt{1e4352136b79}\ (7,9)$ & $\mathtt{fc232e282b81}\ (2,60)$\\
$\mathtt{1bb50310b07e}\ (6,169)$ & $\mathtt{0aa28ac3f08d}\ (3,29)$ & $\mathtt{275eb6b4b0d0}\ (2,4)$ & $\mathtt{8b23cafbf21c}\ (3,72)$\\
$\mathtt{c208c063f241}\ (1,60)$ & $\mathtt{9a344328b2ef}\ (9,16)$ & $\mathtt{ebfb773f38aa}\ (1,2)$ & $\mathtt{ff80a583b939}\ (1,14)$\\
\midrule
\multicolumn{4}{c}{$A=\mathtt{12c0fd9},\ H=\mathtt{6a8a088}$}\\
$\mathtt{2f3e0dfcc84d}\ (6,26)$ & $\mathtt{d9b312f84a24}\ (2,13)$ & $\mathtt{c503cb23cc50}\ (9,16)$ & $\mathtt{42d971a88ca8}\ (1,30)$\\
$\mathtt{6901cf1f5008}\ (1,8)$ & $\mathtt{8b61b32410f0}\ (1,12)$ & $\mathtt{5ee40a7411db}\ (4,10)$ & $\mathtt{a9134d44d2d2}\ (1,46)$\\
$\mathtt{0b9aab285301}\ (4,8)$ & $\mathtt{e9fad71313f9}\ (4,73)$ & $\mathtt{b60284c094ad}\ (5,25)$ & $\mathtt{30a2667f9535}\ (5,25)$\\
$\mathtt{51784878a13c}\ (1,42)$ & $\mathtt{25d5071be1cf}\ (7,10)$ & $\mathtt{6ec037f7a40a}\ (4,10)$ & $\mathtt{df851023e441}\ (1,34)$\\
$\mathtt{7fd7be24e4f9}\ (4,41)$ & $\mathtt{da7ffacf6623}\ (1,12)$ & $\mathtt{fe56fe1ce668}\ (3,28)$ & $\mathtt{ef4177cfa69b}\ (3,13)$\\
$\mathtt{d074aa47b8aa}\ (5,34)$ & $\mathtt{a5a3bd10b939}\ (2,9)$ & $\mathtt{5d28e2433ddc}\ (1,42)$ & $\mathtt{59a8509bfede}\ (9,16)$\\
\bottomrule
\end{tabular}
\end{center}
For each entry put $w=u+v$, $g=M_uv$, $i=\dim(K_u\cap K_v)$. Direct binary elimination gives
\[
 \begin{gathered}
 G(u,v)=0,\quad g\notin\{0,Gu,Gv\},\quad
 \rk(M_u)=\rk(M_v)=\rk(M_w)=8,\\
 \dim(K_u+K_v+K_w)=9-2i .
 \end{gathered}
\]
For clarity, the matrices are formed on the full space in the basis of $C$ followed by $a,b,z$. The rows at these last three indices in $M_u$ are $Au,Hu,Pu$ extended by zeros, and the repeated entries on $C$ are given by $J=A+H$. There are $43$ cases with $i=0$ and five with $i=1$. The last equality says precisely that the kernels form a direct sum modulo their common intersection. Since $J$ is nonsingular and $u,v$ are distinct nonzero vectors of $C$, \cref{lem:eventriple} gives a contradiction in every case. With other choices of representatives one can simply try all pairs $u,v\in Y$ independent modulo $e$ in \cref{lem:eventriple}. An invertible change of coordinates carries a pair giving a contradiction to such a pair.
\end{proof}

\begin{proof}[Proof of \cref{thm:even32}]
By \cref{thm:odd33} an even full weight greater than $32$ must be $34$. By \cref{prop:evenred} the full affine Gram rank would then be eight or ten, contrary to \cref{lem:eveneight,lem:evenactive}. Equality is attained by the pure syndrome of \cref{thm:witness10}.
\end{proof}

\begin{proof}[Proof of \cref{thm:D10}]
Apply \cref{thm:even32} to the even completion of each $S\in\T_{10}$. By \cref{rem:parity} this gives $\ell(S)\le32$. The lower bound follows from the explicit example in \cref{app:witness10}. It also follows from $D(10)\ge D(9)=31$ by \cref{rem:restrict,prop:punct} and~\ref{in:radii}. Finally $\rho(\RM(6,10))=D(10)+1$ by \cref{prop:punct}.
\end{proof}

% ===========================================================================
\section{The remaining gap for ten qubits}\label{sec:open10}
It remains to decide whether there is an odd full syndrome of weight $33$. There is an equivalent question concerning just the even full syndromes with zero first moment. For a full syndrome $s$ call a point $p$ a \emph{hole} of $s$ if no set of size $\mathrm w(s)$ representing $s$ contains $p$.

\begin{proposition}\label{prop:holes}
Let $\mathcal Z$ be the set of even full syndromes of weight $32$ in ten variables with zero first moment. The map $(s,p)\mapsto s+\delta_p$ is a bijection from pairs consisting of $s\in\mathcal Z$ and a hole $p$ of $s$ to odd full syndromes of weight $33$. In particular $D(10)=31$ if every $s\in\mathcal Z$ has a minimum support through every point, and $D(10)=32$ otherwise.
\end{proposition}

\begin{proof}
Toggling $p$ reduces the weight by one precisely when some minimum support contains $p$, as is seen by toggling $p$ back. Thus a pair as in the statement gives an odd syndrome of weight $33$ with first moment $p$. Conversely, if $\mathrm w(m)=33$, then for \emph{every} $q$
\[
 32\le\mathrm w(m+\delta_q)\le32
\]
by the triangle inequality and \cref{thm:even32}. Hence $q$ is a hole of $m+\delta_q$. Taking $q$ to be the first moment of $m$ gives the unique member of $\mathcal Z$ so obtained. The last assertion follows from \cref{prop:punct,thm:even32}.
\end{proof}

By \cref{lem:translate} a pure syndrome in $\mathcal Z$ has no hole. More generally, taking a hole as origin would give a centered odd syndrome with the same covariance, so \cref{thm:ranktwo} excludes covariance ranks zero and two. For this odd syndrome, in the notation of \cref{sec:tenred}, the same estimates as in \cref{prop:cuts10} give
\[
 \rk(\Theta_x)\ge6,\quad 1+\rk(F_x)\ge5\quad(x\notin R),\qquad
 \rk(\Theta_x),\rk(F_x)\ge4\quad(0\ne x\in R).
\]
Indeed we now need cost $31$. On a nonradical cut the small ranks give $2+29$, $4+27$, $1+30$ or $3+28$, using the bounds following \cref{prop:nine29}. On a radical cut of even rank two use $4+27$ if the odd rank is at least five and $3+28$ otherwise. An odd rank at most three opposite an even rank at least four also gives $3+28$, and a zero even rank gives $0+31$.

The final count test of \cref{sec:third} uses the assumption of odd full weight at least $35$. With a budget of $31$ the two matches in \eqref{eq:budget} would require residuals of cost $18$ and $16$, respectively, which our tables do not guarantee.

% ===========================================================================
\section{Exhaustive computations}\label{sec:verification}

\subsection{Finite tests}\label{sec:finite}
We describe a way of specifying the finite tests which is independent of the order of enumeration, the choice of orbit representatives and the tables of short supports. In particular, the intermediate counts are useful for comparison but need not be reproduced by a different enumeration.

\emph{Constructing the tensors.} Take the constant $e$ as the first basis element. At fixed $G$ put
\[
 T_{0ij}=G_{ij},\qquad T_{iij}=G_{ij},\qquad
 T_{ijk}=c_{ijk}\quad (0<i<j<k\le n)
\]
and extend by symmetry. Use only symmetric $G$ with $G_{ii}=G_{0i}$. This gives all the tensors exactly once in the given coordinates, by \cref{sec:syndromes}. For the orbit reduction first center an odd syndrome. At zero first moment take $G$ on the linear functions to be a direct sum of symplectic pairs followed by zeros. At nonzero first moment in the even case split off $e,x$ as in \cref{lem:evenfloors} and do the same on their orthogonal complement. In another basis use the same rules by substitution. For example, prescribing $M_x$ on a subspace just imposes affine equations on the $c_{ijk}$.

Here is a common enumeration rule for the calculations of \cref{app:evenred}. It also gives a slower way to check a case without making all the indicated reductions. Maintain an affine system on the remaining coefficients by binary elimination. For each rank test on $M_f$, form its possible matrices by adding to one particular solution all combinations of a basis of the image of the homogeneous system under $T\mapsto M_f$. Test by row reduction and take the inverse images of the allowed values. The same prescription applies to several contractions together, in particular to two for \cref{lem:eventriple}. One can first impose all the affine equations common to the allowed values. In using just a submatrix of size $j$ in dimension $d$, rank $r$ permits final ranks only in $[r,r+2(d-j)]$. All these tests may be done before assigning the other entries.

More explicitly, with $\mathcal L$ the current affine set of extensions, a test given by a linear map $P$ and a set $A$ of allowed values replaces $\mathcal L$ by
\[
 \bigcup_{u\in P(\mathcal L)\cap A}
       \bigl(\mathcal L\cap P^{-1}(u)\bigr).
\]
An empty intersection terminates a branch. If the intersection equals $P(\mathcal L)$ the test may be dropped. Otherwise one may branch on these fibers, or on one free coefficient and repeat the tests. The proof of this rule is just the decomposition into fibers. It suffices to visit the nonconstant forms $f$ in the affine space, testing both $f$ and $e+f$. For the three-kernel test put $c=a+b$, compute bases of $K_a,K_b,K_c$, and put $i=\dim(K_a\cap K_b)$. When the other hypotheses of \cref{lem:eventriple} hold, reject precisely when the concatenated bases have rank $9-2i$. This implements the direct sum test since the three pairwise intersections coincide.

\emph{Symmetries.} For a list of linear or affine changes preserving a test, one may retain the least binary vector in each orbit. To compute an orbit start with the given vector and repeatedly adjoin its images under the generators until the set stops growing. When the entries are chosen in blocks use the stabiliser of the preceding blocks. A change to a previously retained case must preserve all fixed entries and the conditions still to be imposed. For changes of lifts acting by translations, reducing by a basis of the space of changes suffices. One can omit any of these reductions at the expense of repeating cases.

\emph{Enumerating residuals.} Suppose a half in $n$ variables can be matched by $l$ points and we seek a support of size at most $k$. Take the last coordinate as indicator of that half. To enumerate possible exceptions it suffices to form
\[
  \sigma(P\times\{1\})+\iota(E),\qquad
  P\subseteq\F^{n-1},\quad |P|=l,\quad \mathrm w(E)>k-l ,
\]
where $\iota$ places the residual on the half with last coordinate zero. Indeed every exception occurs in this way by \cref{lem:halving}. One may first enumerate $E$ up to affine transformations in $n-1$ variables, extending each transformation to both halves. A shear by the last coordinate then translates $P$ arbitrarily without moving $E$. Thus for $l\ge1$ affinely independent points use zero and all ordered independent $(l-1)$-tuples, and for the dependent six-point match of \cref{lem:evenimprove} use zero, four independent vectors and their sum. For each resulting syndrome test the prescribed ranks and try the other matches. In this enumeration any set containing all the possible $E$ suffices. For example one can apply the same procedure recursively, taking each possible least matching cost in turn and testing that no cut has smaller cost.

\emph{Checking the support tests.} We give an exact alternative to using stored upper bounds. Order the points of $\F^n$ by their binary indices and let $b_i$ be the vector of their monomials of degree at most three. For syndrome $s$ and budget $k$, define $C(j,s,k)$ to be one if $s$ is a sum of at most $k$ distinct columns of indices less than $j$. For $s=0$ it is one, and for $s\ne0$ it is zero if $j=0$ or $k=0$. Otherwise use
\[
 C(j,s,k)= C(j-1,s,k)\ \lor\
             C(j-1,s+b_{j-1},k-1).
\]
This follows by separating the sums using the last column. A branch may be discarded if $s$ is outside the span of the remaining columns or if any contraction of $s$ has rank greater than $k$. The latter follows since a column contributes rank at most one. For ten variables the direct recursion can be very slow. Here is a more useful way of finding the short lists in these calculations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item To obtain an initial point list from the target moments, add the coordinate flat spanned by the basis vectors in $I$ for each nonzero moment with index set $I$, including $I=\varnothing$. This flat has just one nonzero monomial sum, namely at $I$.
\item Try the nonconstant affine indicators $f$ in order of increasing cost of matching $M_f$ by \cref{lem:grammatch}. For each match $P$ of cost at most $k$, pass the projected list for $s+\sigma(P)$ to the same test on the opposite half with budget $k-|P|$. In coordinates with $f$ last, projection just deletes that coordinate. Lift a successful list with $f=0$ and adjoin $P$.
\item Vary a match by adding the sum of any four of its points to each of the four. The four augmented columns are multiplied by $I+\mathbf1\mathbf1^t$, an orthogonal change preserving the constant row. One can try several of the cheapest cuts before trying further changes of matches. At five variables test the $64$ translates of the list by words of $\RM(1,5)$, which are all the representatives by \cref{prop:punct} and Reed--Muller duality.
\end{enumerate}
For a positive answer one simply adds the columns of the returned list. Failure to find a list in a limited search never certifies a lower bound. If necessary one can exhaust the matches on one half by taking all sets of size at most $k$ with the required second moments, allowing costs above the minimum. This version is exact by splitting any support into its two halves. The lower-dimensional tables, changes of matches and lifting of supports in \cref{sec:search,app:eight} allow one to reuse a positive answer in many cases. An incomplete table is sufficient provided that every case for which the table fails is retained. A finite exclusion by supports means that $C(2^n,s,k)=1$ for every remaining $s$ at the indicated budget.

\subsection{Scope of the computations}
The proof of the upper bound in Theorem~B is computer-assisted. It uses the covering radii in~\ref{in:radii} and the upper bound in~\ref{in:pure10}. The proof of the lower bound in \cref{app:witness10} uses neither input. For the odd bound the main searches are those of \cref{sec:nine,sec:search,sec:ranktwo,app:eight,app:pairs}. For the even bound the finite reductions of \cref{app:evenred} precede the two searches of \cref{sec:evenrank8,sec:evenrank10}. When checking a reduction use only the rank bounds already obtained at that step. In particular the calculation for $\lambda=0$ uses no assumption about odd halves.

In rank eight it is essential to retain the possible nonsingular pair described in \cref{sec:evenrank8}. Repeating the calculation with this possibility gives $4{,}414$ consistent systems in the volume case. In rank ten both enumerations of pairs of matrices in \cref{sec:evenrank10} were independently repeated. This includes the reduction of $333{,}064$ records to $61{,}400$ by \cref{lem:evenpf} and, in the other case, the choice of a plane for each of the $7{,}516$ pairs. For the $48$ final assignments we checked both the odd ranks and the indicated kernel dimensions directly from the printed table. A separate calculation found $32$ distinct points for each assignment and verified all their moments.

Checking the final assignments does not establish that the lists are exhaustive. The proof uses the results of the finite enumerations, including the searches over the remaining cubic entries. Only some of these calculations have been independently repeated. A complete formal verification of the reductions and of the computations is left to future work in Lean.

% ===========================================================================
\section{Sharpness and limitations}\label{sec:sharp}

\begin{proposition}[the constant $\tfrac32$ is optimal]\label{prop:sharp}
If $A,B,A+B$ all have rank $m$, then every solution of \eqref{eq:split} has $\rk(G_{10})+\rk(G_{01})+\rk(G_{11})\ge\tfrac32m$. Such pairs exist for every positive $m$ divisible by $4$.
\end{proposition}

\begin{proof}
Rank subadditivity applied to $A=G_{10}+G_{11}$, $B=G_{01}+G_{11}$ and $A+B=G_{10}+G_{01}$ gives three inequalities of the form $m\le\rk+\rk$. Adding them proves the bound. For the example, let $T$ be block diagonal with $m/4$ copies of $T_0=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$, the companion matrix of $x^2+x+1$, and take $A=H(I_{m/2})$, $B=H(T)$. Both $T_0$ and $T_0+I_2$ are invertible, so $A$, $B$ and $A+B=H(I+T)$ have full rank by \eqref{eq:Hrank}.
\end{proof}

The same obstruction holds directly for cube counts with prescribed slices $A_*=A$, $B_*=B$ in \eqref{eq:slices}. If $k_s$ cubes carry label $s$, then $\rk M_s\le k_s$, and the argument above gives $k_{10}+k_{01}+k_{11}\ge\frac32m$. Such slices are realised by elements of $\T_n$, since the coordinates $s_I$ of \cref{prop:dim} can be chosen freely. So the local step of \cref{prop:recurrence} is optimal up to the additive constant.

This is a \emph{local} statement only. Eliminating two coordinates changes the remaining tail tensor, and nothing forces all later steps to meet the worst case simultaneously. The best known global lower bound is the sphere-covering bound recalled in \cref{sec:intro}, with leading constant $\tfrac16$.

% ===========================================================================
\section*{Statement on the use of AI}
In this project we used the AI models Astra~6.3 and Opus~5.5. We also used OpenAI Codex in preparing the proof for even full syndromes. These systems assisted with exploring constructions and case distinctions, drafting and checking proofs, searching the literature, writing and running the exhaustive computations of \cref{sec:computations,sec:verification}, and preparing the manuscript. Our own experience with CNOT-circuit optimisation and with word lengths and diameters of Cayley graphs was used throughout to improve the results and to steer the interaction with the AI models: to formulate the problem, to select promising directions and discard unproductive ones, and to assess and refine intermediate arguments. The scope of the computational checks is described in \cref{sec:verification}. The authors take full responsibility for the content of this paper.

\section*{Acknowledgements}
The work of F.L.-M. is supported in part by STFC grants APP69281 and ST/C004225/1. F.L.-M. is grateful to Anthropic for access to their models through the Claude Team plan for scientists, and to OpenAI for access to their models via ChatGPT for Academic Researchers.

% ===========================================================================
\appendix
\crefalias{section}{appendix}

\section{Bounds in seven and eight variables}\label{app:eight}

This appendix proves the eight-variable bounds~\ref{in:eight}. We say that a full syndrome \emph{costs} at most $k$ if its full weight is at most $k$. Throughout we use \cref{lem:halving} and \cref{lem:grammatch}: a half whose Gram matrix has rank $s$ is matched by $s$ points if the Gram matrix is nonalternating and by at most $s+2$ points if it is alternating and nonzero, and the residual on the complementary half has the complementary Gram matrix. By~\ref{in:radii}, odd seven-variable syndromes cost at most $19$ and even ones at most $20$.

\subsection{Two consequences in seven variables}\label{app:seven}
We use the following external input from the work of Zhao and Wu~\cite[proof of Proposition~26 and Table~V]{ZhaoWu2026}. Up to affine equivalence, an odd seven-variable full syndrome of full weight $19$ with nonzero centered covariance belongs to one of eight classes, which we label by their indices $1$, $1000$, $1303$, $1304$, $1355$, $1362$, $1538$, $1547$ in that table. We use only this necessary condition.

For an odd support $O$, translate it by its first moment to center it, and put
\[
G=\sum_{v\in O}vv^t,\qquad G_a=\sum_{v\in O:\ \ip av=1}vv^t\qquad(a\ne0).
\]
The \emph{profile} of $O$ consists of $\rk(G)$ and the multiset of the $127$ ranks $\rk(G_a)$. It depends only on the affine class of the full syndrome of $O$, since the moments through degree three are determined by the syndrome and after centering an affine equivalence acts linearly. An affine three-flat has zero moments through degree two, and its cubic moments depend only on its direction space, because translating a cubic changes it only by terms of lower degree. Hence adding a three-flat to a syndrome changes it by a pure syndrome that depends only on the direction.

\begin{lemma}\label{lem:seven18}
Let $E$ be an even seven-variable full syndrome whose first moment $u$ is nonzero and whose full affine Gram matrix has rank $s\ge4$. Then $E$ costs at most $18$.
\end{lemma}

\begin{proof}
Otherwise $E$ costs $20$, and adding any point $y$ gives an odd syndrome of full weight $19$. Write the full affine Gram matrix as $\left(\begin{smallmatrix}0&u^t\\u&G_0\end{smallmatrix}\right)$. Its restriction to the linear forms annihilating $u$ has rank $s-2\ge2$, by splitting off the constant and a linear form taking the value one on $u$. After adding $y$ the centered covariance is $G_0+yy^t+(u+y)(u+y)^t$, whose restriction to the same subspace is unchanged and hence nonzero. Normalise one of these odd syndromes to a centered candidate $O_i$ by an affine map; in these coordinates $E$ is $O_i$ plus a point $x$. Then for every $y$ the profile of $O_i+\{x\}+\{y\}$ must be one of the eight candidate profiles. A finite check over the eight indices and all $128$ choices of $x$ and of $y$ leaves only $(i,x)=(1303,0),(1304,0),(1538,0)$. In all three cases $E$ has zero first moment, a contradiction, since invertible affine changes preserve the vanishing of the first moment of an even syndrome.
\end{proof}

\begin{lemma}\label{lem:cand1}
Candidate $1$ is the only candidate of centered covariance rank $6$, and all its $127$ matrices $G_a$ have rank $6$. Among the $11{,}811$ three-dimensional linear subspaces of $\F^7$, exactly $21$ have the property that adding a three-flat with this direction to candidate~$1$ preserves this profile, and no two of these $21$ subspaces meet in dimension two. The same holds after transporting the candidate by any affine equivalence.
\end{lemma}

Both lemmas were verified by exhaustive computation on the eight candidate supports. In \cref{lem:cand1} the $210$ pairs of retained subspaces meet in $126$ cases in zero only and in $84$ cases in a line.

\subsection{Odd eight-variable syndromes of centered rank at least four}\label{app:odd8}

\begin{proposition}\label{prop:odd8}
Every odd full syndrome in eight variables of centered rank at least $4$ costs at most $23$.
\end{proposition}

\begin{proof}
Let $m$ be such a syndrome, centered, with covariance $B$, cubic form $\Theta$ and $R=\ker B$, as in \cref{sec:moments}, and suppose it costs more than $23$. For $x\notin R$ the half $\{x=1\}$ is even and nonalternating, of even Gram rank $\rk(\Theta_x)$, and the half $\{x=0\}$ is odd, of Gram rank $1+\rk(F_x)\le7$ (\cref{lem:halves}).
\begin{itemize}[leftmargin=2em]
\item If $\rk(\Theta_x)\le4$, matching $\{x=1\}$ leaves an odd seven-variable residual, giving $4+19$.
\item If $\rk(\Theta_x)\ge6$ and $1+\rk(F_x)\le5$, matching $\{x=0\}$ leaves an even residual with nonzero first moment and full affine Gram rank $\rk(\Theta_x)\ge6$, giving $5+18$ by \cref{lem:seven18}.
\item If $\rk(\Theta_x)=6$ and $1+\rk(F_x)=7$, match $\{x=1\}$ by six points; their seven-coordinate tails are affinely independent. The odd residual has centered rank $6$ and must cost $19$, so it is equivalent to candidate~$1$. Replacing four of the six points by the complementary four points of the affine three-flat they span preserves the Gram data and changes the residual by the three-flat of their tails. The subsets $\{1,2,3,4\}$ and $\{1,2,3,5\}$ give distinct direction spaces meeting in dimension two, by affine independence. By \cref{lem:cand1} one of the two replacements leaves a residual not equivalent to candidate~$1$, hence of cost at most $17$, giving $6+17$.
\end{itemize}
Consequently $\Theta_x$ is nonsingular for every $x\notin R$. We exclude this for each of the three possible ranks of $B$.

\emph{Rank eight.} The Boolean polynomial $\det\Theta_x$ is the indicator of $x\ne0$. In a symplectic basis, write $\bar k$ for the partner of the index $k$ and use the variables $z_k=x_{\bar k}$, so that the diagonal of $\Theta_x$ is $(z_k)$. In the expansion of a symmetric binary determinant, a permutation cancels with its inverse unless it is an involution, a fixed point contributes its diagonal entry, and a transposition contributes the square of a linear form, which is a linear form as a Boolean function. We compute the coefficient of $\prod_{k\ne i,j}z_k$ for a symplectic pair $i,j$. Only involutions with at most two transpositions occur. If there is one, it must be $(ij)$, contributing $\sum_{l\ne i,j}\Theta_{ij\bar l}$, where $\Theta_{abc}=\Theta(e_a,e_b,e_c)$. With two transpositions the extra moved indices $k,l$ lie outside $\{i,j\}$, with required labels $k,l$ in either order. The matching $(ij)(kl)$ contributes
\[
\sum_{k\ne i,j}\Theta_{ij\bar k}\sum_{l\ne i,j,k}\Theta_{kl\bar l}=\sum_{k\ne i,j}\Theta_{ij\bar k},
\]
because terms with $l,\bar l$ cancel except $l=\bar k$, which contributes $\Theta_{k\bar kk}=B_{k\bar k}=1$. This cancels the contribution of $(ij)$. The remaining matchings give
\[
\sum_{\substack{k,l\notin\{i,j\}\\k\ne l}}\bigl(\Theta_{ik\bar k}\Theta_{jl\bar l}+\Theta_{ik\bar l}\Theta_{jl\bar k}\bigr)=0 ;
\]
one may include $k=l$, as the summands then cancel, the first sum factors into two sums that vanish by partner pairing, and the second cancels under $(k,l)\mapsto(\bar l,\bar k)$, with fixed terms zero since $\Theta_{ikk}=B_{ik}=0$. Thus the coefficient vanishes, whereas in the indicator $1+\prod_k(1+z_k)$ of $x\ne0$ it equals one.

\emph{Rank six.} For $0\ne a\in R$ the alternating matrix $\Theta_a$ kills $a$ and has even nullity, and its kernel lies in $R$ because $\Theta_ax=\Theta_xa$ and $\Theta_x$ is nonsingular for $x\notin R$. Hence $\ker\Theta_a=R$. Write $R=\langle p,q\rangle$ and choose a complement $W$ of $R$. On $W$ the alternating forms $P=\Theta_p|_W$, $Q=\Theta_q|_W$ and $P+Q$ are nonsingular. For $0\ne x\in W$ the functionals $B(x,-)$, $P(x,-)$, $Q(x,-)$ on $W$ are independent, being the rows of $\Theta_x$ at the independent vectors $x,p,q$, all vanishing on $R$. Let $H_x\subseteq W$ be their common kernel, of dimension three and containing $x$. For $s,t\in\F$, under $\Theta_{x+sp+tq}$ the subspace $\langle x,p,q\rangle$ is totally isotropic with orthogonal complement $H_x\oplus R$, and the induced form on the quotient $H_x/\langle x\rangle$ is nonsingular and alternating, induced by $\Theta_x|_W+sP+tQ$. As there is only one nonsingular alternating form on a binary plane, $P$ and $Q$ vanish on $H_x\times H_x$. So $H_x$ is Lagrangian for $P$ and $Q$, hence invariant under $D=P^{-1}Q$. Since $D$ and $D+I$ are invertible, $D|_{H_x}$ has no invariant line and no invariant plane, so $x,Dx,D^2x$ is a basis of $H_x$, and nonsingularity on the quotient gives $\Theta(x,Dx,D^2x)=1$ for all $0\ne x\in W$. This is impossible for a polynomial of degree at most three on a six-dimensional space.

\emph{Rank four.} For $0\ne a\in R$, $\ker\Theta_a\subseteq R$ has even dimension at least two. Choose $b\in\ker\Theta_a$ independent of $a$. Then $a\wedge b$ annihilates the image of the linear map $V\to\bigwedge^2R^*$, $x\mapsto\Theta_x|_R$. These bivectors span a space of dimension at least three, since otherwise their at most three nonzero values would account for at most nine of the fifteen possible $a$, a nonzero decomposable bivector determining its plane. So the image has dimension at most $6-3=3$, and the kernel has dimension at least five. Choose $x$ in that kernel outside $R$. Then $R$ is a totally isotropic four-space for the nonsingular form $\Theta_x$ on the eight-space, so $R=R^{\perp_{\Theta_x}}$. But $\Theta_x(x,a)=B(x,a)=0$ for all $a\in R$, forcing $x\in R$, a contradiction.
\end{proof}

\subsection{Even eight-variable syndromes with nonzero first moment}\label{app:even8}

\begin{proposition}\label{prop:even8}
Every even full syndrome in eight variables with nonzero first moment costs at most $24$.
\end{proposition}

\begin{proof}
Choose a linear coordinate with first moment one. Both of its halves are odd, of odd Gram rank at most $7$. If one has rank at most $5$, we get $5+19=24$. Otherwise match one half by seven affinely independent points; the opposite odd residual has centered rank $6$. Suppose every such choice leaves cost $19$; then the residual is equivalent to candidate~$1$. Toggling the affine three-flat spanned by any four of the seven points exchanges them for the complementary four points and preserves their quadratic data; by independence the flat contains none of the other three points. The residual changes by the direction space of this flat. These $\binom74=35$ direction spaces are distinct: each contains the six pairwise differences of its four points, all differences of the seven points are distinct, and two distinct four-subsets share at most three pairs. But by \cref{lem:cand1} only $21$ direction spaces preserve the profile of candidate~$1$, a contradiction.
\end{proof}

\subsection{Even eight-variable syndromes with zero first moment}\label{app:even8zero}

\begin{proposition}\label{prop:even8zero}
Every even full syndrome in eight variables with zero first moment and covariance of rank at least $4$ costs at most $24$.
\end{proposition}

\begin{proof}
Even syndromes cost at most $26$ by~\ref{in:radii}, and an even syndrome has even weight. The words with zero constant moment and zero first moment are those orthogonal to $\RM(1,8)$, that is, the words of $\RM(6,8)$. By~\cite[\S6.2]{GillotLangevin2024}, up to equivalence there are only two cosets of $\RM(4,8)$ in $\RM(6,8)$ of minimum weight $26$, represented by a polynomial with no monomial of degree six and by one with exactly one such monomial. For a word $f$ the moment $\sum_vf(v)x_ix_j$ is the coefficient of the complementary sextic monomial $\prod_{k\ne i,j}x_k$ in $f$. Hence these two cosets have covariance of rank $0$ and $2$.
\end{proof}

\subsection{Even eight-variable syndromes of full affine Gram rank at least six}\label{app:even8six}

\begin{proposition}\label{prop:even8six}
Every even full syndrome in eight variables with nonzero first moment and full affine Gram rank at least $6$ costs at most $22$.
\end{proposition}

Let $E$ be such a syndrome and suppose it costs more than $22$. A cut into two odd halves exists because the first moment is nonzero. An odd half of Gram rank at most $3$ gives $3+19=22$, so every odd half has rank $5$ or $7$.

\emph{Opposite ranks five and seven.} Match the rank-five half by five affinely independent points $q_1,\dots,q_5$. The odd seven-variable residual has centered rank $6$, must cost $19$ and is therefore equivalent to candidate~$1$. Fix $i$ and add $s_i=\sum_{j\ne i}q_j$ to the four points $q_j$, $j\ne i$. On the index space this is the orthogonal transvection along the weight-four indicator of these points, so it preserves the Gram matrix, and the old and new four points together form their affine three-flat. For distinct $i$ these give distinct hyperplanes of the same four-dimensional space of differences, and two of them meet in dimension two. By \cref{lem:cand1} one of these replacements gives $5+17$. Hence the two odd halves of every odd cut have equal ranks.

\emph{Opposite ranks five and five.} Suppose some odd cut has ranks $5,5$. Use coordinates $(z,b)$ with the five matching points in $\{b=1\}$. The residual on $\{b=0\}$ is an odd seven-variable syndrome of centered rank $4$ that must cost $19$, so it is one of the candidates $1000$, $1303$, $1304$, $1355$, $1362$. Transform the coordinates on $\{b=0\}$ so that the residual becomes a centered representative $S$ of its candidate; a shear $z\mapsto z+bv$ fixes this side and centers the five points $Q$ independently. Thus $E$ has the same moments as
\[
\{(s,0):s\in S\}\cup\{(q,1):q\in Q\}.
\]
The five vectors $q_i$ span a four-space $U$ and sum to zero, and this is their only linear dependence.

All five alternative matches above must also leave a residual of weight $19$ and centered rank $4$, so each change by a three-flat with direction $H_i$ must keep the residual among the candidates. We use the following affine invariant of a centered seven-variable odd syndrome: with $N_x=m(xzz^t)$, $B=m(zz^t)$ and $F_x=B+N_x+(Bx)(Bx)^t$, the multiset over $x\ne0$ of the triples $(\mathbf 1_{Bx\ne0},\rk(N_x),\rk(F_x))$. For each candidate an exhaustive computation runs over the $11{,}811$ three-dimensional linear subspaces $H\subseteq\F^7$ and retains $H$ if the changed invariant equals that of a candidate. The directions $H_i$ determine $Q$: if $\lambda_i$ is the functional on $U$ with kernel $H_i$, then $\lambda_i(q_j)=0$ for $i=j$ and $1$ for $i\ne j$, since $H_i$ is spanned by the differences of the $q_j$, $j\ne i$, whose sum is $q_i$. In particular $\sum_i\lambda_i=0$ and the $\lambda_i$ span $U^*$. It then groups pairs of retained subspaces meeting in dimension two by their four-dimensional span, chooses four distinct retained hyperplanes in each span, recovers the fifth functional by addition, requires a distinct retained fifth hyperplane, and recovers the $q_j$, rejecting inconsistent choices. For each resulting configuration it computes the Gram matrices of both halves of all $255$ cuts and discards those excluded above, or by the following tests on even cuts: a half matched by at most two points gives $2+20$, and a half matched by at most four points opposite a half with nonzero first moment and full affine Gram rank at least $4$ gives $4+18$ by \cref{lem:seven18}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
candidate & retained three-spaces & five-point sets & after all cuts\\
\midrule
$1000$ & $166$ & $168$ & $0$\\
$1303$ & $275$ & $1{,}176$ & $78$\\
$1304$ & $279$ & $1{,}176$ & $78$\\
$1355$ & $395$ & $840$ & $0$\\
$1362$ & $451$ & $840$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Each of the $156$ surviving configurations has full affine Gram rank $2$, $4$ or $6$, with multiplicities $12$, $84$ and $60$; after centering both sides, the full affine Gram rank is two plus the rank of the sum of the two seven-coordinate second moments. For $132$ of them we verified an explicit representative with at most $22$ points by evaluating all monomials of degree at most three. The remaining $24$ configurations have full affine Gram rank $2$ (twelve of them) or $4$ (twelve of them). Hence this case does not occur at full affine Gram rank at least $6$.

\emph{All odd halves of rank seven.} It remains to treat the case where every odd half has Gram rank $7$. We first derive conditions on even cuts. For a cut into even halves at least one half has nonzero first moment. A half matched by at most two points gives $2+20$, so every nonalternating half has rank at least $4$. An alternating half of rank at most $2$ is matched by at most four points, and the opposite nonalternating half then costs at most $18$ by \cref{lem:seven18}; so every alternating half has rank at least $4$. The same $4+18$ excludes a nonalternating half of rank $4$ opposite a nonalternating half. Suppose a nonalternating half of rank $4$ lies opposite an alternating half. Match it by four affinely independent points in $\{b=1\}$. The seven-variable residual on $\{b=0\}$ must cost $20$ and has alternating Gram matrix of rank at least $4$; by the point-toggle test in the proof of \cref{lem:seven18} it is equivalent to the centered candidate $1303$ or $1304$ plus the origin (the third surviving case has rank $2$). Normalise accordingly. The four matched points have a nonzero sum $s$ of tails. For a tail functional $y$ with $y(s)=1$ and $\epsilon\in\F$ one can choose $\delta$ so that the cut $y+\epsilon+\delta b=1$ contains exactly one of the four matched points. This odd cut has rank $7$, so the part from $\{b=0\}$ has rank at least $6$; that part has the rank of the seven-by-seven matrix of second moments on $\{y+\epsilon=1\}$ of the candidate plus the origin. For both candidates, the $63$ nonzero $y$ for which this rank is below $6$ for one of the two values of $\epsilon$ span $\F^7$ (a direct check), so they cannot all annihilate $s$. Hence on even cuts every nonalternating half has rank at least $6$ and every alternating half rank at least $4$.

The enumeration is done by exhaustive computation. Choose seven coordinates $y=(u,k)$ with zero first moment and one coordinate $z$ with first moment one, and set
\[
B=m(yy^t),\quad c=m(zy),\quad Q=m(zyy^t),\quad \Theta_x=m((\ip xy)yy^t).
\]
Then $B$ is alternating of rank $s\in\{2,4,6\}$, and the full affine Gram rank is $s+2$. Put $B$ in standard form with symplectic pairs followed by zero rows, including the last coordinate $k$. The projected cubic data on distinct indices are $A_{ij}=m(ku_iu_j)$ and $S_{ijl}=m(u_iu_ju_l)$, in $15+20$ bits; the data involving $z$ are $c$ and the $21$ off-diagonal entries of $Q$, with $\diag Q=c$.
\begin{enumerate}[leftmargin=2em]
\item Enumerate the $2^{15}$ choices of $A$ modulo changes of the first six coordinates preserving $B$, including symplectic transvections and additions of radical coordinates; translating $k$ changes $A$ by the six-coordinate block of $B$.
\item For fixed $A$, translating $u$ by $w$ changes $S$ by $B\wedge w$, and $u\mapsto u+kw$ changes $S$ by $A\wedge w$. Pass to the quotient by the span of these shifts and act on it by explicitly checked stabilisers of $A$; every element of the quotient is visited, and a smaller stabiliser only increases the number of cases.
\item Replacing $z$ by $z+\ip wy$ adds $Bw$ to $c$, so $c$ may be taken supported on the radical. Translating $z$ changes $Q$ by $B$, so its first pair bit may be set to zero.
\item For the even half $\{\ip xy+\epsilon=1\}$, $x\ne0$, the Gram matrix on $(y,e)$ and the extra row from $z$ are
\[
\begin{pmatrix}\Theta_x+\epsilon B&Bx\\(Bx)^t&0\end{pmatrix},\qquad\bigl((Qx+\epsilon c)^t,\ \ip xc+\epsilon\bigr).
\]
The first moment of this half is nonzero exactly when $Bx\ne0$ or $\ip xc+\epsilon=1$. The rank conditions on even cuts are tested first without, and then with, the extra row.
\item For the odd half $\{z+\ip xy+\epsilon=1\}$ the centered covariance on the seven $y$-coordinates is $Q+\Theta_x+\epsilon B+(c+Bx)(c+Bx)^t$, which must have rank $6$ for all $x,\epsilon$.
\end{enumerate}
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$s$ & projected representatives & including $c$ & after the first cut test & final cases\\
\midrule
$2$ & $160$ & $5{,}120$ & $736$ & $0$\\
$4$ & $252$ & $2{,}016$ & $506$ & $4{,}352$\\
$6$ & $65$ & $130$ & $57$ & $32$\\
\bottomrule
\end{tabular}
\end{center}
For each of the $4{,}384$ final cases we verified an explicit representative with at most $22$ points by evaluating all $93$ required moments. This proves \cref{prop:even8six}. \qed

% ===========================================================================
\section{Deficient pairs}\label{app:pairs}

This appendix proves~\ref{in:pair}.

\begin{proposition}\label{prop:pairs}
Let $m$ be a centered odd full syndrome in ten variables with $\rk(B)\ge6$, such that $\rk(\Theta_x)\ge8$ for every $x\notin R$. Then there are $a,b\in V$ with
\[
B(a,b)=1,\qquad\rk(\Theta_a)=\rk(\Theta_b)=8,\qquad\Theta_ab+B(a+b)\ne0 .
\]
\end{proposition}

Call $x\in V$ \emph{singular} if $\Theta_x$ is singular. \Cref{app:reduce,app:det,app:rank6} show that two singular directions pair to one under $B$; such directions are nonradical, so their contractions have rank exactly $8$ (see below). \Cref{app:strengthen} then upgrades such a pair to one satisfying the last condition.

\subsection{Reduction}\label{app:reduce}
Toggle the origin. This gives an even full syndrome $m'$ with zero first moment and the same $B$ and $\Theta$ on $V$. Write $M'_f$ for its Gram matrices on the space $\mathcal A$ of affine functions. For linear $x$ the matrix $M'_x$ has the same rank as $\Theta_x$, since $e+x$ lies in its kernel, and all the $M'_f$ have even rank because $m'$ is even with zero first moment. In particular a singular $\Theta_x$ has rank at most $8$.

Suppose that no two singular directions pair to one. Then all singular directions, together with $R$, lie in a maximal totally isotropic subspace $J$ of $V$, of dimension $10-\rk(B)/2\le7$. We show that the following conditions hold.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3em]
\item\label{c:full} For $x\in V\setminus J$, $\rk(M'_x)=\rk(M'_{e+x})=10$.
\item\label{c:ker} For every nonconstant $b\in\langle e,J\rangle$, $\ker M'_b\subseteq\langle e,J\rangle$, and $\rk(M'_b)\ge4$.
\item\label{c:J} For $x\in J\setminus R$, $\rk(\Theta_x)\ge8$.
\end{enumerate}
\ref{c:J} is the hypothesis. For \ref{c:full}, $x\notin J$ is not singular, so $\rk(M'_x)=\rk(\Theta_x)=10$. If $M'_{e+x}$ had smaller rank, its kernel would have dimension at least three; it contains $x$, so it contains a linear $k$ independent of $x$, and
\[
0=M'_{e+x}(k,-)|_V=B(k,-)+\Theta(k,x,-)=\Theta(k,k+x,-).
\]
Then $k$ and $k+x$ are both singular, hence in $J$, forcing $x\in J$. For \ref{c:ker}, if $c\notin\langle e,J\rangle$ lay in $\ker M'_b$, then by symmetry $b\in\ker M'_c=\langle e+c\rangle$, which is impossible. Hence $\dim\ker M'_b\le\dim J+1\le8$, and the even rank of $M'_b$ is at least $11-8$, hence at least $4$.

We now show that \ref{c:full}--\ref{c:J} cannot hold. The three possible ranks of $B$ are treated in \cref{app:det} (ranks $10$ and $8$) and \cref{app:rank6} (rank $6$).

\subsection{Ranks ten and eight}\label{app:det}
Put $f(x)=\det\Theta_x$ on $V$. By~\ref{c:full}, this Boolean polynomial equals one outside $J$. Use a basis of $V$ consisting of symplectic pairs followed by the radical, with indices starting at zero and the even member of each pair in $J$, and write $\bar i=i\mathbin{\mathrm{xor}}1$ for the partner. Write $[U]f$ for the coefficient of $\prod_{i\in U}x_i$. Since $f+1$ is a function of the coordinates on $J$ times the product of $1+x_i$ over the odd paired indices, a coefficient of positive degree is unchanged on adjoining a missing odd paired index.

The coefficients are computed by expanding the determinant of a symmetric binary matrix by involutions, since other permutations cancel with their inverses: a fixed index contributes its diagonal entry, and a transposition a single entry of $\Theta$, a linear form. For a monomial of size $k$ at most $10-k$ transpositions are needed. We enumerated the matchings and labels covering each target monomial, substituted the entries with repeated indices from $B$, and cancelled equal symbolic terms modulo two. Let $N=\{0,\dots,9\}$ and $I=\{0,\dots,7\}$.

\emph{Rank ten.} The expansion gives $[N\setminus\{0\}]f=1$ and $[N\setminus\{0,1\}]f=0$, contradicting the rule above.

\emph{Rank eight.} Put $W=\langle e_0,\dots,e_7\rangle$, $p=e_8$, $q=e_9$ and $J_0=J\cap W$; here $e_i$ are basis vectors, not the constant $e$. Define $d\in W$ by $B(d,w)=\Theta(p,q,w)$. The expansion gives $[I\setminus\{i\}]f=\Theta(e_{\bar i},p,q)=d_i$. Also $[I]f=0$: on $W$ put $z_i=x_{\bar i}$ and $c_i=\Theta(p,q,e_{\bar i})$; the single pair $pq$ contributes $\sum c_i$; $pq$ with a second pair contributes $\sum_ic_i\sum_{j\ne i}\Theta(e_i,e_j,e_{\bar j})=\sum c_i$, since the complete sum cancels in partner pairs and the omitted term is one; and the pairs $pi$, $qj$ contribute $\operatorname{tr}(U)\operatorname{tr}(U')+\operatorname{tr}(UU')$ with $U_{ij}=\Theta(p,e_i,e_{\bar j})$ and $U'$ defined likewise with $q$, where the traces vanish by partner pairing and the terms of the product trace cancel under $(i,j)\mapsto(\bar j,\bar i)$. Hence $d\in J_0$. If $d\ne0$, take an adapted basis with $d=e_0$. For $1\le i<j\le7$ and $1\le k\le7$ the expansion gives
\[
[(I\cup\{8\})\setminus\{0,i,j\}]f=\Theta(e_{\bar i},e_{\bar j},p),\qquad[(I\cup\{8\})\setminus\{0,k\}]f=0 .
\]
Thus the displayed entry vanishes when $i$ or $j$ is odd, so on the hyperplane of $W$ perpendicular to $e_0$ the form $\Theta_p$ has entries only on the indices $3,5,7$. Its restriction to $\langle e_3,e_5,e_7\rangle$ has a nonzero radical vector $v$, which kills the whole hyperplane; adding a suitable multiple of $q$ to $v$ also kills the row of $e_1$ without changing its pairings on the hyperplane. This gives a kernel vector of $\Theta_p$ outside $J$, contradicting~\ref{c:ker}.

It remains to treat rank eight with $\Theta(p,q,-)=0$. Write $B'=B|_W$, $P=\Theta_p|_W$, $Q=\Theta_q|_W$ and $\mathcal R=\langle B',P,Q\rangle$. A nontrivial combination involving $P$ or $Q$ is the only possibly nonzero block of a radical contraction or its affine shift, so by~\ref{c:ker} it has rank at least $4$, and $\dim\mathcal R=3$.

Fix $x\in W\setminus J_0$. By~\ref{c:full} the eight matrices $M'_{x+\lambda p+\mu q+\nu e}$, $\lambda,\mu,\nu\in\F$, have rank $10$. For each of them $Z=\langle e,p,q\rangle$ is totally isotropic, with rows $B'x,Px,Qx$ on $W$; these are independent since the kernel line, spanned by $e+x+\lambda p+\mu q+\nu e$, is not in $Z$. Put
\[
H_x=\{y\in W:B'(x,y)=P(x,y)=Q(x,y)=0\},
\]
of dimension five and containing $x$. Then $Z^\perp=Z\oplus H_x$, and eliminating the three rows and three dual partners leaves a form of rank $4$ on $H_x$. These forms are alternating, since their diagonals are $B'(x,-)=0$ on $H_x$, and they kill $x$. We obtain an affine family of nonsingular alternating forms on the four-space $H_x/\langle x\rangle$ whose direction space consists of the restrictions of $\mathcal R$.

\emph{Four-dimensional observation.} Such a family has dimension at most two. For an alternating $4\times4$ matrix, nonsingularity means that its Pfaffian $q(u,v)=\ip uv$ equals one, where $u,v$ are the two triples of complementary entries. If $q$ is constant on an affine subspace, its direction space is isotropic for the polar form of $q$, hence of dimension at most three. If the dimension is three, the direction space is its own polar orthogonal; exactly one coset then has constant $q$, the others being balanced, and since $\sum_{u,v}(-1)^{\ip uv}=8$ the constant value on that coset is zero.

Hence some nonzero member of $\mathcal R$ vanishes on $H_x\times H_x$. If one of the seven nonzero members of $\mathcal R$ has rank $4$, the configuration is excluded in \cref{app:rank4radical}. Otherwise every nonzero member has rank at least $6$; the member vanishing on the five-space $H_x$ cannot be nonsingular, so it has rank $6$, and its two-dimensional radical $Y_R$ lies in $H_x$ by the dimension bound in its nonsingular quotient. In particular $Y_R\subseteq J_0$, because the rows $B'y,Py,Qy$ are independent for $y\notin J_0$. For each rank-six $R\in\mathcal R$ let
\[
X_R=\{x\in W:S(x,Y_R)=0\text{ for all }S\in\mathcal R\}.
\]
All $240$ points of $W\setminus J_0$ lie in the union of these at most six subspaces. Each $X_R$ has codimension at least two, as $B'$ is nonsingular. One of codimension at least three covers at most $32$ points; one of codimension two equals $Y_R^{\perp_{B'}}$, contains $J_0$, and covers $64-16=48$ points outside $J_0$. For such $R$, $Y_R$ is invariant under $(B')^{-1}P$ and $(B')^{-1}Q$, since $PY_R,QY_R\subseteq B'Y_R$. A collection of codimension-two cases whose planes $Y_R$ meet pairwise only in zero has at most two members: otherwise the first two planes decompose $J_0$ and the third projects onto both, and the operator $(B')^{-1}R_3$, which preserves the first two planes and vanishes on the third, would vanish on both, contradicting $\dim\ker R_3=2$. Every other codimension-two case has a plane meeting a selected plane in at least a line; then the two perpendicular spaces meet in dimension at least five and both contain $J_0$, so at least $16$ of its $48$ points were already counted. The union therefore covers at most $2\cdot48+4\cdot32=224<240$ points, a contradiction.

\subsubsection{A radical contraction of rank four}\label{app:rank4radical}
Keep the notation, so $\rk(B)=8$, $\Theta(p,q,-)=0$, and write $B$ for $B'$ and $J$ for the Lagrangian $J_0$ of the eight-space $W$. For every $x\notin J$ the rows $Bx,Px,Qx$ are independent, and on $H_x/\langle x\rangle$ with $H_x=\ker(Bx,Px,Qx)$ all forms $\Theta_x+sP+tQ+uB$ restrict to nonsingular alternating forms. Hence every nonzero member of $\mathcal R$ has kernel in $J$, and by the observation above some nonzero member vanishes on $H_x\times H_x$ for each $x\notin J$.

Suppose a member has rank $4$; after changing the radical lifts and adding constants, it is $P$, and $\ker P=J$. For $t\in\F$ let $Y_t=\{j\in J:(Q+tB)j=0\}$. For either $s$ the kernel of $Q+sP+tB$ is exactly $Y_t$, since it lies in $J$; the spaces $Y_0,Y_1$ meet trivially and have even dimension. If $P$ vanishes on $H_x\times H_x$, the projection of $H_x$ to $W/J$ has dimension at most two, as $P$ is nonsingular there, so $\dim(H_x\cap J)\ge3$ and $Qx|_J$ is proportional to $Bx|_J$. If instead a rank-six member vanishes there, its radical $Y_t$ lies in $H_x$, so $Bx$ annihilates $Y_t$, which happens for at most three of the fifteen nonzero classes $x+J$. A rank-eight member cannot vanish on a five-space.

If $Q|_{J\times J}\ne0$, at most one $Y_t$ is nonzero, of dimension two, as both lie in the radical of this restriction. In a class not covered by its perpendicular, $Qx|_J\in\langle Bx|_J\rangle$ must hold for every lift, which is impossible since varying the lift changes $Qx|_J$ within a space of dimension at least two. Thus $Q|_{J\times J}=0$, and $B^{-1}Q$ preserves $J$; let $F$ be its restriction. If $F$ is not scalar, each $Y_t=\ker(F+tI)$ has dimension at most two, the condition $Qx|_J\in\langle Bx|_J\rangle$ requires $Bx|_J$ to be an eigenvector of the dual of $F$, covering at most six classes, and the perpendiculars of the two-dimensional $Y_t$ cover at most six more, short of fifteen. So $F$ is scalar, and after adding $B$ to $Q$ if necessary, $\ker P=\ker Q=\ker(P+Q)=J$.

Choose a Lagrangian complement $U$ of $J$, identified with $J^*$ by $B$. On $U$ the forms $P,Q,P+Q$ are nonsingular alternating; let $D=P^{-1}Q$. For $0\ne u\in U$ the cyclic subspace of $u$ under $D$ is totally isotropic for $P$, since $D$ is self-adjoint for $P$ and all $PD^i$ are alternating. As $D$ and $D+I$ are invertible, it is a plane $L=\langle u,Du\rangle$ with $D^2u=Du+u$, and the five such planes partition $U\setminus\{0\}$.

Write $x=u+j$ with $0\ne u\in U$, $j\in J$, and $v=Du$. The projection of $H_x$ to $U$ is $L$, the common kernel of $Pu,Qu$, and $H_x\cap J=J_u=\ker(u:J\to\F)$, a three-space in $H_x/\langle x\rangle$ on which $\Theta_x$ must have rank two. In fact $\Theta|_J=0$: otherwise this alternating three-form on a four-space has a radical line, and choosing $u$ nonzero on it makes the restriction to $J_u$ a volume form, so that varying $j\in J_u$ gives all alternating forms on $J_u$, contradicting rank two. Put $L_u=\Theta_u|_J$ and let $k_u$ be the radical vector of $L_u|_{J_u}$. Take $\ell\in J$ with $u(\ell)=1$, $v(\ell)=0$. A vector completing $J_u$ in $H_x/\langle x\rangle$ is represented by $v+v(j)\ell$, and its pairing with $k_u$ must be one for both $\Theta_x$ and $\Theta_x+B$, so $v(k_u)=0$ and $k_u$ lies in the plane $I=\ker u\cap\ker v$ of $J$. Comparing with $j=0$ gives $L_v(k_u,j)=v(j)L_u(k_u,\ell)$ for $j\in J$; in particular $k_v=k_u$, and the three nonzero vectors of $L$ share their radical vector. For each $0\ne u\in L$ choose $j_u\in J$ with $u(j_u)=0$ and $(Du)(j_u)=1$. Then $L_u$ vanishes on $I\times I$, and $\lambda_u(a)=L_u(a,j_u)$ is a nonzero functional on $I$ with kernel $\langle k_u\rangle$, the same for the three nonzero $u$ of the plane.

These linear conditions, $L_u|_{I\times I}=0$ and equality of the three functionals on each plane, have rank $16$ on the $24$ coefficients of $u\mapsto L_u$; this is a single binary row reduction. Hence all solutions are $L_u=u\wedge z+(Du)\wedge t$ with $z,t\in U$: this family satisfies the conditions and has dimension eight, as a zero member forces $t|_I=0$ for every plane, hence $t=0$, and then $z=0$. But every $t$ lies in at least one of the five planes, where $\lambda_u=t|_I$ must then vanish, contradicting $\lambda_u\ne0$.

\subsection{Rank six}\label{app:rank6}
Now $V=W\oplus R$ with $W$ symplectic of dimension six and $R$ of dimension four, and $J=J_0\oplus R$ with $J_0$ Lagrangian in $W$. Two facts drive the argument. First, by~\ref{c:ker}, kernels of contractions by directions in $J$ stay in $J$. Second, for $w\notin J_0$ and $r\in R$, both $\Theta_{w+r}$ and $\Theta_{w+r}+B$ induce nonsingular alternating forms on $(w+r)^{\perp_B}/\langle w+r\rangle$, by~\ref{c:full}: split off the characteristic direction and a partner for the first form, or the constant and a partner in $\mathcal A$ for the shifted one. The cases are as follows.
\begin{itemize}[leftmargin=2em]
\item $\Theta$ nonzero on $R^3$: \cref{app:H}.
\item $\Theta(R,R,V)=0$: \cref{app:I}.
\item $\Theta$ zero on $R^3$ with nonzero mixed terms: classify $X:\bigwedge^2R\to W$ (\cref{app:J}); $85$ of the $91$ classes are treated in \cref{app:K}, where all but class $0$ are excluded, five further classes in \cref{app:L}, the zero map (class $12$) falls under \cref{app:I}, and class $0$ is excluded in \cref{app:M}.
\end{itemize}
In \cref{app:H,app:I} we write $U$ for the symplectic six-space and $J$ for its Lagrangian.

\subsubsection{Nonzero cubic on the radical}\label{app:H}
Let $V=U\oplus R$, where $B$ is symplectic on $U$ with radical $R$, and $J\subseteq U$ Lagrangian, and suppose $\Theta|_R\ne0$. Write $R=\langle d\rangle\oplus E$, where $d$ spans the radical of this alternating three-form and its restriction to $E$ is a volume form $\det$. Adjust the lifts of $U$ by vectors of $E$ so that $\Theta(E,E,U)=0$; this is possible because contraction into $\det$ identifies $E$ with $\bigwedge^2E^*$. Define $c:E\to U$ and $A_a:U\to U$ by
\[
B(c_p,w)=\Theta(d,p,w),\qquad B(A_aw,v)=\Theta(a,w,v)\qquad(p\in E,\ a\in R,\ w,v\in U).
\]
Each $BA_a$ is alternating. Put $C=c(E)$ and $m_0=\dim C$.

For $y=w+td+p$ with $w\notin J$, let $h(q)=B(c_q,w)$ on $E$. The alternating form $F_y=\Theta_y|_R$ has $F_y(d,q)=h(q)$ and $F_y(q,q')=\det(p,q,q')$. On $\ker B_y/\langle y\rangle\cong R\oplus K_w$ with $K_w=(w^{\perp_B}\cap U)/\langle w\rangle$, both $\Theta_y$ and $\Theta_y+B$ induce nonsingular alternating forms. Hence the rows of $\ker F_y$ on $K_w$, identified with vectors by its symplectic form, are independent, and if $\rk(F_y)=2$ they are also symplectically orthogonal: after eliminating the nonsingular plane in $R$ and pairing the two radical rows with partners, a nonsingular alternating form remains on their common kernel in $K_w$, a plane, and it stays nonsingular after adding the restriction of $B$, which therefore vanishes; so the span of the two rows is Lagrangian. For $0\ne p\in\ker h$ we claim
\begin{equation}\label{eq:H1}
B(A_pw+tc_p,A_dw+c_p)=0 .
\end{equation}
If $h=0$ the radical of $F_y$ is spanned by $p,d$, giving~\eqref{eq:H1}. If $h\ne0$, choose $q$ with $\det(p,q,-)=h$; the radical is spanned by $p,d+q$, and subtracting the orthogonality identity at $y=w+td$, where the radical is spanned by $p,q$, gives~\eqref{eq:H1}, because $\Theta(E,E,U)=0$.

Varying $t$ in~\eqref{eq:H1} gives $B(c_p,A_dw)=0$ for every $w\in c_p^\perp\setminus J$; these span $c_p^\perp$, so $A_dc_p\in\langle c_p\rangle$. Likewise, for $k\in\ker c$, summing~\eqref{eq:H1} at $p$, $p+k$ and $k$ gives $A_kc_p\in\langle c_p\rangle$. Thus $A_d$ and all $A_k$ preserve $C$ and act on it by scalars. If $\ker c\ne0$, then $C\subseteq J$: otherwise, for $w\in C\setminus J$ and $0\ne k\in\ker c$, the vector $k$ lies in $\ker F_w$ while its row $A_kw$ vanishes modulo $w$. For $w\in C^\perp\setminus J$ we have $h=0$; at $y=w$ the four rows $A_aw$ for a basis of $R$ are independent in $K_w$, and at $y=w+p$ the row of $d$ gives
\begin{equation}\label{eq:H2}
A_dw\notin C+\langle w\rangle .
\end{equation}
\begin{itemize}[leftmargin=2em]
\item If $m_0=0$, \eqref{eq:H1} makes $A_dw$ orthogonal to all four rows, which is impossible.
\item If $m_0=1$, write $C=\langle c_*\rangle$ and take $w\in C^\perp\setminus J$. The rows $A_dw$ and $A_kw$ for a basis of $\ker c$ lie in $c_*^\perp$ in $K_w$ and span it, and by~\eqref{eq:H1} $A_dw$ spans its radical $\langle c_*\rangle$, contrary to~\eqref{eq:H2}.
\item If $m_0=2$, then $C\subseteq J$, and the operator induced by $A_d$ on $C^\perp/C$ is scalar, being self-adjoint with alternating associated form on a symplectic plane; this contradicts~\eqref{eq:H2}.
\item If $m_0=3$ and $C$ is not isotropic, the same argument applies to the symplectic plane $C^\perp/(C\cap C^\perp)$; some $w\in C^\perp\setminus J$ exists because $C^\perp$ is not isotropic.
\item If $m_0=3$ and $C$ is isotropic, then $C=C^\perp$, and~\eqref{eq:H2} forces $C=J$.
\end{itemize}

It remains to treat $c:E\xrightarrow{\ \sim\ }J$. Replacing $d$ by $d+e$ adds the identity to $A_d$, leaves $\Theta(R,R,V)$ unchanged and only interchanges the two permitted contractions for some lifts, so we may assume $A_d|_C=0$. Then $A_dw=c_s$ for some $s\in P=\ker h$, with $s$ depending linearly on $h$ through an alternating map $E^*\to E$. For $w\notin J$ we have $h\ne0$, and in $K_w$ the plane $c(P)$ is Lagrangian. Write $X_p=A_pw$ modulo $w$ for $p\in P$. The rows $X_p+tc_p$ for a basis of $P$ span a Lagrangian for both $t$, from the radical of $F_{w+td}$. Hence $H(p,q)=B(X_p,c_q)$ is symmetric on $P$, and~\eqref{eq:H1} says $H(p,p)=H(p,s)$.

$H$ is nonsingular. If it had rank one with radical spanned by $r$, then $X_r\in c(P)$ would be orthogonal to all $X_q$, so $X_r\in\langle c_r\rangle$, impossible since $X_r+tc_r\ne0$ for both $t$. If $H=0$, choose $r\ne0$ with $s\in\langle r\rangle$ and $q\in P$ independent of $r$; then $X_r\in c(P)\setminus\langle c_r\rangle$, and at $y=w+td+q$ the vector $d+r$ lies in $\ker F_y$ with row $c_s+c_q+X_r+tc_r$, which vanishes for one $t$.

If $h\mapsto s$ is nonzero, it has rank two. Choose $p$ outside its image; for the three nonzero $h$ annihilating $p$ we have $s\ne0$, since the kernel of this map annihilates its image. In a nonsingular symmetric plane with nonzero characteristic vector $s$ the only isotropic line is $\langle s\rangle$, so $B(A_pw,c_p)=H(p,p)=1$ for every such $h$ and every lift $w$, contradicting linearity after adding lifts of two distinct such $h$.

Finally let $s=0$ identically, so $A_d=0$, and $H$ is the nonsingular alternating form on $P$. For fixed $h\ne0$ it is unchanged when $w$ varies in $C$, so $B(A_pc_u,c_q)=0$ for $u\in E$ and $p,q\in P$; since every pair lies in such a plane, $\Theta(E,C,C)=0$. Choose a basis $p,q$ of $P$ and $r\in E$ with $h(r)=1$, and realise $K_w$ as the symplectic complement of $\langle w,c_r\rangle$ in $U$, so that $c_p,c_q\in K_w$; identify $K_w$ with its dual by $B$. At $y=w+td+r$ the form $F_y$ is nonsingular with hyperbolic pairs $(d,r)$ and $(p,q)$, and the row of $d$ on $K_w$ vanishes because $A_d=0$ and $c_r\perp K_w$. Eliminating the two pairs leaves
\[
G_t=(\Theta_w+\Theta_r)|_{K_w}+(X_p+tc_p)\wedge(X_q+tc_q),
\]
and both $G_t$ and $G_t+B|_{K_w}$ must be nonsingular. The Lagrangian bases $X_p,X_q$ and $c_q,c_p$ are dual since $H$ is nonsingular alternating, so $G_1+G_0=B|_{K_w}+c_p\wedge c_q$. Hence $G_0$ and $G_0+c_p\wedge c_q$ are both nonsingular; in dimension four their Pfaffians differ by $G_0(c_p,c_q)$, so $G_0(c_p,c_q)=0$. Since $\Theta_r(c_p,c_q)=0$ and $(X_p\wedge X_q)(c_p,c_q)=1$, we obtain $\Theta(w,c_p,c_q)=1$ for all seven nonzero $h$. Choosing $w$ as a linear lift of $h$, and noting that $p\wedge q$ depends linearly on $h$ via $\det(p,q,-)=h$, the left side is a polynomial of degree at most two in $h$ vanishing at zero, while the indicator of the nonzero vectors of a three-space has degree three.

\subsubsection{Vanishing double-radical contractions}\label{app:I}
Let $V=U\oplus R$ as before, with $J\subseteq U$ Lagrangian, and suppose $\Theta(R,R,V)=0$ and that $\Theta_w$ is nonsingular for all $w\in U\setminus J$. Consider the space of alternating forms on $U$
\[
\mathcal F=\langle B|_U,\ \Theta_a|_U:a\in R\rangle .
\]
For $w\notin J$ the rows of $\Theta_w$ indexed by $w$ and a basis of $R$ are independent and vanish on $R$, and their restrictions to $U$ are $B(w,-)$ and $\Theta_a(w,-)$. Hence $\dim\mathcal F=5$, and $F\mapsto F(w,-)$ is an isomorphism onto the five-dimensional annihilator of $w$. Every nonzero singular $F\in\mathcal F$ has radical in $J$, hence a plane by even nullity, and vanishes on $J\times J$. Let $\mathcal F_0=\{F\in\mathcal F:F|_{J\times J}=0\}$, and write $F\in\mathcal F_0$ as $\left(\begin{smallmatrix}0&X\\X^t&Y\end{smallmatrix}\right)$ relative to $J$ and a complement. For nonzero $F$ the kernel of $X^t$ on $J$ is the full radical, so $F\mapsto X$ is injective and every nonzero $X$ has rank one or three.

\emph{A matrix bound.} Such a space of $3\times3$ matrices has dimension at most three. The matrices of rank at most one form a subspace $N$, since rank two is excluded. If $N=0$, evaluation at a nonzero vector is injective. Otherwise the rank-one matrices share a column line or a row line, since two with independent columns and independent rows would sum to rank two. Transposing if necessary, $N=\{ua^t:a\in S\}$ for fixed $u\ne0$ and a subspace $S$. For invertible $X$ all $X+ua^t$, $a\in S$, are invertible, so $X^{-1}u$ is annihilated by $S$. For representatives of the nonzero cosets modulo $N$ the vectors $X^{-1}u$ are distinct, since equality for $X,Z$ would make $X+Z$ singular, hence in $N$. With $m_1=\dim\mathcal F_0$ this gives $2^{m_1-\dim S}-1\le2^{3-\dim S}-1$, so $m_1\le3$.

\emph{Contradiction.} Identify $N$ with its preimage in $\mathcal F_0$; it is the singular locus of $\mathcal F$, including zero. The Pfaffian on alternating $6\times6$ forms has degree at most three and is the indicator of the nonsingular forms, so on $\mathcal F$ it is the indicator of the complement of $N$, a Boolean function of degree $\operatorname{codim}_{\mathcal F}N$. Thus $\dim N\ge2$. Two independent singular forms in $N$ have radical planes in $J$ meeting in a nonzero $j$. The map $F\mapsto F(j,-)$ on $\mathcal F$ has rank at most three, so the common annihilator $\{v\in U:F(j,v)=0\ \forall F\in\mathcal F\}$ has dimension at least three. It lies in $J$, since for $v\notin J$ the evaluations $F(v,-)$ span the annihilator of $v$, and $j$ is independent of $v$. So it equals $J$, every restriction $F|_{J\times J}$ kills $j$ and lies in the one-dimensional space of alternating forms on $J/\langle j\rangle$, and $\dim\mathcal F_0\ge4$, contradicting the matrix bound.

\subsubsection{The map on the exterior square}\label{app:J}
In the remaining case $\Theta$ vanishes on $R^3$ and $X:D=\bigwedge^2R\to W$, $B(X(p,q),w)=\Theta(p,q,w)$, is nonzero. We classify $X$ under $\mathrm{GL}(R)\times\mathrm{Sp}(W)$. Put $C=X^*B$, an alternating form on $D$, and $K=\ker X$. Then $K\subseteq\operatorname{rad}C$ and $2\dim K\ge\dim\operatorname{rad}C$: split off a nonsingular summand of $C$; its image is nonsingular, and the remaining image is isotropic in a symplectic space of dimension $\dim\operatorname{rad}C$. Conversely any such pair $(C,K)$ is realised. Two maps with the same $(C,K)$ differ by an element of $\mathrm{Sp}(W)$, by Witt's extension theorem, so it suffices to classify the pairs $(C,K)$ under $\mathrm{GL}(R)$. An exhaustive computation runs over the $2^{15}$ forms $C$ and the subspaces $K$ of their radicals satisfying the dimension bound, $122{,}111$ pairs in all, and reduces them under generators of $\mathrm{GL}(R)$ acting on $D$, obtaining $91$ orbits; it constructs a representative map for each and checks its form and kernel. We number the classes $0,\dots,90$ in the order produced by the enumeration; the classes treated individually below are described explicitly where they occur.

\subsubsection{Linear conditions}\label{app:K}
Assume $\Theta|_{R^3}=0$ and define the self-adjoint operators $P_p$ on $W$ by $B(P_pu,v)=\Theta(p,u,v)$, $p\in R$; the forms $B(P_p\cdot,\cdot)$ are alternating, giving $60$ unknown bits.

\emph{Local restrictions.} For $0\ne p\in R$ put $L_p=X(p,R)^{\perp_B}$ and $k=\dim L_p$. For $\epsilon\in\F$, splitting the $6-k$ independent rows from $R$ against partners in $W$ gives
\[
\rk(M'_{p+\epsilon e})=2(6-k)+\rk\bigl((P_p+\epsilon B)|_{L_p}\bigr).
\]
The radical of the restricted form is the projection to $W$ of the full radical, since the row on $W$ of a vector in that restricted radical lies in $BX(p,R)$ and can be cancelled by a vector of $R$. By~\ref{c:ker} this restricted radical lies in $J_0$. For $k<6$ one lists all alternating forms on $L_p$ for which both radical containments hold and both total ranks are at least four; choosing one restriction from each list fixes linear equations on the unknowns.

\emph{Conditions outside $J_0$.} Fix $y\in W\setminus J_0$ and let $r$ range over $R$. Choose a symplectic four-space $U'$ complementary to $\langle y\rangle$ in $y^{\perp_B}$. Eliminating $e$ and a partner in the Gram form on $\mathcal A$ and deleting the known kernel line shows that the restrictions of $\Theta_{y+r}$ and $\Theta_{y+r}+B$ to $R\oplus U'$ are both nonsingular alternating. Their common block on $R$ is $E(p,q)=B(y,X(p,q))$. If $E$ has rank two, let $p,q$ span its radical. After splitting off a nonsingular plane of $E$, the two surviving rows on $U'$ are represented by the classes of $P_py+X(p,r)$ and $P_qy+X(q,r)$ in $y^{\perp_B}/\langle y\rangle$; they must be independent and pair to zero. Polarising in $r$ gives $B(X(p,s),X(q,t))+B(X(p,t),X(q,s))=0$ for basis vectors $s,t$ of $R$, and comparing $r$ with $0$ gives the linear conditions
\[
P_p(y,X(q,r))+P_q(y,X(p,r))=B(X(p,r),X(q,r)).
\]
If $E$ has rank four, take a symplectic basis $(a_i,c_i)$ of $U'$ and define $d_z(r)\in R$ by $E(d_z(r),q)=B(z,X(r,q))$. After eliminating $E$, the remaining forms $G_r$ and $G_r+B$ on $U'$ are nonsingular, so $\sum_iG_r(a_i,c_i)=1$; comparing each basis vector $r$ with $r=0$ gives the linear condition
\[
\sum_i\bigl(P_r(a_i,c_i)+P_{d_{a_i}(r)}(c_i,y)+P_{d_{c_i}(r)}(a_i,y)+B(c_i,X(r,d_{a_i}(r)))\bigr)=0 .
\]

\emph{Finite result.} An exhaustive computation runs over the $135$ Lagrangians $J_0$ and, for each of the $85$ classes other than $1,6,10,12,20,22$, imposes the linear conditions from all $y\notin J_0$, then branches on the local restriction lists, pruning by binary elimination. The only survivors are the classes $0$ and $2$, both with $J_0=\langle1,4,16\rangle$ (vector masks in a basis of consecutive symplectic pairs); for class $2$ there are none if total rank at least six is required. Class $0$ is treated in \cref{app:M}.

\emph{Class $2$.} Its columns are $(0,0,1,1,4,16)$ on the basis $01,02,12,03,13,23$ of $D$. Some $p+\epsilon e$ must have total rank four. The restricted radical has dimension $8-k$, at most three as it lies in $J_0$, so $k\ge5$ and $\dim X(p,R)\le1$; only $p=1$ qualifies, with $X(p,R)=\langle1\rangle$, $k=5$, and restricted radical $J_0$. Take $y=8$. Then $E$ has rank two with radical spanned by $p=1$, $q=4$, and $X(q,R)=J_0\cap y^\perp=\langle1,16\rangle$. Put $v=(P_p+\epsilon I)y$. As $y\in L_p$ and $J_0$ is the restricted radical, $v\in J_0^\perp=J_0$; also $v\in y^\perp$, and $v\notin X(p,R)$ by independence of the rows for all shifts. So $\langle v,X(p,R)\rangle=J_0\cap y^\perp$. Orthogonality of the shifted rows gives $B(v+X(p,r),P_qy)=0$ for all $r$, so $P_qy\in J_0+\langle y\rangle$, hence $P_qy\in X(q,R)+\langle y\rangle$, and a shift makes the row of $q$ vanish modulo $y$, which is impossible.

\subsubsection{Maps with a common radical}\label{app:L}
This treats classes $1,20,6,22,10$. Write $L=\im X$, $H=L^{\perp_B}$ and $N=\{p\in R:X(p,R)=0\}$; here $\dim L=3,3,2,2,1$ and $\dim N=1$, except $\dim N=2$ for class $10$. For $w\notin J_0$ and $r\in R$ the map $p\mapsto P_pw+X(p,r)$ modulo $\langle w\rangle$, from $\ker E(w)$ to $w^\perp/\langle w\rangle$, is injective, with isotropic image if $\dim\ker E(w)=2$, where $E(w)(p,q)=B(w,X(p,q))$. In particular, for $0\ne p\in N$ the kernels of $P_p$ and $P_p+I$ lie in $J_0$; they meet only in zero and have even dimension, so at most one is a plane and the other is zero.

\emph{Image of dimension one.} Write $L=\langle c\rangle$, choose a basis $p,q$ of $N$ and extend by $s,t$ with $X(s,t)=c$. For $w\in H\setminus J_0$, $E(w)=0$, so $P_pw$, $P_qw$, $P_sw+uc$, $P_tw+vc$ form a basis modulo $w$ for all $u,v\in\F$. Hence $c=(P_a+bI)w$ for some $(a,b)\in N\times\F\setminus\{(0,0)\}$. Of these seven operators at most three have a two-dimensional kernel and the others are invertible, permitting at most $3\cdot4+4=16$ vectors $w$, whereas $|H\setminus J_0|\ge24$.

\emph{Image of dimension three or two.} Let $N=\langle p\rangle$. For $w\notin H\cup J_0$ the nonzero form $E(w)$ descends to $R/N$, so its kernel is $\langle p,q\rangle$ with $q\notin N$, and $X(q,R)=L\cap w^\perp$. Isotropy for all shifts gives $P_pw\perp X(q,R)$, so $P_pw\in H+\langle w\rangle$, and outside $H\cup J_0$ either $P_pw$ or $(P_p+I)w$ lies in $H$. For $\dim L=3$ the two preimages have at most $8+4\cdot8=40$ elements, whereas $64-|H|-|J_0|=48$. For $\dim L=2$, set $P=P_p$ or $P_p+I$ with $P+I$ invertible, and $U_1=P^{-1}H$, $V_1=(P+I)^{-1}H$; then $|H|=|V_1|=16$ and the pairwise intersections of $U_1,V_1,H$ coincide since $Pw+(P+I)w=w$. In both cases $|U_1|\le16$ and $|U_1|=32$ the union has at most $48$ elements and, with $J_0$, does not cover $W$. Hence $PW\subseteq H$, so $PW=H$, $\ker P=L\subseteq J_0$ and $L$ is isotropic. The operator induced by $P$ on the symplectic plane $H/L$ is scalar, and not the identity, so $PH\subseteq L$. Choose $a\in H\setminus J_0$ and $w$ with $Pw=a$; then $w\notin H$, and for $z\in w+H$ the kernel of $E(z)$ is $\langle p,q\rangle$. With $C(b,c)=B(P_qb,c)$, isotropy at shift zero gives $C(Pz,z)=0$; taking $z=w$ and $z=w+l$, $l\in L$, gives $C(a,w)=0$ and $C(a,L)=0$, so $P_qa\in\langle a,L,w\rangle^\perp=\langle a,Pa\rangle$. At $a$ we have $E(a)=0$, yet $P_qa$ and $P_pa$ are dependent modulo $a$, contradicting injectivity.

\subsubsection{Class zero}\label{app:M}
Write $R=U\oplus\langle d\rangle$ and let $L$ be a Lagrangian of $W$ such that $X(d,\widehat u)=u$ identifies $U$ with $L$ ($\widehat u\in U$ denoting the copy of $u\in L$) and $X(U,U)=0$. We use~\ref{c:J} for $z\in J\setminus R$, nonsingularity of $\Theta_{w+r}$ for $w\notin J_0$, and the injectivity and isotropy of $p\mapsto P_pw+X(p,r)$ modulo $\langle w\rangle$ on $\ker E(w)$, as in \cref{app:L}.

\emph{The restrictions on $L$.} For $w\in W$ let $y=B(w,-)|_L\in L^*$; the fibres of $w\mapsto y$ are cosets of $L$. If $y\ne0$, put $K=\ker y$, so $\ker E(w)=\widehat K$. For $w\notin J_0$ and $u,v\in K$, comparing isotropy at the shifts $0$ and $d$ gives
\begin{equation}\label{eq:M1}
B(P_{\widehat u}w,v)=B(P_{\widehat v}w,u).
\end{equation}
At most one nonzero fibre has four of its eight elements in $J_0$, and an affine function on a fibre vanishing at more than four points vanishes identically, so~\eqref{eq:M1} holds on at least six of the seven nonzero fibres. Varying $w$ by $l\in L$ gives $\Theta(\widehat u,l,v)=\Theta(\widehat v,l,u)$ for basis pairs of at least six of the seven planes of $L$, hence for all triples. So $\Theta(\widehat u,l,v)$ is either zero or the volume form $\omega(u,l,v)$. In the volume case, for $w$ in a nonzero fibre outside $J_0$, the symmetric form $\pi(u,v)=B(P_{\widehat u}w,v)$ on $K$ cannot have rank one, by injectivity. Points of a fibre outside $J_0$ differing by $l$ with $y(l)=1$ give matrices of $\pi$ differing by the nonsingular alternating plane form, so both have zero diagonal; therefore $P_{\widehat u}u\in L$ is annihilated by all but at most one $y$ with $y(u)=0$, and
\begin{equation}\label{eq:M2}
P_{\widehat u}u\in\langle u\rangle .
\end{equation}
For $u\in L\setminus J_0$ this contradicts injectivity at $w=u$, $r=0$, so $J_0=L$. In the zero case every $P_{\widehat u}$ preserves $L$, and for $w\in L\setminus J_0$ the three-space $U$ would inject into $L/\langle w\rangle$; again $J_0=L$.

\emph{The volume case.} Replacing $d$ by $d+\widehat u$ we may assume $\Theta(d,L,L)=0$. Fix $0\ne l\in L$ and let $z=l+\widehat a$, $a\in L$. On $J$ the radical of $\Theta_z|_J$ is $\langle d,\widehat l,z\rangle$, and the rows on $W/L$, identified with vectors of $L$ by $B$, are $a+P_dl$, $P_{\widehat l}l$ and $l$, with $P_dl\in L$ and $P_{\widehat l}l\in\langle l\rangle$ by~\eqref{eq:M2}. The row rank must be odd, since the kernel of $\Theta_z$ lies in $J$ and has even dimension, so it is one, which would put $a+P_dl$ in $\langle l\rangle$ for every $a\in L$.

\emph{The zero case.} Put $A_u=P_{\widehat u}|_L$. The three-form $\tau=\Theta|_{J^3}$ descends to $L+\langle d\rangle$. For $l\ne0$ and $\epsilon\in\F$, $\tau_{l+\epsilon d}\ne0$, since otherwise $J$ would be totally isotropic for $\Theta_{l+\epsilon d}$, giving a kernel of dimension at least four, against~\ref{c:J}. So the radical of $\tau$ is $\langle d\rangle$, $\Theta(d,L,L)=0$, $\Theta|_{L^3}=\omega$, and all $P_p$ preserve $L$. For $z=l+\widehat a+\epsilon d$ the radical of $\Theta_z|_J$ is $\langle U,d,z\rangle$, of dimension five, with rows $A_pl+\epsilon p$ ($p\in L$), $P_dl+a$ and $l$ on $W/L$. They span $L$ since $\dim\ker\Theta_z\le2$, so $p\mapsto A_pl+\epsilon p$ is onto modulo $l$. Consequently, for $0\ne y\in L^*$ the form $(u,v)\mapsto y(A_uv)$ on $K=\ker y$ is nonsingular, and symmetric by~\eqref{eq:M1}. With $u,v$ a basis of $K$, $w=s+l$ where $B(s,-)|_L=y$, isotropy gives $B(P_{\widehat u}w,P_{\widehat v}w)=0$, whose linear coefficient in $l$ yields
\begin{equation}\label{eq:M3}
y\bigl((A_uA_v+A_vA_u)l\bigr)=0\qquad(l\in L).
\end{equation}
Full rank gives one more condition. Set $h=P_{\widehat u}w$, $k=P_{\widehat v}w$ and choose $q\in L$ with $y(q)=1$. Eliminating the nonsingular pair $d,\widehat q$ of $\Theta_w$ on $R$ and then the two cross rows of $\widehat K$ leaves the four-space $\langle h,k\rangle^\perp$, which contains $w,h,k$, so full rank forces
\[
\Theta(w,h,k)+B(P_dw,h)B(P_{\widehat q}w,k)+B(P_dw,k)B(P_{\widehat q}w,h)=1 .
\]
All factors in the products have degree at most one in $l$, so summing over the eight $l\in L$ leaves
\begin{equation}\label{eq:M4}
\sum_{l\in L}\omega(l,A_ul,A_vl)=0 .
\end{equation}
One may assume $A_uv=A_vu$: by~\eqref{eq:M1} the alternating map $A_uv+A_vu$ lies in $\langle u,v\rangle$, so equals $\lambda(u)v+\lambda(v)u$ for a linear functional $\lambda$, and replacing $A_u$ by $A_u+\lambda(u)I$ (adding $\lambda(u)e$ to $\widehat u$) preserves the three conditions. An exhaustive computation runs over all $2^{18}$ symmetric bilinear products $L\times L\to L$: the seven nonsingularity conditions leave $2{,}048$, \eqref{eq:M3} leaves $336$, and~\eqref{eq:M4} leaves none.

This completes the proof that two singular directions pair to one under $B$.

\subsection{Strengthening the pair condition}\label{app:strengthen}
Assume that every nonradical $\Theta_x$ has rank at least $8$, so that the pair just found has $\rk(\Theta_a)=\rk(\Theta_b)=8$ and $B(a,b)=1$. We show that such a pair can be chosen with $\Theta(a,b,-)\ne B(a+b,-)$, which is the last condition of \cref{prop:pairs}. Suppose every such pair satisfies equality. Fix one, put $c=a+b$, $U=\langle a,b\rangle^{\perp_B}$, and write $B$ also for $B|_U$, $X=\Theta_a|_U$, $Y=\Theta_b|_U$. Since $\Theta(a,b,U)=0$, the forms $\Theta_a,\Theta_b$ are block diagonal on $\langle a,b\rangle\oplus U$ with invertible first blocks, so $X,Y$ are alternating of rank $6$.

For $x\in U$ put $F_a(x)=\det\Theta_{a+x}$, and similarly $F_b,F_c$. Eliminating $a,b$, whose blocks are $\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$, $\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$ and $I_2$ with common cross rows $Xx,Yx$, gives the Schur complements
\[
\begin{aligned}
S_a(x)&=\Theta_x|_U+X+(Xx)(Xx)^t+Xx\wedge Yx,\\
S_b(x)&=\Theta_x|_U+Y+(Yx)(Yx)^t+Xx\wedge Yx,\\
S_c(x)&=\Theta_x|_U+X+Y+(Xx)(Xx)^t+(Yx)(Yx)^t .
\end{aligned}
\]
The diagonal of $S_a(x)$ is $S_a(x)x=(B+X)x$, so every $x\in\ker(B+X)$ gives $F_a(x)=0$. Conversely, if $F_a(x)=0$ then $a+x$ pairs to one with $b$ and has rank $8$, and equality for this pair gives $Yx=Bx$. Interchanging $a,b$,
\[
\ker(B+X)=\ker(B+Y)=K,\qquad F_a(x)=F_b(x)=[x\notin K].
\]
For $x\in K$ the pair $a+x,b+x$ also pairs to one with both ranks $8$, and equality for it gives $(X+Y+B)x=0$, so $Bx=Xx=Yx=0$. Thus $K=\ker B\cap\ker X\cap\ker Y$ has dimension at most two. If $F_c(x)=0$, then $c+x$ pairs to one with $a$ and $b$, and equality twice gives $Xx=Yx=Bx$; so $F_c(x)=1$ outside $K$ as well.

\emph{$B$ nonsingular on $U$.} Choose symplectic pairs numbered $0,\dots,7$ on $U$, followed by $a,b$ numbered $8,9$. For $i\ne j$ in $I=\{0,\dots,7\}$ put $D=I\setminus\{i,j\}$. The coefficient of the monomial with support $D$ in $F_a+F_b$ is $X_{\bar i\bar j}+Y_{\bar i\bar j}$. In the full determinant $f(v)=\det\Theta_v$ this is the sum of the coefficients with supports $D\cup\{8\}$ and $D\cup\{9\}$, after removing all monomials containing an entry $\Theta_{i89}$, $i<8$, which vanish; we verified these $28$ identities by the symbolic expansion of \cref{app:det}. Since $F_a=F_b$, this gives $X=Y$, contradicting $\rk(\Theta_c)=2+\rk(X+Y)\ge8$.

\emph{$B$ of rank four or six on $U$.} The coefficient of the product of the eight coordinates of $U$ in $F_a$ vanishes. In the binary determinant only involutions contribute, each fixed index and each transposition contributing at most one variable, so degree eight needs at least six variable diagonal entries. In a basis with $\rk(B|_U)$ paired coordinates and the others radical, four or six are available. In the case of six all must be used, leaving $a,b$ and two radical indices $p,q$, and both remaining factors must be transpositions labelled by $p,q$; the matching $(ab)(pq)$ does not contribute since $\Theta(a,b,U)=0$, and the other two each contribute $X(p,q)Y(p,q)$ and cancel. As $F_a=[x\notin K]$, it follows that $K\ne0$. For $0\ne p\in K$ the restriction $\Theta_p|_U$ has kernel in $K$: $\Theta_p$ kills $a,b$, and any $x\in\ker(\Theta_p|_U)$ makes $\Theta_{a+x}$ kill $p$, so $x\in K$. By even nullity, $\dim K=2$ and $\ker(\Theta_p|_U)=K$ for $0\ne p\in K$.

Write $K=\langle p,q\rangle$ and choose a complement $W$ of $K$ in $U$. On $W$ the forms $P=\Theta_p|_W$, $Q=\Theta_q|_W$ and $P+Q$ are nonsingular alternating, and $B,X,Y$ kill $K$. Fix $0\ne w\in W$. For each of $(S,Z)=(S_a,B+X)$, $(S_b,B+Y)$, $(S_c,B+X+Y)$, the four matrices $S(w+sp+tq)$, $s,t\in\F$, are nonsingular, with independent rows $Pw,Qw,Zw$ at $p,q,w$. The span of $p,q,w$ is totally isotropic, and the quotient of its orthogonal complement by it is $H_Z/\langle w\rangle$ with $H_Z=\ker(Pw,Qw,Zw)\subseteq W$, carrying nonsingular induced forms. Varying $s,t$ adds $P,Q$, so $P,Q$ vanish on $H_Z$. Then $H_Z$ is Lagrangian for $P$ and $Q$, hence invariant under $D=P^{-1}Q$, and since $D$ and $D+I$ are invertible, $H_Z=\langle w,Dw,D^2w\rangle$ for all three choices. Thus $Bw,Xw,Yw$ vanish on this three-space, and applying this to every nonzero vector of it shows that $B,X,Y$ vanish on it. Consequently $S_a(w)$ restricts to $\Theta_w$ there, and the nonsingular quotient gives $\Theta(w,Dw,D^2w)=1$ for all $0\ne w\in W$. A polynomial of degree at most three cannot be the indicator of the nonzero vectors of a six-space. This proves \cref{prop:pairs}. \qed

\section{Reductions for even full syndromes}\label{app:evenred}

We give the proof of \cref{prop:evenred}, followed by the details of the choice of a plane in \cref{sec:evenrank8} and two tests used in \cref{sec:evenrank10}. We keep the notation of \cref{sec:evenhalves} and assume $\mathrm w(m)=34$. For the finite calculations we use the conventions of \cref{sec:finite}. Counts of records need not be counts of inequivalent syndromes.

\subsection{Matching six or seven points}\label{app:evenodd}
The estimates of \cref{lem:evenfloors} can be improved by two. The difficulty with a match of six points is that the nine-variable residual can have weight $28$, whereas we need $26$. One has to vary the match.

\begin{lemma}\label{lem:evenimprove}
Every nonconstant even $f$ has $\rk(M_f)\ge8$ if $Gf\ne0$, and $\rk(M_f)\ge6$ otherwise.
\end{lemma}

\begin{proof}
Suppose a nonalternating half has rank six or an alternating half has rank four. By \cref{lem:grammatch} there is a match by six points. In the first case these are affinely independent. In the second they have sum zero and any five are affinely independent. Indeed after translating one to zero, the remaining five sum to zero and span a four-space by the rank. The complementary half has rank at least four.

First suppose the complementary half is nonalternating. The residual $E$ has nonzero first moment and full affine Gram rank at least six. We use the following nine-variable calculation. To check it, take the first two coordinates to be $e,x$ with $x$ odd, and put the alternating part in standard form. Run through ranks $6,8,10$ and the remaining coefficients on distinct triples. For (ii) one only needs the residuals retained in (i), since otherwise the cost is at most $26+5$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\mathrm w(E)>26$, its rank is six and it is affinely equivalent to one of two lists of $17$ and $22$ records.
\item Placing $E$ on one half and five affinely independent points on the other gives a ten-variable syndrome of full weight at most $31$.
\end{enumerate}
For (i) one first matches a half of $E$. After the small ranks have been excluded, a split into two nonalternating even halves either gives a six-point match or has both ranks eight. In the first calculation, switching four of the six points in their affine three-flat must always leave an eight-variable residual of cost greater than $20$. Switching three points in a three-flat can cost two further points, and must leave cost greater than $18$. The tables of \cref{sec:search}, enlarged by further supports checked in the same way, give $21{,}517$ records before changing the six-point match, then $758$, and finally $17$ after testing the joint Gram matrix. When all such splits have both ranks eight, the rank tests leave $722$ records, of which $700$ have explicit supports of size at most $26$.

For (ii), for each of the five four-subsets of the five points, switch the four points and add the cubic of the same three-space to $E$. If the total cost is greater than $31$, all five resulting syndromes must still occur in (i) up to affine equivalence. Testing the possible three-spaces and assembling the five points leaves $65{,}856$ configurations, all with verified supports of size at most $31$. Keeping the sixth point gives $32$.

If the complementary half is alternating of rank at least six, the analogous calculation for zero first moment leaves only two affine classes of residuals of weight greater than $26$. Testing the $15$ four-subsets of the six points, with the sixth point forced by the sum in the alternating case, gives the bound $32$. Finally, if both halves are alternating of rank four, take the residual on nine variables to have zero first moment and second rank four. Retain only residuals of cost greater than $26$. Test the $788{,}035$ three-dimensional directions for a switch of four points. For a linear form vanishing on the direction the contraction is unchanged. Otherwise add $uv^t+vu^t$ to it, where $u,v$ span the intersection of the direction with the kernel of the form. This follows by summing on the resulting affine plane. After translating the matched half, take its points to be $0,a,b,c,d,a+b+c+d$ with $a,b,c,d$ independent. Retain only choices passing all $15$ switches, and test the ranks of the joint syndrome by \cref{lem:evenfloors} and the cases just treated. No choice survives. When just one half is alternating of rank four, we can of course start with this half. This exhausts the possibilities.
\end{proof}

\begin{lemma}\label{lem:evenoddnine}
If $\lambda\ne0$, every odd half has rank nine.
\end{lemma}

\begin{proof}
By \cref{lem:evenfloors} it remains to exclude rank seven. Suppose $a$ is odd of rank seven, put $b=e+a$ and split off the orthonormal pair $a,b$ for $G$. On its orthogonal complement $V'$ put
\[
 D=M_a|_{V'},\quad H=M_b|_{V'},\quad S=\ker D,\quad S'=\ker H .
\]
Then $D,H$ are alternating, $\dim V'=9$, $\dim S=3$ and $\dim S'=1$ or $3$. Each seven-point match of $a$ leaves an odd nine-variable residual with covariance $H$ and weight exactly $27$ by \cref{prop:nine27}. There are $|\mathrm{Sp}(6,2)|/7!=288$ unordered matches, since the dot product on the even vectors of $\F^7$ is symplectic.

The finite test on the matches gives the following condition. On every split of any such residual whose even half is nonalternating, the even and odd ranks are at least six and seven respectively. Here an even rank two gives $2+23$ within the residual, since the opposite rank is at least five. An odd rank at most three opposite an even rank at least six gives $3+22$.

For an odd rank five opposite a nonalternating rank at least six, place five affinely independent points of the original match on one half and the nine-variable residual on the other. We need cost $30$ before restoring the two unused points. Match the indicated odd half of the residual by five points in its eight-space. The remaining even eight-variable residual has nonzero first moment, rank six or eight, and must have cost greater than $20$. For each such residual try the internal five-set up to translation, retaining cost greater than $25$ for their union. For each of the $511$ directions of the nine-space record the two ranks and pair the records in directions differing by the indicated direction. Repeating the test with each possible choice of that direction reduces $2{,}258$ records to $1{,}320$. Extend the indicated cut across the first half. Up to interchanging its two extensions the external five-set splits as $5+0$, $4+1$ or $3+2$. Try each distribution, translating one part to contain zero and retaining the relative translation of the other. As in \cref{lem:evenimprove}, any switch of four points must still leave a residual of cost greater than $25$. After these tests the $64{,}160$ configurations all have supports of cost at most $30$.

For an even rank four in the residual, extend its indicator across the first half to select an even number $k$ of the seven points. Match the rank-four half by four affinely independent points. The resulting four fibers carry $k,7-k,4$ points and an odd eight-variable residual. We need $k=4$ or $6$, since $k+4$ columns have rank at most $k+4$ and in the alternating case they sum to zero. Enumerate these three sets, requiring affine independence of the seven points and cost greater than $21$ for the remaining residual. It suffices to use the centered candidates of \cref{app:eight}, since translation can be applied to all three sets. For $k=6$ one can rematch five of the six together with this residual at cost at most $26$, by the eight-variable support test after varying the five-point match. For $k=4$ there are two tetrahedra and a triangle. Translate the tetrahedra independently by shears fixing the residual fiber. Test the switches, and for each resulting syndrome try all $288$ matches of the original half, rejecting an odd rank five opposite a nonalternating rank at least six by the preceding calculation. The last test uses $63{,}333$ pairs of tetrahedra and $256$ positions of the remaining point of a triangle. No position survives.

We recall the effect of using \emph{all} the matches. For $v\notin S\cup S'$ the alternating matrix
\[
 F_v=D+H+M_v|_{V'}+(Dv)(Dv)^t+(Hv)(Hv)^t
\]
is injective on $S$. Indeed we may take the vector of values of $v$ on the seven points to have six ones, by transitivity of the symplectic group on the nonzero even vectors. In the centered tail coordinates the remaining point is $Dv$. Computing the centered matrix of the residual on $v=0$ gives $F_v$, of rank at least six. We can replace it by $F_v+u w^t+w u^t$ for any $u,w\in\im D$ annihilating $v$ with inverse pairing $D^{-1}(u,w)=1$. To see this, write $x$ for the unit vector of the remaining point and $u',w'$ for the corresponding even coefficient vectors. Both are orthogonal to $x$. Replace the singleton by the orthonormal triple $x+u',x+w',x+u'+w'$. Its sum is $x$, and its orthogonal complement has nonzero characteristic vector $\mathbf1+x$, so the triple extends to an orthonormal basis. The change in the second moment is the asserted one.

Now $F_vv=0$. If $F_v$ killed a nonzero vector of $S$, it would have rank six and $\im F_v\cap\im D$ would have dimension at least four, since the two three-dimensional kernels meet. Neither inverse pairing vanishes on this intersection. Choose $u$ outside the two radicals there, then $w$ pairing to one with $u$ for both forms. The corresponding change drops the rank of $F_v$ by two, a contradiction.

Write $B'=G|_{V'}=D+H$ and $N_v=M_v|_{V'}$. Thus $\ker B'=R$. We give the kernel argument, since it is important here to allow a radical of dimension greater than one.

\emph{Partners.} For $s\in S\setminus R$, $M_s$ kills $a,e+s$ and has rank eight by \cref{lem:evenimprove}. Its restriction $N_s$ has kernel a line $\langle z_s\rangle$, since the row of $b$ agrees on $V'$ with the row of $s$. Thus $M_sz_s=0$ and $G(s,z_s)=0$. Substituting $v=s+z_s$ gives $F_vs=0$, so
\begin{equation}\label{eq:evenpartner}
 z_s\in S\qquad\text{or}\qquad s+z_s\in S'.
\end{equation}
Moreover
\begin{equation}\label{eq:evenpartner2}
 \rk(M_{b+s})=7\quad\Longrightarrow\quad Gz_s=0 .
\end{equation}
Indeed $M_{b+s}s=0$, and $s,z_s$ both belong to the new orthogonal complement. Thus \eqref{eq:evenpartner} at $b+s$ gives $Hz_s=0$ or $Dz_s+Gs=0$. But $Dz_s$ is either zero or $G(s+z_s)$ by the original alternatives, proving \eqref{eq:evenpartner2}.

Since $\rk(G|_Y)=\rk(G)-2\ge4$, the full ranks are six, eight and ten. Put
\[
 I=S\cap S'=S\cap R=S'\cap R,\qquad t=\dim I .
\]
\emph{Disjoint kernels, first test.} If $t=0$, the first alternative of \eqref{eq:evenpartner} pairs $s$ with $z_s$, since $z_{z_s}=s$. For a pair $s,u$ put $c=s+u$. Then $M_{b+c}$ kills both $s,u$, so $b+c$ has rank seven. By \eqref{eq:evenpartner2}, $c$ is unpaired and $z_c=c+r\in R$ for some nonzero $r\in S'$. Thus $M_cr=Gc=Gr$. Two pairs with sum $c$ would make $M_{e+c}$ kill $S$ and also $r$, contrary to rank at least eight. Two pairs with different sums would leave these sums among the other three nonzero vectors of $S$, forcing the third to be zero on summing all seven vectors. Hence at least five vectors are unpaired. If $S'$ were a line $\langle r\rangle$, then $M_{e+r}$ would kill all these vectors by \eqref{eq:evenpartner}, and also $r$, again impossible.

Both sides now have rank seven. We describe the finite test showing that $G$ vanishes on $L=S+S'$. Write $f(s)=s+z_s$ for unpaired $s$ and define $f'$ on the opposite side. Then for nonzero $s\in S,r\in S'$, $N_s r$ is nonzero and
\[
 N_s r=Gs\ \Longleftrightarrow\ f(s)=r,\qquad
 N_s r=Gr\ \Longleftrightarrow\ f'(r)=s ,
\]
where a missing entry makes the right hand side false. These follow from the one-dimensional kernels. A fiber of $f$ is the nonzero part of $S\cap K_{e+r}$, of dimension at most two since $r\in K_{e+r}$. The pair sum $c$ satisfies $f'(f(c))=c$.

Choose bases on the two three-spaces, putting any pair first. The following are details of the test if at least one of $G|_S,G|_{S'}$ is nonzero. We have $G(S,S')=0$, so $GS\cap GS'$ has dimension at most one by taking the radical of the nonzero restriction.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Try the maps to the seven nonzero vectors with the stated fibers, omitting the fixed pair when present. There are $22{,}680$ maps with no pair and $2{,}940$ with a pair. Use $15$ formal columns for $N_s r,Gs,Gr$ on basis vectors. Impose the map equations by elimination and discard any forced zero product, forbidden equality, dependence within either three-space of $G$-columns or intersection of dimension greater than one. Test the pair sums in both directions.
\item Try the two alternating restrictions of $G$ and the entries of $T$ on $L$ with two indices on one side and one on the other. The latter have just $9+9$ free bits, with repetitions fixed by $G$. Impose the column equations on $L$, including zero product for each pair on its own side. If the restriction to one side vanishes and it has a pair, the pure cubic on that side is zero. Reject a choice if for some nonzero $s$ on either side $N_s|_{L\times L}=0$, since $\dim V'/L=3$ and $\rk(N_s)=8$.
\end{enumerate}
No choice passes. Thus $L$ is totally isotropic. Its image under $G$ has dimension at least three, so $B'$ has rank at least six, and at most six since $\dim L=6$. Consequently the full rank is eight and $GS=GS'$. In particular in full rank ten every rank-seven half has $t=1$.

\emph{One common direction.} Let $I=\langle z\rangle$. Since $F_vz=N_zv$, $\ker N_z\subseteq S\cup S'$. Suppose first that $N_z$ has rank six. Its kernel is then $S$ or $S'$, say $S$. For $s\in S\setminus I$, $b+s$ has rank seven since its kernel contains $s,z$. In the new orthogonal complement the three-space for $N_z$ is $\{u+G(s,u)e:u\in S\}$. It contains $s$, which $M_{a+s}$ does not kill. The same kernel containment at $b+s$ therefore gives
\[
 M_su=Gu+G(s,u)G(b+s),\qquad u\in S .
\]
Interchanging $s,u$ shows that two different nonzero classes modulo $I$ pair to one. Write $V'=S\oplus U$ orthogonally for $G$. Then $D,H,N_s$ are block diagonal by the displayed identity. For every $0\ne s\in S$ the blocks of $N_s,B'+N_s$ on $U$ are nonsingular. For the former use $\ker N_s=\langle z\rangle$ if $s\notin I$. For the latter, $M_{e+s}$ already kills $s,z$ or, for $s=z$, all of $S$. A singular alternating block on $U$ would add at least two kernel dimensions.

Also $(H+N_s)|_U$ is nonsingular for $s\notin I$, since $M_{b+s}$ already has four kernel dimensions off $U$. The sum of the six-dimensional Pfaffian of $N_s|_U$ over $S$ is one, and adding $H|_U$ does not change it since the difference has degree at most two. Thus exactly one of $H|_U,(H+N_z)|_U$ is singular. Replacing $a$ by $a+z$ if necessary preserves $S$ and makes $H|_U$ singular. Now $S'=I+\ker(H|_U)$. For $0\ne r\in S'\cap U$ the partner cannot be $z$. A pair in $S'$ with nonradical sum $c$ would give $Gz_c=0$ by \eqref{eq:evenpartner2}, and $z_c\ne z$ since $\ker N_z=S$. Hence $Gc=Gs$ for some $s\in S\setminus I$, impossible by orthogonality and $\rk(G|_S)=2$. Thus \eqref{eq:evenpartner}, including pairing $r$ with $r+z$, gives $N_r s=Gr$ for some nonzero $s\in S$. This contradicts nonsingularity of $(B'+N_s)|_U$.

We may now take $\ker N_z=I$. A second small map calculation gives, after interchanging sides if necessary,
\begin{equation}\label{eq:commonS}
 S=K_{e+z}.
\end{equation}
Here are the tests for this assertion. Suppose neither side has the property. Define $f(s)=r$ by $N_s r=Gs$ on $S\setminus I$, $0\ne r\in S'$. This includes the value $z$ for a pair $s,s+z$. The only missing entries are pairs $s,u$ with $s+u\ne z$. For such a pair $c=s+u$ has radical partner by \eqref{eq:evenpartner2}, different from $z$, hence $Gc=Gf(c)$ and $f'(f(c))=c$. This also forces $G|_S=G|_{S'}=0$ by orthogonality. There is at most one such pair on a side. After $s,u$ the only candidates are $s+z,u+z,c+z$. Pairing either of the first two with the third gives an already paired sum. Pairing them together makes $M_{e+c}$ kill $S$ and $f(c)\notin S$. With a missing pair the value $z$ cannot occur, and otherwise at most one class modulo $I$ takes value $z$, by the supposition against \eqref{eq:commonS}. This also proves $\dim S'=3$.

Use bases ending in $z$ on both sides. Try all maps on the six arguments outside $I$, omitting the first two basis vectors when a pair is specified. Values at $s,s+z$ must be distinct unless both equal $z$, and equal values force the same value at the sum whenever it belongs to the domain. Discard forbidden products as before, allowing zero on nonzero mixed arguments only at $(z,z)$. Indeed any other zero would contradict \eqref{eq:evenpartner} or $\ker N_z=I$. Identify the two copies of $z$ in the column equations, impose $Gz=N_zz=0$ and require the four $N_z$-columns on $L/I$ to be independent, where $L=S+S'$. To finish the calculation use the following rules.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The dimension of $L$ is five. Realise the formal columns in $(V')^*$, allowing further linear relations. This can be done by trying the restrictions of $G,T$ on $L$ first and then, on the four remaining coordinates, all linear maps from the space of formal columns to $\F^4$ up to changes of basis there. The only products on $L$ still to specify are those of the first two basis vectors on each side. Require symmetry, the prescribed diagonal and the zero products of the omitted pairs.
\item Require $\dim\ker(N_s:L\to(V')^*)=1$ for each $s$ outside $I$ on either side. Require $F_v$ injective on each side for $v\in L\setminus(S\cup S')$, using $D(s+r)=Gr$, $H(s+r)=Gs$. Check $\rk(G|_{V'})$ by trying the six free off-diagonal entries on a complement of $L$.
\item In full rank ten, $M_z$ kills no $v\in L\setminus I$, so $a+v,b+v$ must have rank nine by the disjoint-kernel test. Thus the restrictions as maps on $L$ of
\[
 D+N_v+(Gv)(Gv)^t,\qquad H+N_v+(Gv)(Gv)^t
\]
must have kernel of dimension at most one. These are the centered matrices obtained by splitting off $e$ on $Y$.
\end{enumerate}
No choices survive. For a smaller enumeration in (i), one may first impose the tests of (ii) in the formal quotient whenever the equation being excluded is already forced. With no omitted pair the four $N_z$-columns then span the mixed and $G$-columns, so it suffices to try the $64$ alternating forms on $L/I$ for $N_z$ to get all their restrictions.

We finish from \eqref{eq:commonS}. For $s\in S\setminus I$, $M_{a+s}$ kills $s+z$. If $a+s$ had rank seven, its partner rule at $s+z$ would use partner $s$, whereas $M_{a+s}s=M_{b+s}z=Gs\ne0$. Thus $a+s$ has rank nine. If $b$ had rank seven, at least one entry of the reversed map would give $N_r s=Gr$ with $r\in S'\setminus I$, $s\in S\setminus I$ (the value $z$ is impossible by \eqref{eq:commonS}). Then $M_{a+s}$ would kill both $r,s+z$. Hence $b$ has rank nine. Also $b+z$ has rank seven with the same $S$. Applying the argument to it gives rank nine for $a+z$ and all $b+s$ with $s\in S\setminus I$.

If $G|_S$ has rank two, choose an orthogonal complement $U$ of $S$. For $s\in S\setminus I$ the restrictions of $N_s,D+N_s,H+N_s$ to $U$ are nonsingular. Indeed in a basis $s,z,u$ of $S$ with $G(s,u)=1$ the first two rows of $N_s$ are both $Gs$, and those of $H+N_s$ are zero and $Gs$. Splitting off the pair through $u$ leaves the block on $U$ unchanged, also after centering. The rank-nine conditions and $\rk(N_s)=8$ give the assertion. The blocks of $N_z,H+N_z,H$ on $U$ are also nonsingular by their ranks and $S=K_{e+z}$. The Pfaffian sums for $N_s$ and $H+N_s$ over $S$ would thus be different.

Now $G|_S=0$. Choose a basis $i,j,z$ of $S$ and a complement $U$. Put $p=Gi,q=Gj,r=N_i j$ on $U$. These are independent. Indeed $N_i z=p,N_jz=q$, and $N_i,N_j,N_{i+j+z}$ each have one-dimensional kernel, forcing $r$ to lie outside $\langle p\rangle,\langle q\rangle,\langle p+q\rangle$ respectively. Let $U_0=\ker(p,q,r)$. For $s=\alpha i+\beta j+\epsilon z$ the three rows of $N_s$ from $S$ are
\[
 (\alpha+\epsilon)p+\beta r,\qquad
 (\beta+\epsilon)q+\alpha r,\qquad \alpha p+\beta q .
\]
For $s\ne0$ these span a plane. Its annihilator in $U$ is $U_0+\langle w_s\rangle$ with $w_s$ in a fixed complement of $U_0$ and $(q,p,r)(w_s)=(\alpha,\beta,\epsilon+\alpha\beta)$. Both $N_s$ and $D+N_s$ restrict to nonsingular alternating forms there, by splitting off the two cross pairs and using rank nine at $a+s$. The centering term vanishes there. Consequently $s\mapsto N_s|_{U_0}$ is an isomorphism onto the alternating forms in dimension three, since an isotropic three-space in a symplectic four-space is impossible. The same observation for $D+N_s$ gives $D|_{U_0}=0$. Write $N_s|_{U_0}=\omega(l_s,-,-)$ using a volume form. Both forms pair $l_s$ with $w_s$ to one, so $D(l_s,w_s)=0$. But $U_0$ is Lagrangian for $D|_U$. In the coordinates $s\mapsto l_s$ and $(q,p,r)$ this gives a nonsingular $3\times3$ matrix $A$ with
\[
 x^tA(x+x_1x_2e_3)=0\qquad(x\in\F^3).
\]
Equating multilinear coefficients gives zero diagonal, $A_{i3}=A_{3i}$ for $i=1,2$ and $A_{12}+A_{21}=A_{13}+A_{23}$. Hence $\det A=(A_{13}+A_{23})A_{13}A_{23}=0$, excluding $t=1$.

It follows that the complementary half of every odd half of rank seven has rank seven. For $t=0$ this was proved above, and for $t\ge2$ it follows from $\dim S'\ge2$. Only full ranks six and eight remain.

\emph{The common kernel.} Suppose $t\ge2$. For $0\ne z\in I$ the form $N_z$ is alternating of rank six or eight, since $M_z$ kills $a,b$. As $F_vz=N_zv$, its kernel lies in $S\cup S'$. Thus
\begin{equation}\label{eq:evencommon}
 \ker N_z=\langle z\rangle,\ S\ \text{or}\ S'.
\end{equation}
If the kernel has dimension three for one $z$, it does for every nonzero $w\in I$, since $N_wz=N_zw=0$. The two subspaces of $I$ given by $N_zS=0$ and $N_zS'=0$ then cover $I$. Interchanging sides we may suppose $N_zS=0$ throughout. This is impossible for $t=2$, since $N_s$ for $s\in S\setminus I$ would kill $I$. For $t=3$ each $N_z$, $z\ne0$, induces a nonsingular form on $V'/S$, as does each $D+N_z$, now including $z=0$, by the odd rank bound. But the sum of the six-dimensional Pfaffian over the three coordinates of $z$ is unchanged by adding $D$, since the difference has degree at most two. The two sums would be seven and eight modulo two.

Consequently $\ker N_z=\langle z\rangle$ for every $0\ne z\in I$. We treat this possibility separately.

\emph{Intersection of dimension two.} Put $P=S\setminus I$, $P'=S'\setminus I$, affine planes with translation space $I$. For $s\in P$ we have $z_s\notin I$. Hence $f(s)=s+z_s$ belongs to $S'\setminus\{0\}$ in either alternative of \eqref{eq:evenpartner}, and $M_sf(s)=Gs$. Define $f'$ on $P'$ in the same way. A value $u\in I$ pairs $s$ with $s+u$, both with value $u$. A value outside $I$ cannot be repeated since $N_{s+t}f(s)=0$ if $f(s)=f(t)$, $s\ne t$. There is at most one pair in $P$. Indeed two pairs have the same sum $u$ and would give $N_u s=Gs$ throughout $P$, so $N_u I=0$.

No paired $s\in P$ occurs as $f'(r)$ for $r\in P'$. Otherwise $M_{a+s}$ kills both $r$ and the partner $z_s\in P$, so $a+s$ and hence $b+s$ have rank seven, contrary to \eqref{eq:evenpartner2}. Thus $f,f'$ give bijections between the unpaired sets in the two directions.

If there are no pairs, fix $s\in P$, $r=f(s)$. Every permutation of an affine plane of order two is affine, so $f(s+i)=r+Ai$ for $i\in I$ with $A$ invertible. Summing $N_{s+i}(r+Ai)=Gs$ over $I$ gives $(\operatorname{tr}A)N_uv=0$ for a basis $u,v$ of $I$. Thus $A$ has trace zero and fixes some $w\ne0$. Comparing $i=w$ with $i=0$ gives $N_w(s+r)=0$, which is impossible.

Otherwise let the pair sums be $u,v$ on the two sides. Write the unpaired sets as $\{s,s+u\}$ and $\{r,r+v\}$ with $f(s)=r$. Again $u=v$ is impossible. Put $p=N_uv\ne0$. Comparing with the paired entries and using $f(s+u)=r+v$ gives
\[
 N_us=Gs+p,\qquad N_vr=Gr+p,\qquad N_sv+N_ru=p .
\]
If $f'(r)=s+u$, then $f'(r+v)=s$ and $N_ru=N_sv=Gr+Gs$, a contradiction. If $f'(r)=s$, then $Gr=Gs$, whence $N_{u+v}(s+r+u)=0$, also impossible.

\emph{Intersection of dimension three.} Now $S=S'=I\subset R$. For $0\ne z\in S$, call $z$ exceptional if $a+z$ has rank seven. The orthogonal complement $V'$ is unchanged. The new kernels of $D+N_z,H+N_z$ both contain $z$, so in the exceptional case they coincide in a three-space $S_z\subset R$ by the preceding exclusions. We have $S_z\cap S=\langle z\rangle$. There is at most one exceptional vector. Indeed for two such vectors $z,w$ we would have $S_z\cap S_w\ne0$, since $\dim R\le5$. But this intersection lies in $\ker N_{z+w}=\langle z+w\rangle$, a contradiction.

First suppose $T|_{S^3}=0$. Take a complement $U$ of $S$ in $V'$. The map
\[
 \bigwedge\nolimits^2 S\longrightarrow U^*,\qquad i\wedge j\longmapsto T(i,j,-)|_U
\]
is injective since every nonzero bivector is decomposable and $\ker N_i=\langle i\rangle$ for $i\ne0$. Let $U_0$ be the common annihilator of its image, of dimension three. A volume form on $S$ identifies $U/U_0$ with $S$ by the displayed pairing. Choose a linear lift $s\mapsto w_s$ of this identification, so for $s\ne0$ the two independent rows $N_s S$ cut out
\[
 W_s=U_0+\langle w_s\rangle\quad\text{in }U .
\]
Splitting off the two cross pairs shows that $N_s|_{W_s}$ is nonsingular, and that $(D+N_s)|_{W_s}$ is singular precisely for exceptional $s$. Thus $s\mapsto N_s|_{U_0}$ is an isomorphism onto the alternating forms on $U_0$, since a symplectic four-space has no isotropic three-space. Write $N_s|_{U_0}=\omega(l_s,-,-)$ for a volume form $\omega$ on $U_0$, and $D|_{U_0}=N_d|_{U_0}$. Then $s\mapsto l_s$ is an isomorphism, and $N_s(l_s,w_s)=1$ for $s\ne0$. The indicator of the exceptional vectors, extended by zero at zero, is therefore
\[
 N_s(l_d,w_s)+D(l_{s+d},w_s).
\]
Indeed for $s\ne0$ it equals $1+(D+N_s)(l_{s+d},w_s)$, including when $s=d$. This polynomial of degree at most two has even weight, so vanishes identically since there is at most one exceptional vector. Hence $d=0$ and $D(l_s,w_s)=0$ throughout. But $U_0$ is now Lagrangian for $D|_U$, so $(s,t)\mapsto D(l_s,w_t)$ would be a nonsingular alternating form in dimension three.

Thus $T|_{S^3}$ is a volume form. Choose $U$ with $T(S,S,U)=0$ by changing the lifts from $V'/S$. For $0\ne s\in S$, $N_s|_U$ is nonsingular since the block on $S$ has rank two. If there were no exceptional vector, all $(D+N_s)|_U$ would be nonsingular, including at zero, contrary to the same Pfaffian sum as before. Let $z$ be the unique exceptional vector. Applying the argument at $a+z$ shows that $T|_{S_z^3}$ is also a volume form, and $z$ is again the unique exceptional vector.

We have $R=S+S_z$ of dimension five. Put $D'=D+N_z$, $H'=H+N_z$. In the symplectic space $V'/\langle z\rangle$ for $N_z$, the two planes given by $S,S_z$ are nonsingular and orthogonal, since $N_z$ agrees with $D$ on rows from $S_z$. Write
\[
 V'=\langle z\rangle\oplus P\oplus P'\oplus W,\qquad
 S=\langle z\rangle+P,\quad S_z=\langle z\rangle+P',
\]
where $W$ lifts the common orthogonal complement. Using the volume form on $S$, add multiples of $z$ to the basis of $P'$ to make $T(P,P,P')=0$. Similarly we can arrange $T(P,P',P')=0$ by changing the basis vectors of $P$ by multiples of $z$. This preserves the first equality by orthogonality. On $W$ the forms $D,H,D',H'$ are nonsingular, by splitting off the plane $P'$ for the first two and $P$ for the last two. Also $J=G|_W$ is nonsingular.

For $0\ne i\in P$ the restrictions of
\[
 N_i,\qquad D'+N_i,\qquad H'+N_i
\]
to $P'+W$ are nonsingular. Indeed all three have rank eight, since $z+i$ is not exceptional. On $S$ they have radicals generated by $i,z+i,z+i$ respectively, which they kill on all of $V'$. The row of $z$ vanishes on $P'+W$, so splitting off its pair in $S$ does not change the remaining block. All three restrictions have zero block on $P'$ and the same two independent cross rows $T(i,P',-)|_W$. On their common annihilator $L_i$ in $W$ the three alternating forms are therefore nonsingular, hence equal. Thus $L_i$ is isotropic for $D',H'$ and $J$. Interchanging $a,a+z$ gives planes $L'_j$ for $0\ne j\in P'$ isotropic for $D,H$ and $J$. In particular
\[
 0\ne J^{-1}\bigl(T(i,j,-)|_W\bigr)\ \in L_i\cap L'_j .
\]

The planes simultaneously isotropic for $D',J$ partition the nonzero vectors of $W$. Indeed the unique such plane through $x\ne0$ is the common kernel of the independent rows $D'x,Jx$, since $D'+J=H'$ on $W$. If two $L_i$ coincide, so does the third by linearity of the cross rows. This is impossible since all three $N_i$ would then be nonzero on the same plane. Thus the three $L_i$ are disjoint off zero.

Take two of them as complementary coordinate planes, paired by $J$. The third is the graph of an invertible symmetric $2\times2$ matrix $A$. For each nonzero $x$ in the first plane there is a $j$ with $x\in L'_j$, by independence of the cross rows. Since $L'_j$ meets all three planes, it is spanned by $(x,0),(0,Ax)$. Thus $x^tAx=0$. The partition has $15/3=5$ planes. A fourth plane would be the graph of a symmetric matrix $C$ with $C,C+A$ invertible. But $A$ is alternating and nonsingular, so $\det(C+A)=\det C+1$. This excludes $t=3$.

\emph{Disjoint kernels, last test.} We are left with $t=0$ at every rank-seven half. In the first test for disjoint kernels impose instead $G|_L=0$ and identify $GS=GS'$ by trying the $168$ isomorphisms of the two three-spaces. Choose corresponding bases on the two sides. Write $V'=L\oplus U$, so $U^*$ is identified with the space of these three columns. Thus $D$ pairs $S'$ with $U$ by the identity and kills $S$, and $H$ pairs $S$ with $U$ and kills $S'$. Try both alternating forms on $U$ in all $8^2$ ways.

For precision, one can enumerate the $20$ alternating coefficients on $L$, and for each of the three basis vectors of $U$ the $15$ off-diagonal entries through two vectors of $L$, subject to the map equations above. In doing so take the latter entries modulo changes of the three lifts by $L$. For instance if the mixed products vanish on $L$ and both pure restrictions are volume forms, the lifts clear the two pure alternating parts. The mixed products then give a bilinear map $S\times S'\to U^*$ nonsingular in each argument. Trying three invertible matrices of order three with all their nonempty sums invertible gives $32{,}256$ choices.

The remaining unknowns, apart from the one entry on three distinct indices of $U$, form a linear map from $L$ to the three off-diagonal entries on $U$. Extend it one basis vector at a time, testing every $v\ne0$ in the span so far. Use the two centered matrices above. Their ranks must agree, either six or eight. At six their kernels must be isotropic for $B'$ and disjoint from $R$, by the first test for disjoint kernels applied at $a+v$. The change $u\mapsto u+G(u,v)e$ to the new complement preserves $G$ on $V'$. For $v$ on either side require $\rk(N_v)=8$, and otherwise test $F_v$ and its changes by the paired rows of both inverse forms as in the seven-point argument. Eight maps remain, each admitting two choices for the last cubic coefficient. All $16$ targets pass the support test at $32$.
\end{proof}

\subsection{Three tetrahedra}\label{app:eventriples}
We describe a second use of the method of \cref{sec:pivots}. For two orthogonal even forms the three nonzero fibers now have even parity. We seek a match by \emph{four} affinely independent points, a tetrahedron, in each of these fibers.

\begin{lemma}\label{lem:eventriple}
Let $a,b$ be independent modulo $e$, put $c=a+b$, $g=M_ab$, and suppose that
\[
 a,b\in Y,\quad G(a,b)=0,\quad Ga,Gb,Gc\ne0,\quad
 g\notin\{0,Ga,Gb\}.
\]
If $\lambda=0$ suppose in addition that $g\ne Gc$. If $M_a,M_b,M_c$ all have rank eight, the images of $K_a,K_b,K_c$ modulo $I=K_a\cap K_b$ cannot form a direct sum.
\end{lemma}

\begin{proof}
Suppose they form a direct sum. Put $U=\im M_a\cap\im M_b$, and let $f_a,f_b$ be the inverse pairings restricted to $U$. Thus $f_a(M_ax,M_ay)=M_a(x,y)$. Both pairings have diagonal $s\mapsto s(e)$ and both represent this functional by $g$. Indeed $g=M_ab=M_ba$ and $s(e)=s(a)=s(b)$ for $s\in U$. The radical of the alternating form $\Delta=f_a+f_b$ is
\[
 L=M_aK_c=M_bK_c,\qquad
 \dim U=5+\dim I,\qquad \dim L=3-\dim I .
\]
For if $s=M_ax=M_by$, then $\Delta(s,-)=0$ exactly when $x+y\in K_a+K_b$, that is, when the two preimages can be chosen equal. Also $g=M_a(e+c)\in L$. The direct sum assumption gives $L\cap\operatorname{rad}f_a=0$, since $x\in K_c\cap(K_a+K_b)$ implies $x\in I$.

We need a four-space $P\subset U$ on which the pairings agree and are nonsingular. Here are the details of the linear algebra. A maximal isotropic space for $\Delta$ has dimension four and contains $L$. Put $h=\dim U$. Each $f_a,f_b$ has rank at least $2h-8$ by restriction from a nonsingular eight-space. The rank on $L$ is even, since the characteristic vector $g$ is isotropic. Indeed if it pairs nontrivially with $L$, split off a nonsingular plane containing it, leaving an alternating form. Otherwise the restriction is already alternating.
\begin{itemize}[leftmargin=2em]
\item If $h=5$, $L$ has dimension three and the pairing on it has rank two. Otherwise the injection $L\to U^*$ given by $f_a$ would take values in the two-dimensional annihilator of $L$. Adjoin a partner of its radical vector.
\item If $h=6$ and the pairing on $L$ is nonsingular, the two forms on its common orthogonal complement are alternating and nonzero. They have a common paired plane, by choosing a vector outside both radicals and a second vector pairing to one with it for both forms. Adjoin this plane to $L$. If the pairing on $L$ vanishes, a basis of $L$ gives two independent functionals on $U/L$. Choose $x$ with values $(1,0)$ such that $\Delta(x,-)$ is outside their span. This is possible since the four choices form an affine plane missing zero. Choose $y$ with values $(0,1)$ and $\Delta(x,y)=0$, then adjoin lifts of $x,y$ to $L$.
\item If $h=7$, $L=\langle g\rangle$. Put $H=\ker f_a(g,-)$. On $H/L$ the two induced forms are alternating of rank at least four, and their sum has a one-dimensional radical $\langle z\rangle$, since $H/L$ is a hyperplane of the symplectic space $U/L$. Choose a common paired plane avoiding $z$. If both forms kill $z$, do this modulo $z$. Otherwise choose $x$ pairing to one with $z$ for both, then $y$ outside $\langle x,z\rangle$ with $\Delta(x,y)=0$, adding $z$ to $y$ if needed. The $\Delta$-orthogonal complement of this plane in $U/L$ contains a vector outside $H/L$, since the plane avoids $z$. Its lift, the lifted plane and $g$ give $P$.
\end{itemize}

On $P$ the characteristic vector is $g$. On the respective orthogonal complements of $P$ in $\im M_a,\im M_b$ the characteristic vectors are $Ga+g,Gb+g$. All three are nonzero. Orthonormal bases of the three spaces therefore give four evaluation vectors each, in the fibers $11,10,01$ respectively. For instance on the complement in $\im M_a$ the value at $b$ is the pairing with $g$, hence zero. This matches both $M_a$ and $M_b$, leaving an even residual on $00$ with first moment $\lambda+Gc+g$, viewed as a direction in that fiber.

The last step is the finite three-tetrahedron calculation. A residual of cost at most $20$ would give $4+4+4+20=32$. As in \cref{sec:search}, complementing any tetrahedron in its span preserves its size, and a switch through three points can be paid for if the residual drops to $18$. The three directions are pairwise disjoint off zero, since two tetrahedra on a cut have eight independent augmented columns by the rank-eight assumption. Moreover at most one of $G(e+a),G(e+b),G(e+c)$ vanishes, since $Ga,Gb,Gc$ are distinct. A nonalternating cut through $00$ has rank at least eight and adds just one tetrahedron to the residual. Thus the residual has full affine Gram rank at least four. Once the directions and sums are fixed, each tetrahedron is determined up to translation. Two translations can be removed by shears fixing $00$, leaving $256$ choices for the last. One can generate this calculation as follows. Put the residual on $00$ in the coordinates of \cref{sec:search} if its first moment is nonzero, and in symplectic coordinates for its covariance otherwise. Enumerate the still free triples and retain only costs greater than $20$. For each three-space of directions and each of its seven nonzero sums keep one tetrahedron through zero up to translation. Indeed there are $56$ nonplanar four-subsets of an affine three-space, and the eight translations act freely at each fixed sum. Join two choices if they are disjoint in directions and each still passes the switch tests after complementing the other. Enumerate all triangles, test the sums and all changes of the three matches, and try the last translation. Test the contractions on the resulting ten-variable syndrome.

For $\lambda=0$ the four fiber sums are nonzero and pairwise distinct. At residual ranks $4,6,8$ respectively, the translation and rank tests leave $0,3{,}456,3$ cases, all of cost at most $32$. For $\lambda\ne0$ the two calculations test respectively $14{,}322{,}554$ and $50{,}011{,}052$ translated configurations after the preliminary tests, according as $\lambda+Gc+g$ is nonzero or zero. In each calculation the changes of matches, the rank bounds and direct supports of size at most $32$ exclude all possibilities for weight $34$.
\end{proof}

\subsection{Excluding zero first moment}\label{app:evenzero}

\begin{lemma}\label{lem:evenzero}
Every even full syndrome in ten variables of zero first moment has full weight at most $32$.
\end{lemma}

\begin{proof}
Suppose $\lambda=0$. Now $G$ is alternating with $e$ in its radical. Write $V$ for the space of linear functions and $R_0=R\cap V$. By \cref{lem:evenfloors} the possible ranks on $V$ are $4,6,8,10$. For ranks $4,6,8$ the following is a common specification of the finite calculation. Split $V=W\oplus R_0$ with $G|_W$ nonsingular. Assign successively the triples with three, two, one and no indices in $R_0$. The first block is an alternating three-form, the second is a map $W\to\operatorname{Alt}(R_0)$ and the third is a map $R_0\to\operatorname{Alt}(W)$. The repeated entries in the last block are prescribed by $G$. Reduce by basis changes of $R_0$, symplectic changes of $W$ and changes of lifts of $W$ by $R_0$. After the third block all contractions on $R_0+\langle e\rangle$ are known. For the last block use the linear maps to the contractions at $w+r+\alpha e$, $0\ne w\in W$, $r\in R_0$, $\alpha\in\F$. Apply \cref{lem:evenimprove,lem:eventriple} and the support test of \cref{sec:finite} with budget $32$ to the remaining cases. We give more details for each rank.

\emph{Rank four.} The restriction to $R_0$ is an alternating three-form on a six-space. There are six equivalence classes, obtained for example by closing the $2^{20}$ coefficient vectors under elementary transvections. Here are details on keeping the enumeration small. Put $P=T|_{R_0^3}$, $X_w=M_w|_{R_0}$ and $C(w,v)=T(w,v,-)|_{R_0}$. For a lift $w+t+\alpha e$ with $0\ne w\in W$ and $t\in R_0$, let $p$ be the rank of $F=X_w+P_t$, and $k$ the rank of
\[
 w^\perp/\langle w\rangle\longrightarrow R_0^*/\im F,\qquad
 v\longmapsto C(w,v)+X_vt\bmod\im F .
\]
This is well defined since $X_wt=Ft$. Split off $e$ and a partner, remove the known kernel vector, and split off the nonsingular part of $F$. There remains a plane paired with $\ker F$ by this map. The two values of $\alpha$ interchange the two alternating forms on the plane. Thus $p=0$ is impossible, $p=2$ requires $k=2$, and $p=4$ requires $k\ge1$. Try the $64$ values of $C(w,v)$ on each isotropic plane $\langle w,v\rangle$ and retain only those participating in these tests for all offsets $t$. Impose linearity on the bivectors of the planes. These span the five-space in $\bigwedge^2 W$ annihilated by $G$. Set the remaining value of $C$ to zero by changing lifts of $R_0$ by $e$. Likewise the last four cubic bits can be cleared by changing lifts of $W$ by $e$, since $\eta\mapsto\eta\wedge G|_W$ is an isomorphism in dimension four. Apply the contraction and three-kernel tests. They exclude four classes. In the other two, the $10{,}602$ and $985{,}840$ remaining records all have verified supports of size at most $32$.

\emph{Rank six.} Here $\dim R_0=4$. Put $\Phi(v)=M_v|_{R_0}$ for $v\in V$. Changing lifts of $V/R_0$ changes the values of $\Phi$ by members of $\Phi(R_0)$, so the parameter to use is
\[
 j=\dim\Phi(V)-\dim\Phi(R_0).
\]
If $T|_{R_0^3}=0$, we have $0\le j\le6$. Otherwise $T|_{R_0^3}$ is a volume form on a three-dimensional quotient, $\dim\Phi(R_0)=3$ and $0\le j\le3$. In the second case write $R_0=U+\langle d\rangle$ with $d$ in the radical of the three-form. Changing the lifts from $W$ clears all entries on $W\times U\times U$, since contraction with the volume form gives all alternating forms on $U$. The remaining second block is a map $W\to U^*$ of rank $j$. For zero restriction use instead a $j$-space of alternating forms on $R_0$ and all surjections onto it up to basis changes. The rank on the kernel of a surjection determines its orbit under symplectic changes and changes of basis in the image. When choosing the actual map one must still try the different identifications of its image with the prescribed space of forms. In either case choose the third block modulo the changes of lifts fixing the second, and assign the last block first on the kernel of the map and then on a complement. The tests exclude all $j$ in these ranges. For example, with zero restriction and $j=2,3$ the last family requires checking $408$ short supports.

\emph{Rank eight.} Write $R_0=\langle p,q\rangle$. First let $T(p,q,-)=0$. Write $P=M_p|_W$, $Q=M_q|_W$ and $J=G|_W$. For $w$ with $Jw,Pw,Qw$ independent, eliminate the three pairs through $e,p,q$ in the contraction at $w+\alpha e+\beta p+\gamma q$. The remaining alternating form on $\ker(Jw,Pw,Qw)/\langle w\rangle$ must be nonzero. Its six entries for fixed $\alpha,\beta,\gamma$ are affine in the cubic entries on $W$. Try the $64$ patterns for the unshifted form, adding $\alpha J+\beta P+\gamma Q$ on this quotient and testing the ranks and kernels together. One can reduce the cubic modulo $\eta\wedge F$, $F=J,P,Q$, $\eta\in W^*$, by adding multiples of $e,p,q$ to the lifts. Of $268{,}426$ choices of the forms up to the preliminary reductions, $42$ pass the affine equations from the local tests. Four admit a total of $1{,}319{,}808$ assignments, all excluded by the orthogonal pairs of \cref{lem:eventriple}.

Otherwise take $u$ in $W$ with $Gu=T(p,q,-)$. This is possible since the latter functional kills $R$. In $W$ let $U=u^\perp$, of dimension seven, and put $P=M_p|_U$, $Q=M_q|_U$. Choose $z$ with $G(u,z)=1$ and lift each basis vector of $U$ by $p,q$ to clear its products with $p,z$ and $q,z$, using $T(p,q,z)=1$. This leaves $P,Q$ unchanged. Reducing the pair under the changes preserving $G|_U$ and changes of $p,q$ gives $3{,}308$ representatives of the restrictions, of which $3{,}115$ pass the local tests. According as $\dim\langle Pu,Qu\rangle=0,1,2$ their numbers are $101,413,2{,}601$. For each pair the remaining choices are the distinct triples on $U$ and an alternating matrix of changes through $z$ on $U$. First test contractions at $y+\alpha p+\beta q+\gamma e$ for $y\in U$. Their blocks omitting $z$ are independent of this last matrix. The column at $z$ is affine in it. Test all possible columns, using the same matrix for all the columns, and impose the remaining ranks and kernel tests. Neither of the first two groups admits a completion. In the last case one can choose a lift of $u$ whose contraction has rank eight. Of the resulting choices of the cubic on $U$, $39{,}894$ pass the local tests but none satisfies the affine equations for the last coordinate.

\emph{Rank ten.} Here we use a quadratic refinement of the symplectic form. In a symplectic basis $(u_i,w_i)_{i=1}^5$ of $V$ put
\[
 q(v)=\sum_{i=1}^5\bigl(T(v,u_i,w_i)+G(v,u_i)G(v,w_i)\bigr),
 \qquad d(v)=\det(M_v|_V).
\]
The polar form of $q$ is $G|_V$. In the multilinear polynomial for $d$ the coefficients of the full monomial, of a monomial missing just one variable and of a monomial missing just one symplectic pair are respectively $1,1,0$ by the identity permutation and the rank-ten calculation of \cref{app:det}, applied in each symplectic pair. Thus the sum of $d$ times a coordinate is zero and the sum of $d$ times a symplectic pair is one. In $\F$ this gives
\[
 \sum_{v\in V}q(v)(1+d(v))=1,\qquad
 \sum_{v\in V}q(v)\sum_{w\in\ker(M_v|_V)}q(w)=0 .
\]
For the second identity interchange $v,w$. A diagonal term requires $Gv=0$, hence $v=0$. For $v\ne0$ the kernel in the inner sum is zero or a plane by \cref{lem:evenimprove}, and on a plane the sum is the pairing of a basis. Since $K_v=\langle e+v\rangle\oplus\ker(M_v|_V)$ and $v$ is orthogonal to the latter kernel, subtraction gives $v$ with
\begin{equation}\label{eq:markedexists}
 q(v)=1,\qquad \rk(M_v)=8,\qquad G|_{K_v}=0 .
\end{equation}
We exclude such a $v$ in \cref{app:evenlocal}. The argument there uses only \cref{lem:evenimprove,lem:eventriple}. This finishes the four ranks.
\end{proof}

\subsection{Nonzero first moment}\label{app:evennonzero}
\begin{proof}[Proof of \cref{prop:evenred}]
By \cref{lem:evenzero} we have $\lambda\ne0$. Now $\rk(G)=\rk(G|_Y)+2$ is six, eight or ten. The bounds \eqref{eq:evenranks} follow from \cref{lem:evenimprove,lem:evenoddnine} and the kernel vectors in \cref{sec:evenhalves}. It remains to make three exclusions. In each case we use the full set of rank conditions \eqref{eq:evenranks} and the kernel test of \cref{lem:eventriple}.

\emph{Rank six.} On the five-space $R$, duality with bivectors gives three types for $T|_{R^3}$, corresponding to ranks zero, two and four. They are zero, a volume form on a three-dimensional quotient, and a form with injective contraction map. For zero restriction consider the map $X/(\langle e\rangle+R)\to\operatorname{Alt}(R)$, $v\mapsto M_v|_R$. To check injectivity take a nonzero class in its kernel as the first odd basis vector or as the first vector of a symplectic basis in the even quotient, according to its parity. Set the resulting ten entries equal to zero. Extend the restrictions on $R$ by the rows with a single index in $R$ and then by the entries disjoint from $R$, using the rank tests at each step as in \cref{sec:finite}. Neither case has an extension. Write $Y=\langle e\rangle\oplus W\oplus R$ with $W$ symplectic of dimension four, and put $X_v=M_v|_R$ for $v\in W$. For $0\ne h\in R$, let $d_h$ be the rank of $v\mapsto X_vh$. On the common annihilator in $R$ of the $X_vh$, the image of $M_{e+h}$ is contained in $\langle\lambda\rangle$. Since $M_{e+h}e=\lambda$, adding suitable multiples of $e$ gives a subspace of $K_{e+h}$ of dimension $5-d_h$. Hence $d_h\ge2$. If every nonzero $X_v$ had rank two, the number of pairs of nonzero $v,h$ with $X_vh=0$ would be $15\cdot7=105$, whereas it is at most $31\cdot3=93$. Thus one can start with a fixed rank-four form and extend its span one dimension at a time up to changes of basis in $R$. This leaves $31$ four-spaces of forms and $539$ choices on adjoining the restriction of an odd contraction.

For the two nonzero restrictions choose a Lagrangian plane in the symplectic four-space $W$. Lift it orthogonally to an odd $x$ and adjoin $R$, obtaining a seven-space $J$ as in \cref{sec:evenrank8}, now with $D=0$. Its alternating three-form has zero radical. Indeed if $0\ne y\in J$ kills it, $M_y$ and $M_{e+y}$ vanish on $\langle e\rangle+J$, giving rank at most six for both, although at least one is nonalternating. Enumerate the $35-10$ entries of this form not prescribed on $R$, up to changes preserving $R$, then $Q_0$ and the three lists of \eqref{eq:threecharts}. The same two-column calculation applies. For the zero restriction one can also use these lists, or complete the five contractions indexed by a basis of $R$ and then test the $\binom53$ remaining coefficients. The counts at the respective enumeration stages are
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Restriction & Assignments tested & Survivors\\
\midrule
Zero & $12{,}448{,}563{,}200$ & 0\\
Volume on a quotient & $467{,}491{,}517$ & 0\\
Injective contraction & $168{,}860{,}384$ & 0\\
\bottomrule
\end{tabular}
\end{center}

\emph{Rank eight.} Suppose $T|_{R^3}=0$. To test $\rk(\delta)\le1$ one may use the three lists of \cref{sec:evenrank8} directly. Indeed $\ker\delta$ has dimension at least five and contains an isotropic plane $U$. Fix $\delta$ and $U$, prescribe all entries with two indices in $R$ and one in $W$ by $\delta$, and try both possible ranks on $R$ for the odd contraction. Use all restrictions to $J$ subject to these prescriptions, without the further choices of plane of \cref{app:evenplanes}. Test both parities in \eqref{eq:evenranks} on completion.

We give the counts for a different order of enumeration. If $\delta=0$, the restrictions of the three radical contractions to a symplectic six-space give $2{,}492$ triples to test. On $R$ an odd contraction has rank zero or two. In the first case all $10{,}207{,}232$ choices fail the individual tests. In the second, $3{,}659$ of $51{,}260$ records pass these tests and none passes the simultaneous affine equations. If $\rk(\delta)=1$, restricting to the hyperplane $\ker\delta$ gives $387{,}354$ records. Of their extensions $557{,}184$ pass the odd rank tests, but none passes the even rank tests. This proves the claimed lower bound on the rank of the map.

\emph{Rank ten.} Suppose $R=\langle z\rangle$ and $\rk(M_z)=6$. The following test will also be used for full rank eight with $T|_{R^3}\ne0$. In the latter application $0\ne z\in R$ and we only need the first case, $K_z\subseteq Y$. Put $K=K_z$. In both applications $K$ has dimension five, contains $e,z$, and $K\cap R=\langle z\rangle$. The last assertion in rank eight follows by contracting the volume form.

Here are coordinates for checking this exclusion. At fixed $G,z$ take all five-spaces $K$ as above up to isometries of $G$ fixing $e,z$. Choose three further basis vectors $v_1,v_2,v_3$ of $K$ after $e,z$ and complete by a six-space $C$. Try all nonsingular alternating forms $P$ on $C$ for $M_z|_C$, or equivalently put $P$ in standard form and transform $G$ with it. For fixed $G,P$ the successive free entries are
\[
\begin{array}{llr}
 T(v_1,v_2,v_3) &&1\\
 T(v_i,v_j,-)|_C &i<j&18\\
 M_{v_i}|_C &\text{off the diagonal}&45\\
 T|_{C^3} &\text{on distinct indices}&20 .
\end{array}
\]
This follows from $M_zK=0$. Changes of lifts of $C$ by $K$ preserve $P$. Thus after each row one may reduce by those changes preserving $G$ and the preceding rows. It is also possible to fix $P$ alone, trying all $G$ with the prescribed ranks, radical and characteristic vector $e$.

For $K\subseteq Y$ the test involves only the first three rows. Impose rank eight at all $y\in K\setminus\langle e,z\rangle$, since $M_y$ kills $e+y,z$. For every plane in $K/\langle e,z\rangle$ isotropic for $G$ take basis lifts $u,v$ and test \cref{lem:eventriple} for all
\[
 u+i e+jz,\qquad v+k e+lz,\qquad i,j,k,l\in\F.
\]
These exhaust the bases needed, as the three nonzero classes can be permuted. The calculation gives no possibilities in either full rank. To reduce the test, put $E_y=M_yK$, already known after the second row. Require $\dim E_y\ge2$ by $\dim K_y=3$. For fixed $u,v$ first try just the two alternating parts through $u,v$. These suffice for all sixteen tests on the plane. Retain the admissible pairs and require a common choice on the three generators. In computing a kernel one may first project it to $X/K$, by solving $M_y c\in E_y$ for $c\in C$, and then lift its basis and adjoin $K\cap K_y$. For rank eight require also $\rk(M_z|_R)=2$.

Now suppose the full rank is ten and $K$ contains an odd form. The rank on $K/\langle z\rangle$ is two or four. In rank two set $K_0=K\cap Y$. Use the same plane test on $K_0/\langle e,z\rangle$ and require rank nine on the odd elements of $K$. For lifts $u,v$ of that plane split the enumeration according as $M_uv$ belongs to $\langle\lambda,Gu,Gv\rangle$ or not. In the first case adding $e$ to the lifts reduces the product to zero or $\lambda$. In the zero case take $u,v,e+u+v$ as the three even coordinates besides $z$. Their pairings with a fixed odd element of $K$ have either one or three ones. For each of these choices complete the four rows above. In doing so one may split $C$ into two three-spaces and first test the contractions on $K$ plus the first three-space. The three off-diagonal entries on the second three-space of each of these contractions form a linear function of the indicator. Try its eight values separately and impose the common affine equations as in \cref{sec:finite}. The rank and three-kernel tests give no completion in rank two.

In rank four there is a shorter enumeration. The tensor on $K/\langle z\rangle$ specifies a set in an affine three-space, since all eight monomials are known. Both this set and its complement have Gram rank four, hence both have size four. Take $x_0,\dots,x_3$ dual to the four independent columns, lifted with $\sum x_i=e$, and take $C$ orthogonal to $K$. Put
\[
 N_{ij}=T(x_i,x_j,-)|_C,\qquad
 A_i=M_{e+x_i}|_C+\sum_{j\ne i}N_{ij}N_{ij}^t .
\]
Then $N_{ii}=0$, $\sum_jN_{ij}=0$ and $\sum_i A_i=G|_C$. Splitting off the three unit entries in the odd contractions at $e+x_i,e+x_i+z$ shows that $A_i,A_i+P$ are nonsingular alternating. For $x_i$ itself the three incident rows must span a plane, since after the unit pivot the rank on the remaining space is at most six plus their dimension. Try quadruples of pairs $\{A_i,A_i+P\}$ up to permutations and symplectic changes for $P$. Require both translates of $A_i+A_j$ to have rank at least four, since the rank-eight bound at $x_i+x_j$ leaves a restriction of rank at least four after two unit pivots and at most one cross pair. Choose one member of each of the four pairs in all possible ways, retaining choices with nonsingular sum. For the six $N_{ij}$ it suffices to assign $N_{01},N_{02},N_{12}$ and use the row sums. Test the contractions on $K$, then the last $20$ bits, modulo $\eta\wedge P$ from changing lifts by $z$. There are $940{,}200$ initial orbits of quadruples after the sum and pair tests and $112{,}024$ joint assignments after imposing the restrictions and their common entries. All violate a contraction rank. Hence $\rk(M_z)=8$.
\end{proof}

\subsection{The choice of a plane in rank eight}\label{app:evenplanes}

We return to $W,\Omega,U,S,J$ of \cref{sec:evenrank8}. Here we give the choices entering the first column of figures in \cref{lem:eveneight}.

\emph{Nonzero restriction to the radical.} Choose an odd $x$. As in \cref{sec:evenrank8} choose the lifts so that $T(\langle x,W\rangle,R,R)=0$. Write $C_r=M_r|_W$ for $r\in R$. For $r\ne0$ the block of $M_r$ on $R$ has rank two. Its block on $\langle x,W\rangle$ must have rank at least four. If $\rk(C_r)=2$, bordering by $x$ would have to raise the rank by two, giving $\rk(M_r)=6$ with $K_r\subset Y$. This is exactly the case $K_r\subseteq Y$ excluded by the five-space test of \cref{app:evennonzero}. Also $M_{e+r}$ has rank $4+\rk(C_r+\Omega)$, on splitting off $e,x$ and the rank-two block on $R$. Hence $\Omega$ and the three $C_r$ for a basis of $R$ span a four-space of alternating forms whose nonzero members have rank four or six.

Some member has rank four, since the cubic Pfaffian cannot equal one at all $15$ nonzero arguments of a four-space. Fixing $\Omega$, choose a rank-four member and then two more generators successively up to the stabiliser of the preceding flag and addition of the preceding span. This gives $103{,}224$ records. For each, the $315$ isotropic planes of $\Omega$ are tested. There is always a plane $U$ isotropic for all four forms such that the map
\[
 U\times S/U\longrightarrow R^*,\qquad (u,v)\longmapsto T(u,v,-)|_R
\]
has one of the following pairs of invariants. The dimension of the span of its values and the number of zeros among the nine pairs of nonzero arguments are $(2,0),(3,1)$ or $(3,0)$. Adding $\Omega$ to a generator does not affect the test since $\Omega(U,S)=0$. Take the first available case in this order. In the middle case let $(u_*,v_*)$ be the unique nonzero pair giving zero. For a basis $u_1,u_2$ of $U$, prefer a plane with $T(u_1,u_2,v_*)=0$. This value is well defined since $U$ is isotropic and the lifts are normalised on pairs from $R$. These choices give $4,4+2,3$ restrictions respectively.

\emph{Zero restriction to the radical.} Let $b_U$ be the value of $c$ on the bivector of $U$. If $\dim K=4$ and $\rk(\Omega|_K)=2$, take $U=K^\perp$, so $S=K$. If $K$ is symplectic and we can have $b_U=0$, take such a plane. Here $S=U+K^\perp$ and $\dim\delta(S)=2$. These choices give $32$ and $10$ restrictions respectively.

Suppose $K$ is symplectic and $b_U\ne0$ for every isotropic plane in $K$. On the five-space $V_0$ of bivectors of $K$ annihilated by $\Omega$, use the Pfaffian $q$. In coordinates with symplectic pairs $01,23$ it is
\[
 q(p)=p_{01}^2+p_{02}p_{13}+p_{03}p_{12},\qquad p_{01}=p_{23}.
\]
Its nonzero zeros are precisely the bivectors of isotropic planes. Thus $E=\ker(c|_{V_0})$ is anisotropic of dimension at least two, hence exactly two, since a quadratic cannot equal one on the seven nonzero vectors of a three-space. The polar form is nonsingular on $E$. Its orthogonal complement $E^\perp$ in $V_0$ maps isomorphically to $R^*$ and has a radical vector of norm one. The three nonzero zeros in $E^\perp$ form a basis. Indeed each nonzero class modulo the radical has one singular lift, and the sum of two different such lifts has norm one. Choose such a zero $p$ with $c(p)$ nonzero on $\im\delta=\delta(S)$, where $U$ is the plane of $p$. This is possible since the annihilator of $\im\delta$ is a line.

The tangent hyperplane $p^\perp$ contains $E$, so its image under $c$ has dimension two. Every other nonzero singular $p'$ in it has the same nonzero image modulo $\langle c(p)\rangle$, since otherwise $p'$ or $p'+p$ would be singular in $E$. Polar orthogonality here means that the two planes meet in a line. This supplies a common condition on the three lists in \eqref{eq:threecharts}. There are two restrictions in this case.

If $\dim K=3$ and $\Omega|_K=0$, the map $\delta$ induces an isomorphism $\Delta:K^*\to R$ via $W/K\simeq K^*$. For $0\ne a\in K^*$ take $U=\ker a$ in $K$, so $\delta(S)=\langle\Delta a\rangle$. The map $a\mapsto b_U$, extended by zero, is linear by the volume form of $K$. Choose $a$ with $b_U(\Delta a)=1$ if possible. Otherwise the resulting bilinear pairing on $K^*$ is alternating and we can choose a nonzero $a$ in its radical, so $b_U=0$. These choices give $13$ restrictions. Finally if $\dim K=3$ and $\rk(\Omega|_K)=2$, take a plane through its radical. Either one of the three planes has $b_U=0$ or the three values span a plane in $R^*$ and one is nonzero on the fixed plane $\delta(S)=\delta(K^\perp)$. These alternatives give $10$ and $2$ restrictions.

In each calculation use a basis of $J$ adapted to $R\subset R+U\subset J$, the last two elements projecting to a symplectic pair of $S/U$. There are $\binom73=35$ entries on distinct indices, with the repeated entries prescribed by $G|_J$. The first ten, on $R+U$, are determined by the volume form in the first case and by $b_U$ in the other cases. The next $20$ entries give the pair of alternating matrices on $R+U$ obtained by contraction with the last two basis elements. Adding elements of $R+U$ to these two lifts changes the matrices by contractions of the initial three-form. Reduce modulo these changes, then by the stabiliser of the initial form preserving $R$ and by changes of basis of the last pair. The last five entries are the values on that pair and one element of the basis of $R+U$. Adding $e$ to a basis vector of $U$ changes just its entry with the last pair, with $x$ reselected to restore orthogonality.

For $0\ne t\in R+U$ discard $M_t|_J=D$, since $M_{e+t}$ would vanish on the eight-space $\langle e\rangle+J$ and have rank at most six, although $G(e+t)\ne0$. For $t\notin R$ discard $M_t|_J=0$ in the same way. When comparing the four possible choices of $x$ modulo $\langle e\rangle+J$, replacing $x$ by $x+t_s$ requires replacing $j$ by $j+f_s(j)e$ for $j\in J$. The restriction on distinct triples therefore changes by $f_s\wedge D$ and the new initial matrix is $Q_s$. One can also replace $x$ by $x+y+\alpha e$ for $y\in J$, using $j+G(y,j)e$ in place of $j$. This leaves the restriction on $J$ unchanged since $(Dy)\wedge D=0$, and replaces $Q_0$ by
\[
 Q_0+M_y|_J+(Dy)(Dy)^t+\alpha D .
\]
Thus one can test the $256$ changes before forming pairs of lists. In making any such reduction use only changes preserving the conditions already imposed, keeping separate choices when no equivalence has been established. These normalisations and the order of preference among admissible planes are used before applying \eqref{eq:ninebits}.

\subsection{Two tests in rank ten}\label{app:evenpf}

We finish with the linear algebra behind the reductions of the two matrix lists in \cref{sec:evenrank10}. Suppose $\lambda\ne0$, $\rk(G)=10$ and $R=\langle z\rangle$, so $\rk(M_z)=8$.

\emph{A common observation.} Let $N=\langle e,x,y,d\rangle$ be a four-space on which $G$ and $T$ vanish, with $d\in K_x\cap K_y$ and $Gx,Gy,g=M_xy$ independent. Set
\[
 Q=\operatorname{ann}(Gx,Gy,g)/N .
\]
This is a four-space. For $s=x,y,x+y$ we have $\rk(M_s)=8$, since $d,e+s$ are independent kernel vectors and \eqref{eq:evenranks} applies. The rows of $M_s$ on $N$ span a plane, generated for instance by $Gx,g$ for $s=x$. Hence $K_s\cap N=\langle d,e+s\rangle$ and $K_s$ projects to a line in $X/N$. The three projected lines are dependent. Otherwise the three kernels would span a seven-space with common intersection $\langle d\rangle$, contrary to \cref{lem:eventriple}.

Splitting off the two pairs through $N$ leaves an alternating form of rank four on the five-space $\operatorname{ann}(M_sN)/N$, with radical the projected line. This five-space contains $Q$. Modulo $Q$, these spaces give the independent directions $(0,1,0)$, $(1,0,0)$ and $(1,1,1)$ in the coordinates $Gx,Gy,g$. If one projected kernel line lay outside $Q$, the other two would have to coincide inside $Q$. Their common vector would be radical for the first form on $Q$ as well, by addition. But $Q$ would complement its radical line. Thus all three projected lines lie in $Q$, and all three restrictions to $Q$ are singular.

\begin{lemma}\label{lem:evenproduct}
If $u,v\in K_{e+z}$, $Gu,Gv$ are independent and $G(u,v)=0$, then $T(u,v,K_z)=0$.
\end{lemma}

\begin{proof}
Suppose $g=M_uv$ takes value one on $w\in K_z$. Since $M_uz=Gu$ and $M_vz=Gv$, both $Gu,Gv$ vanish on $w$, so $Gu,Gv,g$ are independent. The four-space $N=\langle e,z,u,v\rangle$ has $G|_N=0$ and $T|_{N^3}=0$. Indeed $u,v,z$ lie in $K_{e+z}$, whereas $e$ does not, and $T(u,v,z)=G(u,v)=0$. Apply the observation with $d=e+z$, $x=u+iz$, $y=v+jz$ for all $i,j\in\F$. The product changes by $iGv+jGu$, so $Q$ is unchanged. The six restrictions to $Q$ at $u,v,u+v$ and their translates by $z$ are singular. Add the three differences of Pfaffians between each form and its translate. The polar terms cancel by linearity, giving $\operatorname{Pf}(M_z|_Q)=0$.

On the other hand $M_z$ induces a rank-four alternating form on $\operatorname{ann}(Gu,Gv)/N$, since splitting off two pairs removes four ranks. Its radical is generated by the image of $w$, which is outside $Q$. Thus its restriction to $Q$ is nonsingular, a contradiction.
\end{proof}

In the proof of \cref{lem:eveninactive} this lemma is used when $\ker((J+P)|_W)$ is a plane isotropic for $J$. Its basis vectors lift by multiples of $a,b$ to elements of $K_{e+z}$, by eliminating the pairs through $u,v$. Their $G$-rows are independent since $J|_W$ is nonsingular. Evaluating the lemma at $a$ shows that $A$ vanishes on the plane.

For the next test retain the notation of \cref{lem:eveninactive}. For $d\in\{a,a+z,b,b+z\}$ let $r_d$ be the nonzero projection to $C$ of a vector of $K_d$. This is unique since $K_d$ meets $L$ in a plane. Equivalently it is the radical vector of the corresponding alternating form on a seven-space.

\begin{lemma}\label{lem:evenpf}
Put $b'=e+d$. Suppose $r_d$ is even, take a lift $w\in K_d$ and put $p=M_zw$. If $Gb',Gw,p$ are independent, then
\[
 p(r_{b'+z})=0,\qquad p(r_{b'})=P^{-1}(Gb',Gw).
\]
The two arguments of the inverse pairing are restricted to $C$.
\end{lemma}

\begin{proof}
We have $G(d,w)=0$ and $G(e,w)=0$, so $r_d\in W$. On $N=L+\langle w\rangle$ both $G$ and $T$ vanish. Apply the observation with $x=w+jz$, $y=b'+z$ for $j=0,1$ and the given $d$. Indeed $M_xy=Gw+p$ and $d$ kills both forms. The common four-space is $Q=\operatorname{ann}(Gb',Gw,p)/N$. The projected line for $y$ lies in $Q$, giving the first assertion.

On $Q$ the Pfaffians of $M_w,M_w+M_z,M_w+M_y,M_w+M_z+M_y$ all vanish. Adding gives zero for the polar pairing of $M_z,M_y$. Since $M_y$ is singular there, $M_{b'}$ and $M_z$ have equal Pfaffians on $Q$. The first form induces a rank-four form on $\operatorname{ann}(Gb',Gw)/N$ with radical represented by $r_{b'}$. Its restriction to $Q$ therefore has Pfaffian $p(r_{b'})$. The second induces a symplectic form on $\ker(p)/N$, obtained from $(C,P)$ by taking the perpendicular of $r_d$ modulo $r_d$. Its restriction to $Q$ is nonsingular exactly when the two defining rows pair to one under the inverse form. Both rows annihilate $w$, so this pairing is $P^{-1}(Gb',Gw)$. This proves the second assertion.
\end{proof}

% ===========================================================================
\subsection{The local argument in full rank ten}\label{app:evenlocal}
We complete the proof of \cref{lem:evenzero} in the case $\lambda=0$, $\rk(G)=10$. Here $V=X/\langle e\rangle$ is symplectic. We identify $V$ with the linear functions, write $\bar v$ for the image of $v\in X$, and often omit the bar in subspaces of $V$. If a covector $p$ annihilates $e$ we write $G^{-1}p$ for its representative in $V$. Extend $q$ of \cref{app:evenzero} by $q(v)=q(\bar v)$. The definition is independent of the symplectic basis, since $q(v)$ contracts the alternating form $M_{\bar v}|_V+(Gv)(Gv)^t$ with the inverse bivector of $G$.

Call a nonconstant $x$ of rank eight \emph{isotropic} if $G|_{K_x}=0$, and \emph{marked} if in addition $q(x)=1$. By \eqref{eq:markedexists} there is a marked $x$. We derive a contradiction using only the lower bound eight on nonconstant contractions and \cref{lem:eventriple}. We call $y\in K_x\setminus\{0,e+x\}$ a neighbour of $x$. This relation is symmetric, and $y$ has rank eight, since $x,e+y\in K_y$.

\emph{Complementary contractions.} Put $h=e+x$. On the symplectic eight-space $\bar x^\perp/\langle\bar x\rangle$, with form $\Omega$, let $A$ be induced by $M_x$. The ranks at $x,h$ are $2+\rk(A),2+\rk(A+\Omega)$, by splitting off $e$ and a partner. The respective radicals are the projections of the kernels, preserving their $G$-pairings. Suppose $x$ is isotropic. In
\[
 F(t)=\operatorname{Pf}(A+t\Omega)=t^4+c_1t^3+c_2t^2+c_3t+c_4
\]
we have $F'(0)=0$. Indeed at rank six the derivative in direction $\Omega$ is nonzero precisely when $\Omega$ is nonzero on the radical plane, by expanding in a basis starting with this plane. Also $F'(1)=c_1$, and $q(x)=1+c_1$ by taking a symplectic basis beginning with $\bar x$ and a partner. The first pair contributes one and the other four contribute the sum of $A$ on their pairs, unchanged on adding $\Omega$. Thus if $h$ has rank eight, $x$ is marked exactly when $h$ is isotropic.

\emph{A four-space calculation.} We use several times the following observation. Suppose $\dim L=4$, $e\in L$, $G|_L=0$, $T|_{L^3}=0$, and $y\in L$ has rank eight with $\dim M_y L=2$. In $X/L$ the five-space $\operatorname{ann}(M_yL)$ carries an alternating form of rank four with radical generated by the nonzero projection $r_y$ of $K_y$. Indeed split off two pairs through $L$. Equivalently a radical vector lifts to $w$ with $M_yw\in M_yL$, so one can change the lift to lie in $K_y$. On a hyperplane the induced rank is two if the hyperplane contains $r_y$ and four otherwise.

First we exclude four nonconstant $d_i$ with sum $e$ and $M_{d_i}d_j=0$ for $i\ne j$. They are independent by applying $M_{d_i}$ to a relation. Take $L$ to be their span, $P=L/\langle e\rangle$ and $N=P^\perp/P$ with symplectic form $\Omega$. Write $D_y$ for the form on $N$ induced by $M_y$, $y\in L$. This is defined since $M_yL\subseteq GL$. For $y=d_i+d_j$ the other two $d_k,d_l$ belong to $K_y$, so the preceding observation applies, with $M_yL=\langle Gd_i,Gd_j\rangle$. Index these six directions by the edges of a tetrahedron.

The three projections $r_y$ on a triangle are dependent. Otherwise the three kernels span seven dimensions and have common intersection $\langle d_l\rangle$ for the remaining vertex $l$, contrary to \cref{lem:eventriple}. Indeed the product on two incident edges is $Gd_j$ for their common vertex $j$, independent of the two corresponding $G$-rows. The three lines $\operatorname{ann}(M_yL)/N$ on the triangle are independent, their coordinates under the four $Gd_i$ being the complementary edges. If one $r_y$ lay outside $N$, the other two would therefore coincide in $N$. Their common vector would be radical for $D_y$ by addition, contradicting rank four. Thus all six $D_y$ have rank two. Write $\pi$ for the Pfaffian on alternating forms on $N$ and $\beta$ for its polar form. Opposite edges sum to $e$, so $\beta(D_y,\Omega)=1$ on all six edges. This contradicts linearity on a triangle.

\emph{The six neighbours.} For isotropic $x$ write
\[
 K_x=\langle h,a,b\rangle,\quad L=\langle e,x,a,b\rangle,\quad
 P=L/\langle e\rangle,\quad N=P^\perp/P,\quad g=G^{-1}M_ab .
\]
Then $T|_{L^3}=0$. Call $x$ generic if $g\notin P$, a condition independent of the basis. Regard the neighbours as the edges of a tetrahedron whose four vertices have incident triples
\[
 \{a+ih,\ b+jh,\ a+b+(i+j)h\},\qquad i,j\in\F.
\]
Opposite edges differ by $h$. Each incident triple sums to zero. The product of its first two members is
\begin{equation}\label{eq:edgeproduct}
 Gg+iGb+jGa+ijGx .
\end{equation}
For $g\in P$ we may add multiples of $h$ to $a,b$ so that $g=x$ in $V$, since $g=0$ would give the excluded four directions $x,a,b,h+a+b$. In either case every edge $y$ has $K_y\cap L=\langle x,e+y\rangle$ by \eqref{eq:edgeproduct}. Denote its nonzero projection to $X/L$ by $r_y$, its \emph{label}.

Whenever $Gu,Gv,M_uv$ are independent for an incident triple $u,v,w$, its labels span a plane. Independence of the three labels would give a kernel sum of dimension seven with common line $\langle x\rangle$, contrary to \cref{lem:eventriple}. If all labels coincide, take a common lift $r$ and write
\[
 M_ur=pGu+q_1M_uv,\qquad M_vr=sGv+tM_uv .
\]
Since $M_wr\in M_wL$, $q_1+t=p+s$, so $r+(p+t)e+tu+q_1v$ lies in all three kernels. The common kernel has dimension two and their sum dimension five, also excluded.

We claim that the neighbours are isotropic and $G(K_y,K_x)=0$. For $g=x$ the independence condition holds except at $i=j=1$. At each of the other three vertices the lines $\operatorname{ann}(M_yL)/N$ are independent, being the annihilators of
\[
 \langle Gu,M_uv\rangle,\quad\langle Gv,M_uv\rangle,\quad
 \langle Gu+M_uv,Gv+M_uv\rangle
\]
in three dimensions. As in the triangle calculation, all six labels belong to $N$, proving the claim. The six $D_y$ have rank two. Since opposite edges sum to $h$, $\beta(D_y,D_h)=\pi(D_h)$ for all six. Summing at a vertex gives $\pi(D_h)=0$. As $M_hL=GP$, we have $\rk(M_h)=6+\rk(D_h)$ and hence $\rk(D_h)=2$.

For generic $x$ put
\[
 U=P+\langle g\rangle,\qquad Q=U^\perp/P\subset N,\qquad \gamma=g+P.
\]
Then $U$ is totally isotropic, and $G$ on $Q$ has radical $\langle\gamma\rangle$. For each vertex $ij$ the common annihilator in $X/L$ of $G(a+ih),G(b+jh)$ and the row \eqref{eq:edgeproduct}, taken modulo $Q$, is generated by a vector $t_{ij}$ with coordinates $(1,i,j,ij)$ under $Gx,Ga,Gb,Gg$. These four vectors are a basis modulo $Q$. For an edge joining vertices $A,B$ we have
\[
 r_y\in\operatorname{ann}(M_yL)=Q+\langle t_A,t_B\rangle .
\]
On $Q$ the alternating forms induced by $M_y$, $y\in K_x$, give a linear map $\psi:K_x\to Q$ by contraction into the volume form of $Q$. For $r_y\in Q$ we have $\psi(y)=0$ or $r_y$.

Colour an edge red if $r_y\in Q$. No triangle or quadrilateral of red edges can have all its labels equal to $r$. Indeed its edges span $K_x$, so $T(y,r,Q)=0$ for every $y\in K_x$, using fixed lifts. At each vertex $A$ of the cycle the functional $T(-,r,t_A)$ vanishes on the two incident edges of the cycle and hence on the third incident edge. In the triangle case at least one edge at the remaining vertex also gives zero since the three sum to zero. Thus some edge outside the cycle has $T(y,r,-)=0$ on $Q+\langle t_A,t_B\rangle$, forcing its label to be $r$. This gives three coincident labels at a vertex.

A nonred edge can occur in a dependence of labels at at most one endpoint, since its component at the other endpoint must be zero. A vertex of red degree zero or one requires at least two such nonred incidences. At red degree two the two red labels must coincide. With at most two red edges there are too few nonred incidences. With three, at least three vertices must have red degree two or more, forcing a triangle of equal labels. With four, the two missing edges are either disjoint, giving a quadrilateral of equal labels, or adjacent, giving a triangle of equal labels. With five, let $12$ be the missing edge. The labels of $13,14$ agree, as do those of $23,24$, and the two values differ by the quadrilateral exclusion. But
\[
 \psi(12)=\psi(13)+\psi(14)=\psi(23)+\psi(24)
\]
would be zero. The corresponding rank-four form on a five-space cannot vanish on a three-space missing its radical. Thus all edges are red. This proves the claim since $K_y$ is generated by $x,e+y$ and a lift of $r_y$. Also $\psi$ cannot have rank one. The edges outside its kernel would have identical labels and would form a quadrilateral if $h$ is in the kernel and a triangle otherwise.

\emph{Genericity at a marked direction.} Return to the case $g=x$ and write $c=a+b$, $j'=j+h$ for $j=a,b,c$. On the symplectic four-space $N$ put $\mu(D)=\beta(D,\Omega)$. For a rank-two form $D$, $\mu(D)=1$ precisely when its radical is symplectic, by expanding in a basis starting with the radical. The three forms
\[
 u=e+a',\qquad v=e+b',\qquad w=e+c
\]
sum to $e$ and have pairwise zero products. They have rank eight, and their kernels are all isotropic or all nonisotropic by the claim. Now $M_uL=\langle Gx,Ga\rangle$ and $K_u\cap L=\langle v,w\rangle$. Its extra kernel vector is orthogonal to $x,a$, so is outside $P^\perp$ exactly when it pairs to one with $v$. Thus $\pi(D_u)=1$ precisely for a nonisotropic kernel, and similarly for $v,w$. If all three Pfaffians vanished, $\mu(D_{a'}),\mu(D_{b'}),\mu(D_c)$ would all be one, impossible by addition. Hence all three kernels are nonisotropic and the three values of $\mu$ are zero.

It follows that $\mu(D_h)=1$. Otherwise $\Omega$ would be perpendicular under $\beta$ to the three-space $D(K_x)$, totally singular since every nonzero member has rank two. This space is its own perpendicular, by the formula for the four-dimensional Pfaffian as a sum of three hyperbolic products. But $\pi(\Omega)=1$. Thus $\mu$ is one on the forms at $h,a,b,c'$. At $h,e+a,e+b,e+c'$ the respective forms on $N$ have rank two and symplectic radicals, and the images of $L$ are $GP$. The kernels project onto these radicals. We have proved that for a nongeneric $x$ both $h$ and the complements of all six neighbours have rank eight and nonisotropic kernel. By the complementary calculation every marked $x$ and all its neighbours are generic.

\emph{Opposite edges.} Use subscripts $P_y,U_y,Q_y,\psi_y,\gamma_y$ for the above data at another generic direction. For a neighbour $y$ choose $z_y\in K_y$ lifting $r_y$. Thus
\[
 P_y=\langle x,y,z_y\rangle,\quad U_y=P_y+\langle G^{-1}M_xz_y\rangle.
\]
The two opposite neighbours $y,s=h+y$ of $x$ are themselves neighbours. Consequently $G(r_y,r_s)=0$ and $q(y)+q(s)=q(x)$. If $r_y\ne r_s$ their span contains $\gamma$.

Suppose $x,y,s$ are all generic, with $r_y\ne r_s$. Then
\begin{equation}\label{eq:opposites}
 \psi(y)=0\quad\Longleftrightarrow\quad\psi(s)=0 .
\end{equation}
Indeed, suppose $\psi(a)=0$, $\psi(s)\ne0$ for $a=y$. Then $\psi$ has rank two. Write $t=\psi(h)=r_s$, $u=\psi(b)$. The labels of $b,a+b$ are $u$, and those of their opposites are $u+t$. The label of $a$ is neither of these by the vertex test and differs from $t$, hence lies outside $\langle u,t\rangle$. Orthogonality of the opposite pairs gives $\gamma=t$. Thus $M_x=G+M_h$ vanishes on $Q\times Q$, so $G^{-1}M_xz\in U$ for lifts of elements of $Q$. In particular $U_s=U$ by genericity. At $s$ the opposite labels of $x,a$ are represented by $b,z_a$ and are distinct. The form for $x$ on $Q_s$ kills the class of $z_a$ as well as its own label, and that for $a$ kills the class of $b$ since $G^{-1}M_ab=g$. Both vanish, so $\psi_s=0$ by exclusion of rank one. But $T(z_s,b,z_a)=1$ since $u,t,r_a$ are independent in $Q$. This contradicts $z_s\in K_s$.

We will also need the rule for coincident labels. If $r_y=r_s$, then $z_y+z_s\in L$ lies outside $\langle e,x,y\rangle$. Otherwise adding elements of $\langle x,e+y\rangle,\langle x,e+s\rangle$ would give a common lift $z'$, and $y,s,z',e+y+s+z'$ would be four mutually annihilating directions. Hence for $b'$ completing $h,y$ to a basis of $K_x$ we have
\begin{equation}\label{eq:coincident}
 z_y+z_s=b'\bmod\langle e,x,y\rangle,\qquad
 G^{-1}M_hz_y=G^{-1}M_s(z_y+z_s)=g\bmod P .
\end{equation}
If $\psi(h)=0$ the linear map $\eta:Q\to U/P$ induced by $G^{-1}M_h$ therefore sends every coincident label to $\gamma$. In particular $\psi$ cannot have rank two with kernel $\langle h\rangle$, since then the three coincident labels sum to zero.

\emph{Rank three.} Let $x$ be marked. If $\psi$ is invertible, the six labels are distinct and opposite labels sum to $\psi(h)$. Orthogonality to each label gives $\psi(h)=\gamma$. Whenever this equality holds, $M_x$ vanishes on $Q\times Q$ and yields an isomorphism
\[
 \Theta':Q\longrightarrow U/\langle x\rangle,\qquad
 v+P\longmapsto G^{-1}M_xv\bmod\langle x\rangle .
\]
Indeed changing lifts adds at most $x$ to the image, and $M_xv\in\langle Gx\rangle$ implies $v\in L$ since $M_xx=Gx$.

Here is a test valid whenever $\psi(h)=\gamma$ and $r_y+r_s=\gamma$ for two opposite edges with neither label equal to $\gamma$. Write $P_0=\langle x,y\rangle$, and let $p,q'$ denote the classes of $b',g$ in $U/P_0$, where $b'$ completes $h,y$ as above. Write $H,v_y,v_s$ for the classes of $\Theta'\gamma,\Theta'r_y,\Theta'r_s$ in this plane. Thus $H=v_y+v_s$ and $v_y,v_s$ are nonzero by genericity. Write $G^{-1}M_y b'=d=q'+\delta p$ modulo $P_0$, so $G^{-1}M_s b'=d+p$ there. We claim
\begin{equation}\label{eq:edgecheck}
 H\in\langle v_y\rangle\ \Longleftrightarrow\ v_y=d+p,\qquad
 H\in\langle v_s\rangle\ \Longleftrightarrow\ v_s=d .
\end{equation}
Indeed $U+\langle z_y\rangle$ is an isotropic five-space containing $U_y$, and $z_s=z_y+g$ modulo $P$. The opposite labels at $y$ for $x,s$ are represented by $b',z_s$ and are distinct. The form for $x$ on $Q_y$ already kills the class of $b'$, so vanishes precisely when it kills the independent class of $g$, that is, when $G^{-1}M_xg\in U_y$. This means $H\in\langle v_y\rangle$. Testing the form for $s$ on $b'$ likewise gives $d+p\in\langle v_y\rangle$. Apply \eqref{eq:opposites} at $y$ and interchange $y,s$. In particular $H\ne0$, for otherwise $v_y=v_s$ would equal both $d$ and $d+p$.

Apply this to $y=a,b,a+b$ with $b'=b,a,a$ respectively. The three values of $\delta$ are $0,0,1$. Since $\Theta'\gamma$ is nonzero modulo each $P_0$, it is $g+w$ modulo $x$ for some $w\in\langle a,b\rangle$. Write $H=q'+D_y p$, $v_y=t_yq'+u_yp$. The values of $D_y$ sum to zero since they are the determinants of $y,w$ in $\langle a,b\rangle$. The $t_y$ also sum to zero by linearity of $\Theta'\psi$ modulo $P$. But \eqref{eq:edgecheck} gives $D_y=\delta+t_y$. Indeed if $t_y=0$ then $v_y=p$, $v_s=H+p$ and the second test forces $H=d$. If $t_y=1$ the first test with $v_y=H$ or $H+p$ forces $H=d+p$. This contradicts the sum of the three $\delta$.

\emph{Rank zero.} Suppose $\psi=0$. On $N$, $M_h$ induces a rank-two alternating form, since it vanishes on the hyperplane $Q$ and $\rk(M_h)=6+\rk(M_h|_N)\ge8$. Its radical is the plane $\ker\eta$ in $Q$, identifying $U/P$ with $\F$ by $\gamma$. By markedness the complementary kernel is isotropic, so $\eta(\gamma)=0$.

For an opposite pair with distinct labels neither can equal $\gamma$. Otherwise, say $r_y=\gamma$, we have $G^{-1}M_xz_y\in U$ by $M_x=G+M_h$, whence $U_y=U$. At $y$ the opposite labels of $x,s$ are represented by $b',z_s$ and are distinct. The form for $x$ is nonzero on testing $z_s$, since $G^{-1}M_xz_s=z_s+G^{-1}M_hz_s\notin U$. That for $s$ vanishes on testing $b'$, since $G^{-1}M_sb'\in U$. This contradicts \eqref{eq:opposites}. Thus distinct labels must sum to $\gamma$.

Suppose both such labels have $\eta$-value one. Use $P_0,p,q',d$ as before but put
\[
 v_y=G^{-1}M_hz_y,\quad v_s=G^{-1}M_hz_s,\quad H=G^{-1}M_xg
 \pmod {P_0}.
\]
All three have $q'$-coefficient one, the last since $\eta(\gamma)=0$. We still have $U_y=P_y+\langle v_y\rangle$ since $M_x=G+M_h$. The same tests at $y,s$ on $g,b'$ give \eqref{eq:edgecheck}. There are just two vectors with $q'$-coefficient one. Hence the first equivalence gives $H=d+p$ and the second $H=d$, a contradiction.

Thus every distinct pair uses the two values $A,B$ of $\ker\eta\setminus\{0,\gamma\}$. Every coincident pair uses a label of $\eta$-value one by \eqref{eq:coincident}, and no two such pairs agree by the quadrilateral exclusion. With no distinct pair a vertex would have three distinct labels of $\eta$-value one, necessarily independent. With one distinct pair, $A$ and $B$ would both equal the sum of the other two labels by dependence at the vertices. With two, some vertex uses $A,B$ and a label outside their span. With three, the three edges labelled $A$ form a triangle or a star, both excluded.

\emph{Rank two.} The kernel is now generated by an edge, say $a$. By \eqref{eq:opposites} the labels of $a,a+h$ coincide. Thus
\[
 r_a=r_{a+h}=t=\psi(h),\qquad r_b=r_{a+b}=u=\psi(b),\qquad
 r_{b+h}=r_{a+b+h}=t+u .
\]
By orthogonality $\gamma\in\langle t,u\rangle$. Suppose $\gamma=t$. Then $\Theta'$ is defined, and its value at $\gamma$ is nonzero modulo both $\langle x,b\rangle$ and $\langle x,a+b\rangle$ by \eqref{eq:edgecheck}. But $z_a=g+\delta b$ modulo $\langle x,a\rangle$ for some $\delta$. Using \eqref{eq:coincident} and $M_{a+h}b=G(g+b)$ gives
\[
 \Theta'\gamma+g+\delta b=G^{-1}M_hz_a=g+b\bmod\langle x,a\rangle .
\]
Thus $\Theta'\gamma$ belongs to $P/\langle x\rangle$ and must equal $a$ there. This contradicts genericity at $a$, since $G^{-1}M_xz_a\in\langle x,a\rangle$.

We have proved that at every marked direction each opposite pair of distinct labels includes $\gamma$. Replacing $b$ by $b+h$ if necessary and taking $g=G^{-1}M_ab$ in the new basis, write $c=a+b$. The labels of $b,c$ are $\gamma$, those of $b+h,c+h$ are $v=t+\gamma$. Choose lifts of $v,g$ to $X$. Since the form for $x$ on $Q$ corresponds to $v$, both
\[
 H=G^{-1}M_xv,\qquad W=G^{-1}M_xg+v
\]
belong to $U$. For the second assertion contract the volume form of $Q$ with $v,\gamma$ in the two orders. By \eqref{eq:coincident}, $G^{-1}M_h(g+v)=g+W+H$ equals $g$ modulo $P$. Hence $H,W$ have the same $g$-coefficient $\beta_0$.

Take $y=b$ or $c$, $s=h+y$. Modulo $P_0=\langle x,y\rangle$ write
\[
 \begin{gathered}
 z_y=g+\delta'a,\quad z_s=v+\epsilon a,\quad H=\beta_0g+D a,\\
 G^{-1}M_ya=g+\delta a,\qquad G^{-1}M_sa=g+(\delta+1)a,
 \end{gathered}
\]
where $\delta=0,1$ respectively. Inside the isotropic five-space $U+\langle v\rangle$ we have
\[
 U_y/P_0=\langle g+\delta'a,v+W\rangle,\qquad
 U_s/P_0=\langle v+\epsilon a,H\rangle .
\]
In particular $H\ne0$ modulo $P_0$. At $y$ the two opposite labels of $x,s$ are represented by $a,z_s$ and are distinct. At $s$ those of $x,y$ are represented by $a,z_y$ and are distinct. Testing each form on the other label, \eqref{eq:opposites} at $y$ requires $H$ and $g+(\delta+1)a$ to belong to $U_y$ simultaneously. Thus
\[
 D+\beta_0\delta'=1+\delta+\delta'.
\]
At $s$ we require $v+W$ and $g+\delta a$ to belong to $U_s$ simultaneously. If $\beta_0=0$ then $H=a$ modulo $P_0$, making the former inside and the latter outside. Hence $\beta_0=1$, $D=1+\delta$, and both forms at $s$ are nonzero.

If $\delta'=1+\delta$, both forms at $y$ vanish. This forces $\psi_y=0$ since rank one is excluded. But modulo $P_0$,
\[
 G^{-1}M_{e+y}a=g+(\delta+1)a=z_y,\qquad
 G^{-1}M_{e+y}z_s=G^{-1}M_xz_s=H=z_y .
\]
Thus $a,z_s$ give two independent orthogonal classes in the radical of the form induced by $M_{e+y}$ on $P_y^\perp/P_y$. They span the radical since the full rank is at least eight and splitting off three pairs leaves this four-space. Hence $e+y$ has rank eight with isotropic kernel, making $y$ marked, contrary to the rank-zero exclusion.

We conclude $\delta'=\delta$. At $s$ the class $\gamma_s$ is represented by $H=g+(1+\delta)a$, the sum of the two distinct labels $a,z_y$. Thus $s$ cannot be marked. By $q(y)+q(s)=1$ we have $q(y)=1$. This proves at every marked direction that in a pair of distinct labels the neighbour labelled $\gamma$ is marked and the other is unmarked. Apply this at $y$ itself. Of the labels $a,z_s$ one equals $\gamma_y$. But $\gamma_y$ is represented by $v+W$ modulo $P_y$, which cannot represent $a$ since $v\notin U$ and $W,P_y,a$ lie in $U$. Thus $s$ is marked, a contradiction. This completes the local argument and the proof of \cref{lem:evenzero}.

% ===========================================================================
\section{An explicit tensor of length 31}\label{app:witness10}

In the notation of \cref{prop:dim}, let $S_*\in\T_{10}$ have $s_I=1$ precisely for
\begin{equation}\label{eq:witness10}
 147,\ 158,\ 169,\ 248,\ 257,\ 259,\ 267,\ 349,\ 357,\ 368,\ 369,\ \{8,9,10\},
\end{equation}
where $ijk$ stands for $\{i,j,k\}$. This is Khoruzhii's example~\cite[(5), Lemma~2]{Khoruzhii2026lower}. Indeed the polynomial used there is the sum of the monomials on the complements of these triples. Multiplying it by $x_J$, $|J|\le3$, and summing over $\F^{10}$ gives one precisely for the twelve indicated $J$, since only the monomial involving all ten variables has nonzero sum.

\begin{theorem}\label{thm:witness10}
The pure full syndrome $\pi_*=(S_*,0)$ has full weight $32$, and $\ell(S_*)=31$. In particular $D(10)\ge31$.
\end{theorem}

We give a proof requiring no computer search. By \cref{lem:translate} a minimum support of $\pi_*$ can be translated to contain the origin. Removing it gives $\ell(S_*)\le\mathrm w(\pi_*)-1$. Conversely, one can make any decomposition even by adjoining at most the origin. Thus $\mathrm w(\pi_*)=\ell(S_*)+1$. We shall exclude even supports of size at most $30$ and give a decomposition into $31$ cubes.

\subsection{The trace of a determinant}
Put $K=\mathbb F_8$, $V=K^3$ and $\Tr=\operatorname{Tr}_{K/\F}$. Identify the binary linear forms on $V$ with $V$ by $\varphi_u(s)=\Tr(u\cdot s)$. Write $s=(x,y,z)$ and use $\tau$ for the tenth binary coordinate. Unless specified otherwise, lines and planes are over $K$, and ranks and moments are binary.

Take $a\in K$ with $a^3=a+1$. Use the three bases
\[
 A=(1,a,a^{-1}),\qquad B=(1+a)A,\qquad C\ \text{trace-dual to }B
\]
for the coefficients of the trace forms on $x,y,z$, respectively. Thus the first three binary coordinates are $\Tr(A_i x)$, and similarly for the other two triples. Put $p=(0,0,B_2)$, $q=(0,0,B_3)$. Since $B_2=a+a^2$ and $B_3=a^2$, these form a binary basis of the trace-zero plane on the $z$-axis. In these coordinates the third moments of $\pi_*$ are
\begin{align}
 \pi_*(\varphi_u\varphi_v\varphi_w)&=\Tr\det(u,v,w),\label{eq:tracedet}\\
 \pi_*(\tau\varphi_u\varphi_v)&=\varphi_u(p)\varphi_v(q)+\varphi_u(q)\varphi_v(p).\label{eq:markedline}
\end{align}
Indeed the coefficient at $i,3+j,6+k$ in \eqref{eq:tracedet} is $\Tr(A_iB_jC_k)$, the $k$-th coordinate of $A_iB_j$ in $B$. Multiplication by $a$ sends $B_1,B_2,B_3$ to $B_2,B_1+B_3,B_1$, respectively, giving the first eleven triples of \eqref{eq:witness10} on using $1,a,a^{-1}$. The last triple follows by duality.

We shall use the following property of the nine-variable syndrome \eqref{eq:tracedet}.
\begin{lemma}\label{lem:detsections}
Let $P\subset V$ be even, with zero first and second moments and third moment \eqref{eq:tracedet}. If $|P|\le30$, then $|P|=30$. There are at least two line directions $L$ such that every nonempty fiber of $P\to V/L$ is a pair. In each of these projections no four distinct collinear images of pairs have sum zero.
\end{lemma}

\emph{Deduction of the lower bound.} Suppose $\pi_*$ has a support of size at most $30$. Project away $\tau$, cancelling equal points in pairs. By \cref{lem:detsections} the resulting set $P$ has size $30$, so the projection was injective. The points with $\tau=1$ now give an even subset of $P$ with sum zero and second moment $pq^t+qp^t$ by \eqref{eq:markedline}.

Choose a direction $L$ of the lemma different from $Kp=Kq$. Use new $K$-coordinates of determinant one with $L$ as $z$-axis, so \eqref{eq:tracedet} is unchanged. Let $Y\subset K^2$ consist of the $15$ images of pairs and let $d_b\ne0$ be the difference of the two $z$-coordinates over $b\in Y$. Denote the image of the subset with $\tau=1$, after cancellations, by $W\subseteq Y$. For $\lambda\in K$ put
\[
 E_\lambda=\{b\in Y:\Tr(\lambda d_b)=1\}.
\]
Summing with the factor $\Tr(\lambda z)$ before projecting shows that $E_\lambda$ is even with sum zero and second moment
\begin{equation}\label{eq:traceomega}
 \Omega_\lambda(u,v)=\Tr\bigl(\lambda\det(u,v)\bigr),\qquad u,v\in K^2 .
\end{equation}
For $\lambda\ne0$ this has rank six. Under trace duality its inverse on points is $(s,t)\mapsto\Tr(\det(s,t)/\lambda)$, so every $K$-line through zero is isotropic.

The set $W$ is also even with sum zero. Its second moment $M$ has rank two, since projection is injective on the line $Kp$. Its image lies in the projected line, whence $M\Omega_\lambda^{-1}M=0$ for $\lambda\ne0$. Thus $\Omega_\lambda+M$ is nonsingular, since $(I+\Omega_\lambda^{-1}M)^2=I$.

An even nonempty set of $m$ points with sum zero has second moment of rank at most $m-2$. Indeed translating one point to zero preserves the second moment, and the remaining points are dependent. Apply this bound to $W\triangle E_\lambda$, of second moment $M+\Omega_\lambda$. For each $b\in Y$ exactly four of the eight $\lambda$ give $\Tr(\lambda d_b)=1$. Consequently
\[
 60=4|Y|=\sum_{\lambda\in K}|W\triangle E_\lambda|
       \ge 4+7\cdot8=60 .
\]
In particular $|W|=4$. Its space of differences has dimension at most two and contains $\im M$, hence equals $\im M$. This gives four collinear points of $Y$ with sum zero, contrary to \cref{lem:detsections}. Thus $\mathrm w(\pi_*)\ge32$.

\subsection{Plane sections of the nine-variable support}
\begin{proof}[Proof of \cref{lem:detsections}]
Write $N=|P|$. Fix a nonzero $K$-linear form $f$ on $V$ and complete it to coordinates $f,y,z$ of determinant one. Put
\[
 P_t=P\cap\{f=t\},\qquad n_t=|P_t|,\qquad
 M_t=\sum_{s\in P_t}u_su_s^t,\qquad u_s=(y(s),z(s)),
\]
using binary coordinates for the outer squares. The $n_t$ are even. Indeed the indicator of $f=t$ is a product of three binary affine forms whose linear parts have the form $\Tr(\mu f)$, $\mu\in K$. Their coefficient vectors are proportional over $K$, so the sum over $P$ vanishes by \eqref{eq:tracedet}. The sum of two such indicators has degree at most two in the three bits of $f$. Multiplying by any binary linear form again gives sum zero, since two proportional coefficient vectors occur in each cubic term. Thus all eight sections have the same vector sum $b\in\ker f$, which we identify with a vector of $K^2$.

For every binary affine plane of labels $H=\{t:\Tr(\lambda t)=\epsilon\}$, $\lambda\ne0$, multiplication by the indicator of $H$ gives
\begin{equation}\label{eq:traceplane}
 \sum_{t\in H} M_t=\Omega_\lambda .
\end{equation}
We first record the equality case of the rank bound used above. For an even list $u_1,\ldots,u_m$ with sum zero, let $M=\sum u_i u_i^t$. If $\rk(M)=m-2$, the map $(c_i)\mapsto\sum c_i u_i$ identifies the even vectors of $\F^m$ modulo $\langle\mathbf1\rangle$ with $\im M$, the space of differences. The dot product induces the inverse pairing on $\im M$, since the vector of values of a linear form $v$ maps to $Mv$. In particular the differences $u_i+u_j,u_i+u_k$ pair to one for distinct $i,j,k$.

If $\Omega_\lambda=M+M'$ and the ranks add to six, the images are complementary. In a basis adapted to the two images the matrix is block diagonal, so the inverse pairing on each image is the restriction of $\Omega_\lambda^{-1}$. Thus a summand attaining the bound $m-2$ cannot come from a section containing three collinear points, since their two differences would be orthogonal.

\emph{Sections with $b=0$.} Every nonempty section has at least four points. There cannot be four empty sections. If their labels form a binary affine plane this contradicts \eqref{eq:traceplane}. Otherwise the fourth labels completing the four triples to binary affine planes are distinct and each requires at least eight points.

Suppose three sections are empty. The fourth label in their binary affine plane requires at least eight points. On the opposite plane any pair of labels can be completed to a binary affine plane by two empty labels, since the three differences of the empty labels give all nonzero directions of the plane. By \eqref{eq:traceplane} the two corresponding sections together have at least ten points. At most one of the four sections can therefore have size four, giving at least $4+3\cdot6=22$ points on this side. With just two empty sections, the difference of their labels partitions the other six into three pairs, each again requiring ten points.

In both cases $N=30$, and the two possibilities, up to order, are
\[
 \mathcal B=(0,0,4,4,4,6,6,6),\qquad
 \mathcal C=(0,0,0,4,6,6,6,8).
\]
Each six-point section occurs with a four-point section in \eqref{eq:traceplane} with the other two sections empty. The ranks are four and two, and the eight-point section in $\mathcal C$ has rank six. Thus no section of either type contains a collinear triple. With one empty section $N\ge28$, and with none $N\ge32$.

\emph{Sections with $b\ne0$.} All sections are nonempty. Project the $u_s$ modulo the binary line $\langle b\rangle$. Now each section has sum zero, and the sections of size two cancel. The projected sum in \eqref{eq:traceplane} has rank four and image
\[
 H_\lambda=\{\bar u\in K^2/\langle b\rangle:\Tr(\det(b,u)/\lambda)=0\}.
\]
Indeed $\Omega_\lambda$ takes the annihilator of $b$ to the orthogonal complement of $b$ for the inverse pairing, and projection then factors out $\langle b\rangle$.

At most three sections have size two. Four such labels would either form a binary affine plane or require four distinct completions of size at least six, giving $N\ge32$. Hence $N\ge26$. The only possibility with a section of size at least eight is
\[
 (2,2,2,8,4,4,4,4).
\]
The three labels of pairs must be completed by the label of the eight-point section, since a projected four-point section has rank at most two. Let $\alpha$ be the normal of this binary affine plane, so its equation is $\Tr(\alpha t)=\epsilon$.

On the opposite plane let $U_i$ be the images of the four projected second moments. Each edge $ij$ of these four labels can be completed by two labels of pairs to a binary affine plane of normal $\lambda_{ij}$. Thus
\[
 U_i\oplus U_j=H_{\lambda_{ij}},\qquad \dim U_i=2 .
\]
The six normals are distinct, since two complementary planes cannot both contain two of the three labels of pairs. Opposite edges have normals $\lambda,\lambda+\alpha$, since their restrictions to the direction of the plane of the four labels agree.

At each vertex the three inverse normals are dependent over $\F$. Otherwise the three corresponding $H_\lambda$ intersect in $Kb/\langle b\rangle$, of dimension two, by nondegeneracy of the trace pairing. Then $U_i$ is this common plane, contained in every $H_\lambda$. At any other vertex $j$ the intersection of two of its hyperplanes has dimension three and contains both $U_i$ and $U_j$, a contradiction. Thus the three distinct inverse normals sum to zero at each vertex. Adding at the endpoints of an edge and using the zero sum of all seven nonzero elements of $K$ gives
\[
 \lambda^{-1}+(\lambda+\alpha)^{-1}=\alpha^{-1}.
\]
This makes $\lambda/\alpha$ a root of $X^2+X+1$, impossible in $K$. Hence for $b\ne0$ all sizes belong to $\{2,4,6\}$.

\emph{Counting the parallel classes.} For each of the $(8^3-1)/7=73$ plane directions, indexed by $f$ up to scalar, put $D_f=\sum_t(n_t/2-2)^2$. Each pair of points lies in a common section for exactly nine directions, those containing its difference. Thus
\[
 \sum_f D_f=\frac{73N+9N(N-1)}4-146N+32\cdot73 .
\]
For $N=26,28$ the right hand side is at least $460$, whereas $D_f\le4$. Indeed for $b\ne0$, writing $m_i$ for the number of sections of size $i$, we have $m_2\le3$, $m_2-m_6=(32-N)/2$ and $D_f=m_2+m_6$. For $b=0$ only one empty section and seven of size four are possible when $N\le28$. This proves $N=30$. Now the sum is $461$, with $D_f=11,19$ for $\mathcal B,\mathcal C$, respectively, and $D_f\le5$ otherwise. If there is no class of type $\mathcal C$, there are at least $(461-73\cdot5)/6=16$ of type $\mathcal B$.

\emph{Two directions giving pairs.} For a line direction $L$ let $g_L$ be the indicator of the projection of $P$ to $V/L$ after cancelling pairs. All its moments through degree three vanish, since three forms on the quotient are dependent over $K$. Thus $g_L$ has degree at most two in six bits. Indeed functions of degree at most two are orthogonal to all monomials of degree at most three, and the dimensions of the two spaces sum to $64$.

A nonzero $g_L$ has weight at least $16$, with equality only on an affine binary four-space. To see this, write a quadratic of polar rank $2r$ as a sum of $r$ products on disjoint pairs of coordinates plus an affine function. A nonzero linear part on the radical gives weight $32$. Otherwise a translation removes the linear part, giving weight $32\pm2^{5-r}$ by multiplying the character sums of the pairs. Weight $16$ requires a single product.

Consider the nine line directions in the plane direction of a class $\mathcal B$ or $\mathcal C$. A four-point section is a binary affine plane without collinear triples. Its three nonzero differences therefore give three distinct line directions in which it disappears on projection, and it gives four points in each of the other six directions. Take a six-point section paired with it in \eqref{eq:traceplane}. The projection of $\Omega_\lambda$ along $L$ is zero, since the forms on the resulting $K$-coordinate are proportional over $K$. Hence the two projected indicators on three bits agree or are complementary, their sum being orthogonal to all monomials of degree at most two. If the four-point section disappears, the six-point section must also disappear, since it cannot give eight points. Otherwise both give four points.

For $\mathcal C$ the three directions in which the four-point section disappears leave weight at most eight, so $g_L=0$ in all three. For $\mathcal B$ the sum of the nine weights is $3\cdot6\cdot8=144$, by the three pairs of sections. If none vanishes, all nine equal $16$.

Suppose at most one direction with $g_L=0$ occurs among all these classes. Then there is no $\mathcal C$, and of the at least $16$ classes $\mathcal B$ we can choose two avoiding this direction, since only nine plane directions contain it. Let $L$ be the intersection of their plane directions. The support of $g_L$ is a binary affine four-space of size $16$. No line parallel to $L$ contains three points of $P$, so the other $14$ points give seven pairs outside this support.

In either class just one of the three pairs of sections disappears. The four surviving labels form a binary affine plane, being the image of the affine four-space. The opposite four labels contain five of the seven pairs, from the two sections of sizes four and six which disappeared. The two resulting affine halves of $V/L$ have independent binary normals, since they come from different $K$-coordinates. Their symmetric difference is therefore an affine half containing none of the $16$ singletons and at most four pairs, since two five-subsets of a seven-set meet in at least three elements.

Its preimage in $V$ contains at most eight points of $P$. Every binary affine half is of the form $\Tr(f)=\epsilon$ for some nonzero $K$-linear $f$. For $b\ne0$ this would require four sections of size two. For $b=0$, in the absence of $\mathcal C$, it would require two empty sections and two of size four, of total rank at most four in \eqref{eq:traceplane}. Both are impossible.

Thus at least two directions give $g_L=0$, and their nonempty fibers are pairs. Finally, four distinct collinear images of pairs with zero sum would form a binary affine plane. Its preimage has binary dimension $2+3=5$. The eight points over it lie in a single $K$-plane, the preimage of the line. They exhaust its section, since no section has more than eight points. But every section of size eight has second moment of rank six, exceeding the dimension of this affine span. This proves the lemma.
\end{proof}

\subsection{A decomposition into 31 cubes}
It remains to attain the lower bound in \cref{thm:witness10}. Put $E=\mathbb F_{64}=K(\omega)$, $\omega^2+\omega+1=0$, and write $w=x+\omega y$. Let
\[
 H=\{h\in K^\times:\Tr(h)=0\},\qquad G=1+H,\qquad
 r_h=\omega+h^2,\qquad c=a^2r_a .
\]
Dividing $\Tr(h)=h+h^2+h^4=0$ by $h$ shows that the three elements of $H$ are the roots of $h^3=h+1$, so their sum is zero. Direct multiplication gives $r_h^3=\omega h$ and hence $c^3=a^6\omega a=\omega$. For each $h\in H$ there are three solutions of $cs^3=r_h$ in $E^\times$, since $(r_h/c)^{21}=h^7=1$ and $E^\times$ is cyclic of order $63$. They satisfy $s^9=h$.

In coordinates $(w,z,\tau)$ take the four points $(0,z,1)$, $z\in H\cup\{0\}$, and the following $27$ points, where brackets denote an indicator,
\begin{equation}\label{eq:detpoints}
 \bigl(\delta s,\ 1+h+[\delta=1+h],\ 0\bigr),
 \qquad h\in H,\quad cs^3=r_h,\quad\delta\in G .
\end{equation}
The four points with $\tau=1$ project to $0,p,q,p+q$. This gives \eqref{eq:markedline} and zero for the lower moments involving $\tau$. For the other moments we may adjoin the origin, which makes the list even.

Extend scalars to $E$. The forms $w^{2^i}$, $0\le i<6$, and $z^{2^j}$, $0\le j<3$, are a basis of the extended space of binary linear forms on $V$, by trace duality. In these coordinates the only nonzero moments of positive degree at most three required by \eqref{eq:tracedet} are
\[
 \sum w^{2^j}w^{8\cdot2^j}z^{2^j}=1,\qquad 0\le j<3 .
\]
Indeed expanding the trace gives the sum of the three determinants on the triples $x^{2^j},y^{2^j},z^{2^j}$. Passing from $x,y$ to $w,w^8$ has determinant $\omega+\omega^2=1$.

Each nonzero $z$ occurs an even number of times, four for $z\in H$ and six for $z\in G$. Invariance under $w\mapsto\omega w$ kills all sums with exponent of $w$ not divisible by three. Repeated factors reduce to lower degree by squaring. For the pure $w$-moments this leaves, up to squaring, exponents $3,9,21$, since two indices must have opposite parities and three distinct indices must have the same parity. We have
\[
 \sum_{\delta\in G}\delta^3=0,\qquad
 \sum_{\delta\in G}\delta^9=1
\]
by writing $\delta=1+h=h^3$ and using $h^6=1+h^2$. Thus $\sum w^3=\sum w^9=0$, the latter by $\sum_{h\in H}h=0$. Also
\[
 c^7\sum w^{21}=\sum_{h\in H}r_h^7
   =\omega^2\sum_{h\in H}h^2(\omega+h^2)=0 .
\]

It remains to sum $w^kz$, since we may normalise the exponent of $z$ by squaring. The two indices of the powers of two in $k$ are adjacent or opposite modulo six. In the first case $k=3\cdot2^i$ modulo $63$. Since $\sum_{\delta\in G}\delta^k=0$, only the indicator in \eqref{eq:detpoints} contributes, giving
\[
 \sum w^kz
 =\left(c^{-1}\sum_{h\in H}r_h(1+h)^3\right)^{2^i}
 =\left(c^{-1}\sum_{h\in H}(\omega+h^2)h^2\right)^{2^i}=0 .
\]
In the second case $k=9u$, $u=1,2,4$, and $\sum_{\delta\in G}\delta^k=1$. Hence
\[
 \sum w^{9u}z
 =\sum_{h\in H}h^u\bigl(1+h+(1+h)^{9u}\bigr)
 =\sum_{h\in H}(h^{u+1}+1).
\]
Here $(1+h)^{9u}=h^{-u}$ and $\sum_{h\in H}h^u=0$. This gives one precisely for $u=1$, since the sums of $h^2,h^3,h^5$ over $H$ are $0,1,1$, respectively. This verifies all the moments and proves \cref{thm:witness10}.

For convenience, encoding a point $(b_1,\ldots,b_{10})$ by $\sum_i2^{i-1}b_i$, the $31$ cube vectors in the coordinates of \eqref{eq:witness10} are
\[
\begin{gathered}
 65,\ 66,\ 88,\ 90,\ 120,\ 121,\ 158,\ 172,\ 178,\ 201,\ 211,\\
 228,\ 245,\ 247,\ 252,\ 284,\ 298,\ 310,\ 330,\ 341,\ 345,\ 351,\\
 354,\ 379,\ 389,\ 392,\ 397,\ 512,\ 640,\ 768,\ 896 .
\end{gathered}
\]

% ===========================================================================
% generated

\end{document}